\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,microtype,booktabs}
\usepackage[a4paper,left=28mm,right=28mm,top=27mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\usepackage[colorlinks=true,citecolor=citeblue,linkcolor=linkred,urlcolor=urlgreen,bookmarksnumbered=true,pdflang={en}]{hyperref}
\newtheorem{introtheorem}{Theorem}

\newtheorem{introcorollary}[introtheorem]{Corollary}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{prop}[lemma]{Proposition}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\C}{\mathbb C}

\newcommand{\rk}{\operatorname{rk}}
\newcommand{\id}{\operatorname{id}}
\newcommand{\cl}{\operatorname{cl}}
\newcommand{\CH}{\operatorname{CH}}

\newcommand{\pproof}[1]{\par\noindent\hyperref[#1]{\textit{Proof in Section~\ref*{#1}.}}}
\numberwithin{equation}{section}
\author[S. Pineda Montoya]{Santiago Pineda Montoya}
\author[V. Men{\dj}u\v{s}i\'c]{Vedran Men{\dj}u\v{s}i\'c}
\date{2 January 2027}
\title[CM products and singular K3 surfaces]{Integral Hodge classes on products of singular K3 surfaces and abelian varieties of CM type}

\newcommand{\NS}{\operatorname{NS}}

\newcommand{\F}{\mathbb F}
\newcommand{\et}{\mathrm{\acute et}}

\makeatletter
\def\@setauthors{\begingroup\normalfont\centering
  \begin{tabular}{@{}c@{\hspace{2.7em}}c@{}}
  \textsc{Santiago Pineda Montoya}&\textsc{Vedran Men{\dj}u\v{s}i\'c}\\[2pt]
  \small Colombia&\small Croatia
  \end{tabular}\par\nobreak\vspace{5pt}
  {\small\scshape Research manuscript\par}\endgroup}
\makeatother
\hypersetup{pdfauthor={Santiago Pineda Montoya and Vedran Menđušić},pdftitle={Integral Hodge classes on products of singular K3 surfaces and abelian varieties of CM type}}
\begin{document}
\begingroup\setbox0=\hbox{$\Z_\ell,\ \Q_2,\ \F_2^2,\ \sum_{i=1}^3 i$}\endgroup
\begin{abstract}
Starting from Rudd's integral divisor theorem for elliptic curves
with complex multiplication and arbitrary conductors, we obtain the integral
Hodge conjecture away from two on products of complex K3 surfaces
of Picard number twenty. For powers of a single such surface with
transcendental determinant three modulo eight we treat two as well,
using two reflective correspondences. A separate order-three
transfer gives the full integral assertion for mixed products
under a binary quadratic form criterion, in particular for all
primitive forms of determinant prime to three. We enlarge this
class using isometries integral at two and a rational norm
test on the transcendental plane. An order-five quotient
gives a second multiplier and covers every surface of
transcendental determinant $39$. The combined test passes
a limiting proportion $3161/3224$ of primitive reduced triples.
A separate Kummer argument treats even content with odd
primitive determinant. On products with unequal levels it gives
a sharp quotient by proper products in three and four slots.
Simultaneous inversion proves
integral algebraicity on all triples in that Kummer family
and bounds the residual obstruction for each quadruple by two.
The resulting product bound is sharp for the specified cycles.
One parity test on a product of two squares for each pair of
levels in a common field suffices for arbitrary products.
Arbitrary contractions of triples inside this family still
miss the residual four-position generator at two.
An auxiliary genus-two curve yields a degree-three model.
This proves integral Hodge for arbitrary products with primitive
determinants three times an odd square, regardless of the contents.
A descent argument for integral Tate classes applies in characteristics nineteen and seventy-three.
We also obtain integral Hodge for pairs and self-cubes of singular
K3 surfaces of even content without a conductor condition. On an
arbitrary product of $m\ge2$ such surfaces the cokernel is
annihilated by $2^{m-2}$.
For triples in one field with even content and even primitive determinants, we determine a sharp threshold for the parity image and reduce the boundary to one cycle coefficient.
\end{abstract}
\maketitle
\tableofcontents
\section{Introduction}
For a smooth projective complex variety, integral Hodge classes in
degree $2i$ are integral cohomology classes of type $(i,i)$.
We ask whether they lie in the image of the cycle class map.
Working at $\ell$ means tensoring both the integral lattice and the
cycle image with $\Z_\ell$. The Hodge condition is imposed rationally
before completion. For a complex elliptic curve, CM means that
its rational endomorphism algebra is imaginary quadratic. We use $\CH^i$ for cycles of codimension $i$ modulo rational equivalence. By the integral Hodge cokernel we mean the quotient of the integral Hodge lattice by the image of $\CH^i$. For an integer $N>0$ a bound by $N$ means annihilation by $N$, with no assertion that this is the least annihilator.

\subsection*{Main results}
\begin{introtheorem}[Rudd, {\cite[\S5]{Ru}}]\label{A}
Divisors generate the integral Hodge ring of every finite product of
complex CM elliptic curves. Within one isogeny class the conductors
of the endomorphism orders may be arbitrary.
\end{introtheorem}
\pproof{basis}

A singular K3 surface means a smooth complex projective K3 surface
$S$ of Picard number twenty. Its transcendental lattice $T(S)$
is the orthogonal complement of the N\'eron--Severi group $\NS(S)$
in $H^2(S,\Z)$ for the intersection form. It is positive definite
of rank two. Put $D(S)=\det T(S)$ in any integral basis.
\begin{introtheorem}[Singular K3 products]\label{B}
On a product $Y$ of $m\ge1$ singular K3 surfaces one has, in every codimension $i$,
\[
 4^m\left(H^{2i}(Y,\Z)\cap H^{i,i}(Y)\right)
                         \subseteq\cl\bigl(\CH^i(Y)\bigr).
\] If $D(S)\equiv3\bmod 8$, the integral Hodge
conjecture holds on $S^m$ for every $m$.
\end{introtheorem}
\pproof{complex}

For a K3 surface $X/\F_q$, $q$ a power of $p\ge5$, put
$N=\NS(X_{\overline{\F}_q})$, let $d$ be the order of Frobenius on $N$
and, when $N$ has rank twenty, put $F=\Q(\sqrt{-|\det N|})$.
Ordinary means that crystalline $H^2$ has slope zero with multiplicity one.
\begin{introtheorem}[Picard number twenty over finite fields]\label{C}
Suppose $X$ is ordinary and $\rk N=20$. For every finite
extension $k/\F_q$, $m\ge1$ and $0\le i\le2m$, the map
\[
 \CH^i((X_k)^m)\otimes\Z_\ell\longrightarrow
 H^{2i}_{\et}(X_{\bar k}^m,\Z_\ell(i))^{\operatorname{Gal}(\bar k/k)}
\]
is surjective if $\ell\nmid 6pd$. The same holds for $\ell=3$
if $3\nmid d$ and $2$ is split or ramified in $F$.
\end{introtheorem}
\pproof{finite}

For a positive even binary lattice write $Q(v)=(v,v)/2$ and
let its content be the gcd of the values of $Q$.
\begin{introtheorem}[Order-three transfer]\label{thirdtheorem}
For a singular K3 surface $S$ put $Q(v)=(v,v)/2$ on $T(S)$.
The following are equivalent.
\begin{enumerate}
\item $S$ has a generalized Shioda--Inose structure of order three.
\item The content has no prime factor congruent to two modulo
three, and $Q$ takes the value one modulo three or three modulo nine.
\end{enumerate}
The integral Hodge conjecture holds on any finite product of
surfaces satisfying this test, including repetitions.
\end{introtheorem}
\pproof{orderthree}
In particular this covers all primitive half-norms of determinant
prime to three, including both parities of the determinant.

\begin{introtheorem}[An odd-content norm test]\label{oddchange}
For each singular K3 surface let $Q$ be the half-norm on its
transcendental plane. Assume that $Q$ has odd content and
that $Q$ and $N(x,y)=x^2-xy+y^2$ represent a common positive
rational number over $\Q$. The integral Hodge conjecture
holds on any finite product of surfaces satisfying these
conditions, including repetitions.
\end{introtheorem}
\pproof{away}
The test is necessary and sufficient for replacing the oriented
transcendental lattice, up to rational isometry integral and
invertible at two, by one coming from an order-three structure.
Section~\ref{away} gives a finite test and an odd determinant
outside its scope.

Questions 5.3 and 5.4 in \cite{LR} ask about arbitrary products
of elliptic curves and all powers of singular K3 surfaces.
The common-order CM case and the surface of determinant three
are precedents there, as is the proposed reduction at odd primes.
Rudd \cite[\S\S5--6]{Ru} treats unequal conductors by unit leading
words and proves the stronger three-leaf criterion in the non-CM
case. Theorem~\ref{A} and Proposition~\ref{apt} below recall
these inputs with proofs for convenience. See also the broader
isogeny formulation in \cite[Theorem I]{PM}. The contributions
under study here are the application to K3 surfaces, the
two-adic reflection argument, arithmetic descent and an explicit order-three transfer criterion. We leave
the ten-slot non-CM problem of \cite[open problems]{Ru} and the general
integral assertion at two for K3 surfaces open.

Theorem~\ref{fivecriterion} in Section~\ref{fivechange} enlarges
the norm test by allowing $Q$ or $5Q$ at each factor.
Theorem~\ref{kumthm} treats even content with odd primitive
determinant by working inside the full middle lattice at two.
Propositions~\ref{prop:properkum} and~\ref{prop:orderskum}
separate integral algebraicity from generation on smaller
products. There are algebraic classes of unbounded order modulo
products from proper subcollections. The density statements
begin with Theorem~\ref{densforms}. Theorem~\ref{mixedresult}
gives a transfer allowing additional abelian factors.
Theorem~\ref{thm:triplecycles} uses cycles on the abelian
surfaces before the Kummer quotient. It proves integral Hodge
for every triple in the even-content family with odd primitive
determinants, allowing unequal levels. Proposition~\ref{prop:sharpkumblocks}
computes the precise cost for a specified collection of cycles
on two-level products. Theorem~\ref{oneparity21} reduces all
products in the family to one residual coefficient per pair of
levels and field. Proposition~\ref{degreeparity21} measures it by a single intersection degree. The unrestricted four-position cycle
question is still open.

\subsection*{Further results at two}
For each factor $S_i$ write $Q_i=a_ix^2+b_i xy+c_i y^2$ for its transcendental half-norm in an oriented basis. We use
\[
 g_i=\gcd(a_i,b_i,c_i),\quad e_i=v_2(g_i),\quad
 D_i=4a_ic_i-b_i^2,\quad D_i^0=D_i/g_i^2,\quad
 K_i=\Q(\sqrt{-D_i^0}).
\]
Here $v_2(2)=1$ and $v_2(0)=+\infty$. The integer $e_i$ is the level. For $e_i\ge1$ the Kummer model allows a comparison of integral cohomology before and after quotienting. Theorem~\ref{thm:kum23} proves the assertion on all such pairs and all self-cubes. Corollary~\ref{cor:allkum23} gives an annihilator $2^{m-2}$ for arbitrary products of $m\ge2$ such surfaces. This includes even $D_i^0$, where a decomposition into the two period lines need not be integral.

For three factors of one field with $e_i\ge1$ and even $D_i^0$ put $d_i=v_2(D_i^0)/2-1$. The sharp assertion of Theorem~\ref{thm:sharp24} concerns a parity image of the Hodge lattice. In particular
\[
       \min_i(e_i+d_i)>\max_i d_i
       \quad\Longrightarrow\quad
       \text{integral Hodge in every degree}.
\]
In the complementary range the two independent residues of Hodge classes leave one test on algebraic cycles. Nonvanishing on the Hodge lattice alone cannot answer that test. The odd-cover construction in Theorem~\ref{thm:eisen22} uses a different geometric input. Proposition~\ref{prop:taelman22} and Corollaries~\ref{cor:finite22}, \ref{cor:kum23} explain the passage to geometric Tate classes and the field of definition.

\section{Proof strategy and dependencies}
For the parity argument, the dashed boxes mark external
inputs. In addition to parity, the lower right box uses
Lemma~\ref{lem:weightedkum} and Proposition~\ref{prop:properkum}.

\begin{center}
\begin{tikzpicture}[node distance=4mm and 11mm,
 every node/.style={draw,rounded corners,text width=52mm,align=center,
 font=\small,minimum height=10mm,inner sep=3pt},
 major/.style={thick,fill=gray!10},ext/.style={dashed,draw=citeblue},
 arr/.style={-{Stealth[length=1.7mm]}}]
\node[ext] (d1) {CM divisor generation and\\Kummer pushforward \cite{Ru,MorrKm}};
\node[ext,right=of d1] (d2) {Intersection with blowups\\\cite[\S8]{Fu}};
\node[below=of d1,major] (d3) {Parity of the image\\Lemma~\ref{lem:kumparity}};
\node[below=of d2,major] (d4) {Triples and sharp cost\\Theorem~\ref{thm:triplecycles}, Prop.~\ref{prop:sharpkumblocks}};
\draw[arr](d1)--(d3);
\draw[arr](d3)--(d4);\draw[arr](d2.south west)--(d3.north east);
\end{tikzpicture}
\end{center}

\begin{center}
\begin{tikzpicture}[node distance=6mm and 8mm, every node/.style={draw=MidnightBlue,rounded corners,fill=blue!3,align=center,font=\small,inner sep=5pt}]
\node (a) {Local lattice bases\\and ballot words};
\node[right=of a] (b) {CM products\\Theorem~\ref{A}};
\node[right=of b] (c) {Degree four\\correspondence};
\node[below=of a] (v) {Reflective kernels\\at two};
\node[below=of b] (s) {Complex K3\\Theorem~\ref{B}};
\node[below=of c] (t) {Lifting and descent\\Theorem~\ref{C}};
\node[below=of s] (d) {Order three and B\\Theorem~\ref{thirdtheorem}};
\node[right=of d] (ee) {Isometries at two\\Theorem~\ref{oddchange}};
\node[below=of d] (f) {Quotient of order five\\Theorem~\ref{fivecriterion}};
\node[below=of v] (k) {Kummer lattices\\Theorem~\ref{kumthm}};
\node[below=of ee] (den) {Local densities\\Theorem~\ref{densforms}};
\foreach \x/\y in {a/b,b/c,c/s,v/s,c/t,s/d,d/ee,ee/f,f/den,v/k}{\draw[-{Stealth[length=1.7mm]}] (\x)--(\y);}
\end{tikzpicture}
\end{center}
\begin{center}
\begin{tikzpicture}[node distance=4mm and 7mm,
 every node/.style={draw,rounded corners,text width=61mm,align=center,
 font=\small,minimum height=10mm,inner sep=3pt},
 major/.style={thick,fill=gray!10},ext/.style={dashed,draw=citeblue},
 arr/.style={-{Stealth[length=1.7mm]}}]
\node[ext] (p) {Kummer lattice and CM input\\\cite{MorrKm,SI,SM,PM}};
\node[ext,right=of p] (q) {Canonical lift of an ordinary K3\\\cite[Theorem~3.1]{Ta}};
\node[below=of p] (r) {Pushforward parity\\Lemma~\ref{lem:kumparity}};
\node[below=of q] (s) {Comparison of fixed spaces\\Proposition~\ref{prop:taelman22}};
\node[below=of r] (t) {Two-factor calculation and\\Lemma~\ref{lem:even23}};
\node[below=of s] (u) {Odd cover and mixed factors\\Theorem~\ref{thm:eisen22}, Corollary~\ref{cor:eisenmix22}};
\node[below=of t,major] (v) {Signed triangle, Lemma~\ref{lem:tri23}\\Theorems~\ref{thm:kum23}, \ref{thm:sharp24}};
\node[below=of u,major] (w) {Geometric Tate applications\\Corollaries~\ref{cor:finite22}, \ref{cor:kum23}};
\draw[arr](p)--(r);\draw[arr](q)--(s);\draw[arr](r)--(t);
\draw[arr](t)--(v);\draw[arr](v)--(w);\draw[arr](u)--(w);
\draw[arr](s.east)--++(3mm,0)|-(w.east);
\end{tikzpicture}
\end{center}
The lower-right box combines two applications. Corollary~\ref{cor:finite22} uses the finite lists of correspondences in Theorem~\ref{mixedresult} and the odd covers. Corollary~\ref{cor:kum23} uses the fixed products of the pair and triple calculation. The uniform length bound of Corollary~\ref{cor:allkum23} comes from the pair calculation and the gluing comparison. Theorem~\ref{oneparity21} uses the distinct weighted-bracket calculation for odd primitive determinant.

In characteristic zero one can resolve all base points individually.
Over a local field we eliminate the exceptional summand in
cohomology before descent.

\section{Two pivots for each pair}\label{basis}
\subsection{The rational condition}
We include the leading-word and bracket arguments as common tools. Rudd \cite[\S\S5--6]{Ru} supplies the elliptic-curve input. For an isogeny formulation see \cite[Theorem~I and \S11]{PM}, and for the equal-order case see \cite{LR}. We make no separate novelty claim for the ballot-word bases. The later applications require keeping track of the Kummer pushforward and the integral gluing with the divisor lattice.
K\"unneth splits a product into slots of degree zero, one or two,
using the integral algebraic projectors obtained from the origin,
the fundamental class and the diagonal. Only degree-one slots
need attention. Group them by imaginary quadratic field $K$.
Curves in this group are isogenous, as their period lattices after
scaling are commensurable with $K$. Identify each rational $H^1$
with a copy of $K$, choosing the same embedding for the holomorphic
line via the isogenies.

After splitting each slot has two lines. The rational Hodge tensors
are spanned after extension by the words with equal numbers of
the two lines within each group. Indeed the Hodge circle acts
with opposite weights on the lines. A rational tensor is fixed also
by all conjugates of this algebraic circle over a common
multiquadratic splitting field. The cocharacter with weight vector
$(1,-1)$ on each pair has conjugates with the signs multiplied
by the quadratic characters of the fields. These distinct characters
are linearly independent over $\Q$ by orthogonality. Vanishing of
all conjugate weights forces each individual group weight to
vanish, and the balanced subspace is itself rational by Galois
descent. Thus a group of $2n$ slots contributes rank
$\binom{2n}{n}$, and an odd group contributes zero. In two slots
of one group the mixed subspace is the kernel of multiplication
$K\otimes K\to K$, as seen on the two idempotents after splitting.

\subsection{Local normal form}
Fix a prime $\ell$, write $R=\Z_\ell$, $L=K\otimes\Q_\ell$,
and let $\mathcal O=R+R\theta$ be its maximal order.
Write $\theta^2-t\theta+u=0$, $t,u\in R$. Every full lattice
$M\subset L$ can be multiplied by an element of $L^\times$ to give
\[
 R\cdot1+R\cdot\ell^a\theta,\qquad a\ge0.
\]
Indeed $\mathcal O M$ is principal, also in the split case.
Scale to make it $\mathcal O$. In the local case $M$ then contains
a unit. In the split case the two nonunit conditions define two
proper subspaces modulo $\ell M$, whose union cannot cover a vector
space even over $\F_2$. Divide by a unit in $M$ to include $1$.
Projection to $\mathcal O/R$ proves the assertion. Such independent
scalings preserve both embedding lines and all weight conditions.
\subsection{Integral spanning}
Sort the slots so $a_i\ge a_j$ when $i<j$ and denote their
respective basis vectors by $X_i=1$, $Y_i=\ell^{a_i}\theta$.
Juxtaposition in distinct slots denotes tensor product. For $i<j$
the tensors
\begin{align}
 U_{ij}&=Y_iX_j-\ell^{a_i-a_j}X_iY_j,\label{u}\\
 V_{ij}&=Y_iY_j-\ell^{a_j}tY_iX_j+\ell^{a_i+a_j}uX_iX_j
 \label{v}
\end{align}
are integral in the displayed bases and killed by multiplication.
They belong to the completed lattice of integral divisor classes
by the Lefschetz $(1,1)$ theorem and the algebraic projectors.
Here intersection with a rational subspace commutes with completion,
by taking the kernel of integral linear equations.
The greatest monomials in lexicographic order $Y>X$ have coefficient
one, independently of ramification and conductor.

Use all words in $2n$ letters in which each prefix has at least as
many $Y$'s as $X$'s. Pair each $X$ with the most recent unmatched
$Y$, then pair the remaining $Y$'s consecutively. Use \eqref{u}
for $YX$ and \eqref{v} for $YY$. The product, restored to slot order
and with the Koszul sign corrected, has that leading word with
coefficient one. These products are independent modulo $\ell$.
The number with $j$ letters $X$ is
$\binom{2n}{j}-\binom{2n}{j-1}$ for $0\le j\le n$,
where an out-of-range binomial is zero. Reflect the prefix up to
the first violation to count the excluded words. Summing gives
the full rational rank. Taking products across groups preserves
unit triangularity and gives the product of the ranks. Thus a
maximal minor is a unit, so the products span the saturated lattice.
The integral quotient by products of divisors is finitely generated
and vanishes at every prime. This proves Theorem~\ref{A}.

\begin{prop}[Rudd, common apartment {\cite[\S6]{Ru}}]\label{apt}
For a product of mutually isogenous non-CM complex elliptic curves
the same conclusion holds if, at each prime, the degree-one
lattices in a common rational space admit a simultaneous diagonal
basis up to homothety. This includes any two isomorphism types
in the class, with arbitrary repetitions.
\end{prop}
\begin{proof}
Transport along rational isogenies. The Hodge group of one
non-CM elliptic curve is $\mathrm{SL}_2$. Indeed a connected
reductive proper subgroup here containing the Hodge circle would
be a torus, giving extra endomorphisms. In $2n$ standard factors
the invariant rank is $\binom{2n}n-\binom{2n}{n-1}$, by subtracting
weight two from weight zero using irreducible $\mathrm{SL}_2$
characters. After homothety take bases $e,\ell^{a_i}f$ for shared
vectors $e,f$ and sort as before. The first tensor \eqref{u} is a
multiple of the alternating tensor. The prefix words with $n$
letters of each kind use this tensor alone and give a unit minor
of the required size. Odd tensor degrees have no invariants.
For two lattices simultaneous diagonalisation is the elementary
divisor theorem over $R$.
\end{proof}
\section{A degree-four map and its field}\label{sand}
Let $S$ be a singular K3 surface over an algebraically closed
field of characteristic zero embedded in $\C$. Suppose $S$ has
a model over a subfield $k_0$ with all geometric divisor classes
defined there. We spell out the field needed in the Kummer
sandwich of \cite{SI,Sh,KK}.

\begin{lemma}\label{map}
Over a finite extension of $k_0$ of degree divisible only by $2$
and $3$ there are isogenous CM elliptic curves $E_1,E_2$, all
homomorphisms between them and their endomorphisms, and a dominant
rational map $E_1\times E_2\dashrightarrow S$ of degree four.
Their CM field is $F_S=\Q(\sqrt{-D(S)})$. If $2$ is split or
ramified in $F_S$ the extension can have degree a power of two.
\end{lemma}
\begin{proof}
Use the elliptic fibration with a section and two $\mathrm{II}^*$
fibres supplied by the Shioda--Inose construction for singular K3
surfaces \cite{SI,Sh}. The complete fibre pencil descends because
its line bundle does. Each component and the section descend since
a smooth rational curve of square $-2$ is the unique effective
member of its class. Put the fibres at $0,\infty$. In short
Weierstrass form the coefficients are sections of degrees $8,12$.
The vanishing orders at both ends are at least $4$ and exactly
$5$, respectively, by the Kodaira table. Dividing the coordinates
by $t^2,t^3$ gives
\begin{equation}\label{normal}
 y^2=x^3+A x+B+Ct+D/t,\qquad CD\ne0.
\end{equation}
Choose $J_1,J_2$ by the two equations
\[
 J_1J_2=-A^3/(27CD),\qquad (1-J_1)(1-J_2)=B^2/(4CD).
\]
Their sum and product are known, so a quadratic extension suffices.
Take short elliptic equations with cubics
$f_1(x)=x^3+ax+b$, $f_2(y)=y^3+cy+e$ and $j$-invariants $1728J_i$.
Such models exist over the field of the $J_i$, including at $0,1$.
Write $\Delta_1=-16(4a^3+27b^2)$ and
$\Delta_2=-16(4c^3+27e^2)$. Then the tuple
\[
 (A_0,B_0,C_0,D_0)=(-3ac,864be/64,\Delta_1/64,\Delta_2/64)
\]
gives the same two invariants. Choose $w$ with
$w^{12}=CD/(C_0D_0)$, $w^4=A/A_0$ and $w^6=B/B_0$ whenever the
respective denominators are nonzero. The ratios have compatible
third and second powers by the two identities. When both are
present take $w^2=(B/B_0)/(A/A_0)$. If $A\ne0$ at most two
successive square roots are needed, even when $B=0$. Otherwise
take successive square and cube roots as required. Scaling
coordinates by $w^2,w^3$ and rescaling $t$ by a constant now
identifies the forms since the product of the last coefficients
transforms by $w^{12}$.

For clarity we verify the rational map over a field containing
the two-torsion. The simultaneous sign quotient on the product
has generic plane cubic $z^2 f_1(x)=f_2(y)$ where $z$ is the
ratio of the two vertical coordinates. It has a point $(r,u)$
for roots $r,u$ of the respective cubics. Lines of slope $m$
through this point give the binary quartic with affine polynomial
\[
 9(um^2-rz^2)^2-4(m^3-z^2)\{m(3u^2+c)-z^2(3r^2+a)\}.
\]
This is the discriminant of the residual quadratic in $x-r$.
For coefficients $a_4,b_4,c_4,d_4,e_4$ in descending order,
the invariants in the convention of \cite{Fi} are
\begin{align*}
 I&=12a_4e_4-3b_4d_4+c_4^2=144ac z^4,\\
 J&=72a_4c_4e_4+9b_4c_4d_4-27a_4d_4^2-27b_4^2e_4-2c_4^3\\
  &=-27z^6(\Delta_1 z^2+864be+\Delta_2/z^2).
\end{align*}
The curve is generically smooth since $4I^3-J^2\ne0$ and is
isomorphic to its Jacobian by the point above. In the model
$Y^2=X^3-27IX-27J$ divide the coordinates by $(6z)^2,(6z)^3$.
The resulting surface is the form with subscript zero at $t=z^2$.
The sign quotient and forgetting the square root of $t$ each have
degree two, the latter by geometric integrality of the generic
elliptic fibre. The two cubic splitting fields only require primes
two and three in the extension degree.

The induced pullback embeds $T(S)_\Q$ into
$H^1(E_1,\Q)\otimes H^1(E_2,\Q)$ after resolving base points,
since exceptional and factor classes are algebraic. The embedding
is a similarity of multiplier four. For completeness, a two-plane
of type $(2,0)+(0,2)$ here forces isogenous CM curves. For two
nonisogenous non-CM curves the derived Hodge group is the product
of the two $\mathrm{SL}_2$ groups. Indeed a proper subdirect Lie
algebra would be a graph by simplicity, identifying the two
standard modules and giving a Hodge homomorphism, hence an isogeny.
The connected centre acts trivially in these standard modules.
For a single non-CM factor paired with a CM curve, the derived
group acts on the first factor alone. Any stable two-plane then
has the form of the standard module times a rational line in
the second factor, impossible for its Hodge circle. For isogenous
non-CM curves the tensor splits into dimensions three and one.
For distinct CM fields the independent weight signs give one
orbit of four lines, again irreducible over $\Q$. For equal CM
fields the plane carrying $(2,0)$ has Hodge endomorphism field
their common field, by its two conjugate lines. On a positive
binary rational plane the two isotropic lines are defined over
$\Q(\sqrt{-\det T})$ by the quadratic formula, giving precisely
$F_S$.

Finally, adjoin the CM field and fix the endomorphisms (their
action factors through field automorphisms of order at most two).
The action on the rational homomorphism space between the curves
is now by a finite subgroup of $F_S^\times$, since this space is
a line over $F_S$ and the integral group is finitely generated by
maps defined over finite extensions. The orders divide four or six.
If two is split or ramified, $F_S\ne\Q(\sqrt{-3})$, so $A\ne0$
and these orders are powers of two. In this case we may control the
two-torsion fields before adjoining the cubic roots. The action
on the rational two-adic Tate module commutes with $F_S$ and
therefore lies in $(F_S\otimes\Q_2)^\times$ by rank one. The
eigenvalues are units because the actions and inverses preserve
a lattice. They all reduce to one since the residue fields are
$\F_2$. The image on two-torsion thus contains no element of
order three, so its order divides two in $\mathrm{GL}_2(\F_2)$.
This proves the sharper degree assertion.
\end{proof}

\section{Complex K3 surfaces}\label{complex}
Resolve the maps of Lemma~\ref{map} over $\C$ by point blowups.
In the cohomology of each blown-up surface the new summands are
integral Tate lines generated by total transforms of exceptional
curves. Consequently on the product of resolutions every integral
Hodge class is algebraic by Theorem~\ref{A}, applied to each
remaining subproduct. Pulling back a Hodge class and pushing it
forward multiplies it by $4^m$ by the projection formula.

\subsection{The prime two}
Suppose $D(S)\equiv3\bmod8$. The integral K3 lattice is unimodular
and its primitive divisor and transcendental groups have equal
absolute discriminant. Over $\Z_{(2)}$ they split orthogonally.
The projector to the transcendental part is algebraic there.
Subtract from the diagonal the two point projectors and the
divisor projector given by the inverse intersection matrix.
Write the Gram matrix of $T(S)$ in a basis $v,w$ as
$\left(\begin{smallmatrix}2a&b\\ b&2c\end{smallmatrix}\right)$.
Then $b$ is odd and $4ac-b^2\equiv3$ forces $a,c$ odd.

\begin{lemma}\label{reflect}
For a primitive $v\in T(S)$ with $n=(v,v)/2$ odd, the reflection
$s_v(x)=x-(x,v)v/n$ from $T(S)$ to $T(\overline S)$ is realised
on these summands by an algebraic correspondence over $\Z_{(2)}$.
Here $\overline S$ denotes complex conjugation.
\end{lemma}
\begin{proof}
Identify the integral cohomology groups by the underlying smooth
manifolds. The period lines are exchanged by conjugation. They
are the two isotropic lines in the transcendental plane, which the
reflection interchanges. Extending by the identity on the divisor
space therefore gives a reflective rational Hodge isometry.
The vector is primitive also in the full lattice.

Use the explicit construction of \cite[\S\S1.2--1.3, (1.3)--(1.6)]{Hu}.
In its notation the reflection vector is $v$, the twist is $v/n$,
and the Mukai isometry sends the point class $f$ to a vector of
rank $-n$ by the formula after (1.3). The optional sign on middle
cohomology leaves the rank unchanged. Thus the twisted kernel
$\mathcal E$ has virtual rank $r$ with $|r|=n$, since restricting
the kernel to a point computes the transform of its skyscraper
sheaf. Its derived tensor power $U=\mathcal E^{\otimes n}$ is
untwisted with the compatible cocycles there. Up to a sign the
required class is the bidegree $(2,2)$ K\"unneth component of
\[
 \operatorname{ch}(U)^{1/n}\sqrt{\operatorname{td}(S\times\overline S)}.
\]
In expanding at constant term $r^n$, the linear coefficient
is $1/(n r^{n-1})$. The degree-four term of the Chern character
is $c_1(U)^2/2-c_2(U)$. All terms involving $c_1(U)^2$ vanish
after projecting both sides onto the transcendental parts,
because $H^1(S)=0$ and $c_1(U)$ is a sum of divisor classes
from the two factors. The Todd terms vanish there for the same
K\"unneth reasons. Only the projected $-c_2(U)/(n r^{n-1})$
remains. The second Chern class of an untwisted perfect complex
is an integral cycle class and the denominator is odd.
\end{proof}

Apply the lemma first to $v$ and then to $w$ on the conjugate
surface. The composite $h$ reduces modulo two to a product of
distinct transvections with matrices
$\left(\begin{smallmatrix}1&1\\0&1\end{smallmatrix}\right)$ and
$\left(\begin{smallmatrix}1&0\\1&1\end{smallmatrix}\right)$.
Its characteristic polynomial reduces to $x^2+x+1$. Over the
unramified quadratic extension of $\Z_2$ the two eigenlines
split integrally since their roots differ by a unit. The lines
in characteristic zero are the two period lines after splitting,
since $h$ preserves the Hodge structure and is nonscalar.
Pair tensors for the identity and $h$ span the two mixed words
there by perfect duality and the unit difference. In each even
tensor degree all balanced words factor into such pairs, and
unbalanced words have nonzero Hodge weight. Faithfully flat
descent proves integral generation at two, including the remaining
algebraic slots by the preceding projectors. Together with the
odd-prime result this proves Theorem~\ref{B}.
\section{Finite-field descent}\label{finite}
Pass first to $k_d=\F_{q^d}$. Divisors descend there because
$\operatorname{Pic}^0=0$ and the Brauer group of a finite field is
zero. Use the canonical lift over $W(k_d)$, with fraction field $K$,
and choose an embedding of $K$ in $\C$. By \cite[\S3.2]{Ta} all
line bundles lift. Specialisation identifies the geometric divisor
lattices. Injectivity follows from smooth proper base change and
the injective divisor class map, and every special class lifts.
The complex surface $S$ is singular and $D(S)=|\det N|$ by
unimodularity. All geometric divisor classes have representatives
over $K$.

Under integral comparison and smooth proper base change for
$\ell\ne p$, geometric Tate classes (fixed over some finite
extension) on each power agree with the completed Hodge lattice
of the lift. Indeed, rationally, after fixing divisors the
normalised Frobenius acts on the orthogonal two-plane by an
isometry of infinite order. A finite-order action would contradict
the Tate theorem for divisors \cite{Ch}. An isometry of determinant
$-1$ in dimension two has order two. The powers are therefore
Zariski dense in the one-dimensional special orthogonal torus.
The Hodge circle on the same rational plane also has this torus
as algebraic closure. Both act trivially on divisor and point
slots after twists. This gives equality rationally by K\"unneth
and integrally by intersecting with the common lattice. This step
does not split off $N$ integrally.

Apply Lemma~\ref{map} over $K$ and let $L/K$ be the extension
there. Write $A=E_1\times E_2$ and $\Gamma$ for the graph closure
of the degree-four map. All integral Hodge classes on powers of
$A$ have cycle representatives over $L$. Indeed the divisor
classes come from origins and homomorphisms to dual factors
by the normalised Poincar\'e bundle. For a product this follows
by successively separating the two restrictions to the factors
of a product and using the universal property of the dual on
the remaining rigidified line bundle. Polarisation by the origins
identifies the dual elliptic curves with the curves themselves.
Theorem~\ref{A} now applies.

We detail why the fields of the base points of the rational map
do not intervene. Over $\C$ resolve it as
$A\xleftarrow{\pi}Y\xrightarrow{g} S$. Write $e_j$ for the total
transforms of the exceptional classes and $D_j=g_*e_j$.
On total cohomology the identity
\begin{equation}\label{corr}
 4\,\id=\Gamma_*\Gamma^*-\sum_j D_j\otimes D_j
\end{equation}
follows from $g_*g^*=4\,\id$ and the orthogonal splitting
$\id_Y=\pi^*\pi_*-\sum e_j\otimes e_j$, with tensors acting by
contraction. Each $D_j$ is a divisor class on $S$, so a representative
over $K$ is available even when $e_j$ does not descend. Apply the
external $m$th power of \eqref{corr} to an integral Hodge class.
In each term first contract the designated slots with divisors and
pull the remaining slots back along the graph. This is an integral
Hodge class on a power of $A$. Represent it over $L$, push along
the graphs and insert the other divisor classes. Thus $4^m$ times
the original class is represented over $L$.

Specialise the cycles on the smooth proper lift after base change
to the integers of $L$. Compatibility of specialisation with the
cycle map \cite[\S20.3]{Fu} supplies the desired classes over the
residue field, up to the factor $4^m$. Its extension degree over
$k_d$ divides $[L:K]$. After compositum with any given $k$, the
extension degree over $k$ is still prime to $\ell$ under the
stated hypotheses. Extend coefficients to $\Z_\ell$, transfer
a class fixed over $k$ back to $k$ and divide by this degree and
$4^m$. This proves Theorem~\ref{C}.

\section{Two arithmetic applications}\label{app}
Let $X_p$ be the smooth K3 model over $\F_p$ of
\[
 w^2=x(x-3)(y-1)(y-3)(x^2+y^2-xy-3).
\]
\begin{prop}\label{two}
For $p=19,73$ the conclusion of Theorem~\ref{C} holds at
every odd $\ell\ne p$.
\end{prop}
\begin{proof}
The twisted middle cohomology has fifteen classes with Frobenius
of order dividing two (the rulings and thirteen blowups at nodes
of degree at most two) and the remaining characteristic polynomials
from the central fibre table of \cite{Or}, factored here, are
\begin{align*}
 p=19&:\quad (x-1)^2(x+1)^3(19x^2-10x+19)/19,\\
 p=73&:\quad (x-1)(x+1)^4(73x^2-74x+73)/73.
\end{align*}
The untwisted quadratic has trace prime to $p$, giving one unit
root and one slope two. Equality of the crystalline and
$\ell$-adic Frobenius polynomials gives ordinarity. The Tate
theorem for divisors and nondegeneracy of the divisor space give
rank twenty and $d\mid2$. Indeed any remaining root of unity on
the perpendicular would give a fixed vector over a finite extension.

In the rational two-adic plane the algebra of this nonscalar
rotation is $F\otimes\Q_2$. Indeed in a diagonal basis of norms
$\alpha,\beta$ the skew line is generated by
$\left(\begin{smallmatrix}0&-\beta\\\alpha&0\end{smallmatrix}\right)$,
whose square is $-\alpha\beta$. The difference of the rotation and
its inverse spans this line. The quadratic discriminants after
clearing denominator squares are $-21\cdot8^2$ and $-110\cdot12^2$.
Both quadratic algebras are ramified at two. Apply Theorem~\ref{C}.
\end{proof}

\section{A second transfer at the prime two}\label{orderthree}
Write $U$ for the hyperbolic plane with isotropic basis $e,f$
and $(e,f)=1$. Write $A_2$ for the positive definite even plane
with half-norm $N(x,y)=x^2-xy+y^2$. For an even positive binary
lattice $T$, use the half-norm $Q(v)=(v,v)/2$ and let
$h=\gcd(a,b,c)$ for $Q(x,y)=ax^2+bxy+cy^2$. This is the greatest
common divisor of all values of $Q$ and is independent of the basis.
Consider the conditions
\begin{align}
 &\text{no prime }l\equiv2\bmod3\text{ divides }h,\label{inert}\\
 &Q\text{ represents }1\bmod3\text{ or }3\bmod9.\label{mod9}
\end{align}
In particular the test involves the content and at most $81$
residue pairs.

\begin{lemma}\label{embed}
A primitive embedding $T\hookrightarrow U\oplus A_2$ exists
if and only if \eqref{inert} and \eqref{mod9} hold.
\end{lemma}
\begin{proof}
Primitivity means that reduction is injective at each prime.
For $l\equiv2\bmod3$ the binary norm $N$ is anisotropic modulo
$l$, since the negative of a root of $t^2-t+1$ would give a primitive cube root
of unity. This includes $l=2$. The ambient space admits no
totally singular two-plane. Indeed intersect such a plane with
$e^\perp$. Any nonzero singular vector there must be a multiple
of $e$, so the whole plane lies in $e^\perp$ and is contained
in the line spanned by $e$. This rules out $l\mid h$.

At three the radical of the reduced form is the line of the
$A_2$ vector $(1,-1)$, and the quotient has half-norm
$xy+z^2$. If the reduction of $Q$ does not represent one, its
plane must contain the radical. To see this, a plane disjoint
from it maps to a two-plane in the quotient. A nonsingular
binary form over $\F_3$ represents one, by diagonalising and
using $2+2=1$. A singular two-plane there is the perpendicular
of an isotropic line. Its nonsingular quotient has coefficient
one up to squares, by splitting off a hyperbolic plane from
$xy+z^2$. This proves the claim. A lift of a nonzero radical
vector has norm $Q$ congruent to three modulo nine: in $U$
both coordinates are divisible by three, and in $A_2$ the
gradient of $N$ at $(1,-1)$ is divisible by three. Thus
\eqref{mod9} is necessary.

Conversely write $Q=hQ_0$ with $Q_0$ primitive. We first find a
primitive vector whose value under $Q$ is a product of primes
$1\bmod3$ and possibly a single factor three. We use Weber's
prime representation theorem in its progression form
\cite[Theorem A and Definition 1.1]{Kom}: a positive primitive
binary form taking the value one modulo three represents
infinitely many primes one modulo three. Such a representation
is primitive since the value is prime.

If $3\mid h$, condition \eqref{mod9} gives $v_3(h)=1$ and
$Q_0$ represents one modulo three because $h/3\equiv1\bmod3$.
If $3\nmid h$ and $Q$ represents one modulo three the same
argument applies with $h\equiv1\bmod3$.
In the remaining case $Q_0$ represents three modulo nine but
does not represent one modulo three. We may choose a primitive
representing vector for this congruence by dividing by the
coordinate gcd, a unit modulo three whose square is one there.
Make this the first vector of a basis. In that basis write
\[
 Q_0(x,y)=3A x^2+Bxy+C y^2,\qquad A\equiv1\bmod3 .
\]
We have $3\mid B$, since otherwise the reduced form represents
one by setting $y=1$. Also $3\nmid C$ by primitivity.
The form $A x^2+Bxy+3C y^2$ is primitive: at three use $A$,
at other primes use the primitivity of $Q_0$. It takes the
value one modulo three and hence represents a prime $l\equiv1$
modulo three at some $(x,y)$. Then $3\nmid x$, so $(x,3y)$
is primitive and $Q_0(x,3y)=3l$.

In the Euclidean ring of Eisenstein integers every split prime
is the norm of an element. For each such prime use all its
multiplicity on just one of the two conjugate prime factors
and include the ramified prime at most once. Their product
gives a primitive vector $v\in A_2$ of the desired half-norm:
no rational prime divides both coordinates. Write the original
form in the basis starting with the primitive vector just found
as $a'x^2+b'xy+c'y^2$. The two vectors
\[
                 v+b'f,\qquad e+c'f
\]
have this half-norm form. The minors involving the $e$ coordinate
and either coordinate of $v$ have gcd one, proving primitivity.
\end{proof}

\begin{prop}\label{third}
Let $S$ be a singular K3 surface whose $T(S)$ satisfies
\eqref{inert} and \eqref{mod9}. On $H^2(S,\Z)$ three times the
identity is a sum of divisor products and a correspondence
factoring through the middle cohomology of a K3 surface $Y$
dominated in degree three by an abelian surface of Picard
number four.
\end{prop}
\begin{proof}
By Lemma~\ref{embed} and Garbagnati--Prieto Monta\~nez
\cite[Theorem 1.26]{GP}, there is a symplectic order-three
automorphism $\sigma$ on $S$ whose quotient resolves to the same
K3 surface $Y$ as the quotient of an abelian surface $A$ by
an order-three automorphism. Resolution of either rational map
by point blowups and the projection formula show that the
transcendental space of $Y$ injects into those of $S$ and $A$.
The first has rank at least two by type, and $T(S)$ has rank
two, so $Y$ is singular. For $A$, the invariant holomorphic
two-form and its conjugate give the same two-plane. There is
a small point here: an injection alone does not show that $A$
has Picard number four. The image is a rational Hodge plane
containing $H^{2,0}(A)$ and $H^{0,2}(A)$, hence its perpendicular
has type $(1,1)$ and dimension four. Lefschetz gives the claim.
In particular $A$ is isomorphic to a product of two isogenous
CM elliptic curves by Shioda--Mitani \cite{SM}.

Use the integral graph $\Gamma$ of the rational map from $S$
to $Y$. On the transcendental part the composition
$\Gamma^*\Gamma_*$ is three times the identity, by the
degree formula and equality of the two transcendental ranks.
In detail, for a resolution $S\xleftarrow{\pi}Z\xrightarrow{g}Y$,
$g^*T(Y)_\Q$ is orthogonal to exceptional classes by adjunction,
so $\pi^*\pi_*$ acts on it as the identity. Thus
$\Gamma_*\Gamma^*=3\,\id$ on $T(Y)_\Q$ and the reverse
composition acts as asserted. Both maps preserve algebraic
and transcendental parts. The integral tensor
$3\,\id-\Gamma^*\Gamma_*$ in middle bidegree thus belongs to
$\NS(S)_\Q\otimes\NS(S)_\Q$ rationally. Since $\NS(S)$ is
primitive and a direct summand as an abelian group, its tensor
square is saturated in the ambient tensor square. Therefore
the difference is an integral sum of products of divisors,
even at primes dividing the discriminant. To isolate middle
bidegree use diagonal and point projectors.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thirdtheorem}]
For a product of $m$ such surfaces isolate middle slots using
integral projectors. On each insert the expression for three
times the identity from Proposition~\ref{third}. Contracting
against the divisor factors leaves Hodge classes on a product
of at most $m$ surfaces $Y$. On each remaining factor the
rational map from an abelian surface has degree three. Resolve
these maps by point blowups. The blowup formula and
Theorem~\ref{A} give algebraicity of integral Hodge classes on
the product of the resolutions, including the summands with
exceptional divisors. Pullback followed by pushforward therefore
makes the remaining classes algebraic after multiplication by
$3^m$. Applying the return graphs and inserting the divisors
shows that $9^m$ kills the original cokernel. By
Theorem~\ref{B} it is also killed by $4^m$. These two integers
are coprime.
\end{proof}

For instance every primitive half-norm with $3\nmid D$ passes
the test, because its reduction modulo three is nonsingular.
This includes all forms $x^2+xy+2k y^2$ of determinant $8k-1$
and $x^2+2k y^2$ of determinant $8k$ for $k\ge1$, even when
three divides those determinants, since the first coefficient
is one. Products may mix those families. Conversely
$2x^2+xy+5y^2$ of determinant $39$ fails \eqref{mod9}.
Also $2x^2+2y^2$ fails \eqref{inert}. These are obstructions
to the indicated order-three structure only. They are not
counterexamples to the integral Hodge conjecture.

\section{Changing the lattice away from two}\label{away}
Let $R=\Z_{(2)}$. In this section isometries over $R$ are
rational isometries inducing isomorphisms over $R$, hence
also over $\Z_2$. We use the rationality to act on periods.
The orientation on the transcendental plane is the one defined
by the real and imaginary parts of a holomorphic two-form.

\begin{lemma}\label{oddtransport}
Let $S,S'$ be singular K3 surfaces. An orientation-preserving
isometry $T(S)_R\to T(S')_R$ extends to an $R$-linear Hodge
isometry of the middle cohomologies induced by an algebraic
correspondence over $R$. Its inverse is likewise algebraic.
\end{lemma}
\begin{proof}
Mark both cohomology groups by the same even unimodular K3
lattice $\Lambda$ of rank $22$. Take an $R$-basis of $T(S)_R$
and its image basis. Each pair is linearly independent modulo
two in the ambient lattice, by primitivity. We construct a
product of reflections in vectors of odd half-norm carrying
the first basis to the second, matching one vector at a time.
Denote the current vector and its target by $x,y$. At the
second step write $z$ for the already matched first vector.
Then $(z,x)=(z,y)$, and the reflections at this step must fix $z$.

If $(x,y)$ is odd, $Q(x-y)=2Q(x)-(x,y)$ is odd, and reflection
in $x-y$ works. Otherwise we find $u\in\Lambda_R$ with
\[
             Q(u)\text{ odd},\qquad (u,x),(u,y)\text{ odd},
             \qquad (u,z)=0
\]
where the last equation is omitted at the first step. Indeed,
modulo two the form is nondegenerate alternating. The two
linear functionals on the perpendicular of $z$ (or on the
whole space at step one) are nonzero, since $x,y$ are each
independent of $z$ modulo two. They are equal or independent,
so asking for both values one is consistent. The resulting
affine space has dimension at least $19$. The reduced
half-norm cannot vanish identically on it, since polarising
second differences would make its direction totally isotropic
for the alternating form, of maximal isotropic dimension $11$.
An exact lift perpendicular to $z$ exists by subtracting an
even multiple of a vector pairing to one with the primitive
vector $z$. Reflection in $u$ changes $x$ to $x'$ with
$(x',y)$ odd, and reflection in $x'-y$ finishes the step.
The same argument without $z$ starts the construction.

These reflections preserve $\Lambda_R$. Rescale each vector
by an $R$-unit to a primitive integral vector $b$ of square
$2n$ with $n$ odd. Carry the period forward by the successive
reflections. Every intermediate period is realised by a marked
K3 surface by period surjectivity \cite{Lect};
each is projective since a positive rational $(1,1)$ class
is carried along and can be made integral. The final period
is the period of $S'$ by orientation, since the complex
isotropic line in a positive oriented plane is fixed by that
orientation. Use the prescribed surfaces at the endpoints.

Each step is now a reflective rational Hodge isometry between
projective K3 surfaces. We need an algebraic class on the
\emph{full} middle cohomology, even when the two-primary
discriminant prevents splitting off divisors. As in
Lemma~\ref{reflect}, use \cite[\S\S1.2--1.3]{Hu} with
$m=|n|$. The twist $b/n$ has integral multiple $m b/n$,
so we can use the positive tensor power $V=\mathcal E^{\otimes m}$
also for negative $n$. The signed rank $r$ of the kernel
has $|r|=m$ by the point class formula after (1.3) of \cite{Hu}.
The degree-four term of the root at $r^m$ is
\[
 \frac{c_1(V)^2/2-c_2(V)}{m r^{m-1}}
    +\frac{1-m}{2m^2r^{2m-1}}c_1(V)^2 .
\]
The Todd correction in degree four is pulled back from the
factors and has zero middle component. Write $c_1(V)$ as the
sum of pullbacks of divisor classes $L,L'$, possible since
$H^1$ vanishes. The middle component of $c_1(V)^2$ is
$2L\boxtimes L'$. This cancels every displayed factor two in
the denominators. The middle projection of $c_2(V)$ is
integrally algebraic by the point and diagonal projectors.
Consequently the entire middle component is algebraic over
$R$, correcting the optional sign of the equivalence.
Composition gives the desired isometry. Transposition gives
the inverse by perfect duality.
\end{proof}

\begin{prop}\label{modify}
For an even positive binary lattice $T$ the following are
equivalent.
\begin{enumerate}
\item There is an even positive binary lattice $T'$ admitting
a primitive embedding in $U\oplus A_2$ and isometric to $T$
over $R$.
\item The content of $Q$ is odd and the rational form
$Q\oplus(-N)$ is isotropic.
\end{enumerate}
\end{prop}
\begin{proof}
If (1) holds, the first assertion follows at two as in
Lemma~\ref{embed}. Over $\Q$ the embedded plane intersects
$e^\perp$ in at least a line. A nonzero vector in this
intersection has positive half-norm, which is the Eisenstein
norm of its projection to $A_2$. This proves (2).

Conversely choose $v_2\in T_{\Z_2}$ with $Q(v_2)$ odd.
This is possible by the content assumption. The equation
$N(1,y)=Q(v_2)$ has a solution over $\Z_2$ by Hensel lifting
at $y=0$ with odd derivative. Thus the smooth projective quadric
$Q(v)=N(w)$ has a two-adic point with both vectors integral
and the common value a unit. Its rational points approximate
this point by weak approximation for an isotropic quadric:
projection from a rational point gives a rational parametrisation
on a dense open set, which is also dense locally in the smooth
quadric. One may work projectively and normalise a unit coordinate
to one. Consequently there are $v\in T_R,w\in (A_2)_R$ with
$Q(v)=N(w)$ a unit. Both are primitive over $R$.

Complete $v$ to an $R$-basis of $T_R$ in which the polynomial
is $A x^2+Bxy+C y^2$. The vectors $w+Bf,e+Cf$ in
$(U\oplus A_2)_R$ realise this polynomial and span a primitive
submodule, by the minors involving $e$. Intersect their
rational span with $U\oplus A_2$ to obtain $T'$. By saturation
it embeds primitively, and localising the intersection at two
recovers precisely the given submodule. Hence (1) holds.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{oddchange}]
For each factor use Proposition~\ref{modify} and transport
the orientation to $T'$. By the Shioda--Inose classification
\cite{SI} there is a singular K3 surface with this oriented
transcendental lattice. Its order-three structure follows
from \cite[Theorem 1.26]{GP}. Lemma~\ref{oddtransport},
supplemented by the point correspondences in degrees zero and
four, transfers the integral Hodge assertion at two from the
product of these replacement surfaces to the original product.
Indeed the external products of the correspondences are
mutually inverse on cohomology, preserve Hodge type, and send
algebraic classes to algebraic classes over $R$.
Theorem~\ref{B} treats all odd primes.
\end{proof}

\subsection{An explicit finite test}
For clarity, let $Q=ax^2+bxy+cy^2$, $D=4ac-b^2$, and write
$t_l=t/l^{v_l(t)}$ for the $l$-unit part of a positive integer
$t$. When the content is odd, the rational isotropy test is
equivalent to both of the following.
\begin{enumerate}
\item For every odd prime $l\equiv2\bmod3$ dividing $a$ to
odd order, either $v_l(D)$ is odd or $-D_l$ is a square
modulo $l$.
\item If $v_3(D)$ is odd and $D_3\equiv1\bmod3$, then
$a_3\equiv1\bmod3$.
\end{enumerate}
Indeed, after completing the square the form $Q$ is $a$ times
the norm for the quadratic algebra $\Q(\sqrt{-D})$. The other
form $N$ is the norm for $\Q(\sqrt{-3})$. Use Hasse--Minkowski
and the local Hilbert symbol \cite[Chapters III--IV]{Ser}.
At a place where either algebra splits the equation has a
nontrivial solution. For two distinct nonsplit quadratic
algebras over a local field the norm groups are different
index-two subgroups by nondegeneracy of the Hilbert symbol.
Their product is the whole group, so again a solution exists.
If they coincide, $a$ must lie in the common norm group, and
this suffices. The real condition holds by positivity and the
two-adic one by the construction above. For odd $l\ne3$ the
Eisenstein algebra is either split or unramified quadratic.
In the latter case the norms are precisely elements of even
valuation, and the other algebra is the same when $v_l(D)$ is
even and $-D_l$ is nonsquare. At three the two algebras coincide
exactly when $D/3$ is a square in $\Q_3$. Here three itself
is a norm, and a unit is a norm exactly when its residue is
one, by reducing $x^2+3y^2$ and lifting squares. These give
the displayed tests.

For example $Q=5(x^2+y^2)$ fails the primitive-embedding
criterion but is isometric over $R$ to $x^2+y^2$ by the
matrix $\left(\begin{smallmatrix}1&-2\\2&1\end{smallmatrix}\right)$
of determinant five. There is also an infinite family of odd determinants gained
by the replacement. For $k\ge0$ put
\[
 Q_k=2x^2+xy+(8+27k)y^2,\qquad D_k=9(7+24k).
\]
Modulo nine this is $2(x+7y)^2$, so it fails \eqref{mod9}.
Yet $v_3(D_k)=2$ and $a=2$ has no odd prime divisor.
Theorem~\ref{oddchange} thus treats all mixed products
from this family. In contrast $2x^2+xy+5y^2$ of determinant
$39$ fails the condition at three. Thus even odd determinant
alone does not guarantee this transfer. The obstruction is
to the replacement method and gives no nonalgebraic class.

\section{A multiplier of five and determinant thirty-nine}\label{fivechange}
Keep $R=\Z_{(2)}$ and $N(x,y)=x^2-xy+y^2$. The rational
norm test can change under an odd similarity. The
symplectic quotient construction for similarities is classical
(see \cite[\S2]{VarSim}). Here we need both a prescribed
multiplier and control of the integral lattice at two.

\begin{lemma}\label{fivemodel}
For every singular K3 surface $S$ there exists a singular
K3 surface $X$ with an order-five symplectic automorphism
and an oriented isometry $T(X)_R\simeq T(S)_R$.
\end{lemma}
\begin{proof}
Write $T=T(S)$ with half-norm $Q=ax^2+bxy+cy^2$.
Take the sublattice $5T\subset T$ with its induced form
and orientation, so its half-norm in the scaled basis is $25Q$.
The inclusion is an isometry after localisation at two.

Use the action of a symplectic automorphism of order five
on the K3 lattice $\Lambda$. The fixed lattice is
$U\oplus U(5)\oplus U(5)$ by \cite[Theorem 4.1]{GSprime}.
For the two scaled hyperbolic planes let the bases be $e_i,f_i$
with $(e_i,f_i)=5$. The two vectors
\[
             e_1+5a f_1,\qquad e_2+5b f_1+5c f_2
\]
realise $25Q$, with a unit minor in the $e_1,e_2$ rows.
The fixed lattice is primitive as the kernel of an integral
endomorphism, so this embeds $5T$ primitively in $\Lambda$.

Choose the period given by the oriented plane spanned by these
vectors. By period surjectivity \cite[Ch.~7]{Lect} it is realised
by a marked K3 surface $X$. Its divisor lattice is the integral
orthogonal complement, has signature $(1,19)$ and contains a
positive class. Thus $X$ is projective and $T(X)=5T$ under the
marking. The orthogonal complement of the fixed lattice in
$\Lambda$ is primitive in $\NS(X)$, being primitive already in
$\Lambda$. Nikulin's symplectic action criterion, in the form
\cite[Theorem 2.2]{GScriterion}, therefore gives the required
automorphism. This last step ensures existence on the surface
itself without assuming that a chosen marked action preserves
its ample chamber.
\end{proof}

\begin{introtheorem}[Two multipliers]\label{fivecriterion}
Let $S_i$ be singular complex K3 surfaces with half-norms $Q_i$
of odd content. Suppose for every $i$ that at least one of $Q_i$
and $5Q_i$ represents a positive rational number represented by
$N$ over $\Q$. The integral Hodge conjecture holds in every
degree on $\prod_i S_i$, with arbitrary repetitions.
\end{introtheorem}
\begin{proof}
Theorem~\ref{B} deals with odd primes, so work over $R$.
Keep factors satisfying the first test. For each remaining
factor $S$ replace it first by $X$ of Lemma~\ref{fivemodel}.
Lemma~\ref{oddtransport} and the outer degree projectors
allow this replacement by mutually inverse cohomological
correspondences over $R$.

Let $Y$ be the minimal resolution of the symplectic quotient
of $X$. It is a K3 surface \cite[Ch.~15, Prop.~3.11]{Lect}.
Write $\Gamma$ for the graph of the degree-five rational
map from $X$ to $Y$. On transcendental lattices both maps
$\Gamma^*,\Gamma_*$ are integral and preserve the Hodge
structures, since their adjoints take divisors to divisors.
For a resolution $X\xleftarrow{\pi}Z\xrightarrow{g}Y$, the
pullback $g^*T(Y)$ is perpendicular to all $\pi$-exceptional
curves by adjunction. Thus $\pi^*\pi_*$ is the identity there
and $\Gamma_*\Gamma^*=5\,\id$ on $T(Y)$.
In particular $T(Y)$ has rank at most two and contains the
holomorphic and antiholomorphic lines after complexification.
It has rank two, and $\Gamma^*\Gamma_*=5\,\id$ on $T(X)$
by equality of ranks and torsion freeness.
It follows that $\Gamma_*:T(X)_R\to T(Y)_R$ is an isomorphism
and multiplies the form by five. In this basis the half-norm
on $T(Y)_R$ is $125Q$, where $Q$ is the original half-norm
of $S$. This has odd content locally and is rationally isometric
to $5Q$. Theorem~\ref{oddchange} applies to every product of
the resulting surfaces $Y$ and the factors kept initially.

It remains to transfer arbitrary integral classes over $R$.
On the middle cohomology of $X$, the difference
$5\,\id-\Gamma^*\Gamma_*$ annihilates the transcendental
plane and preserves divisors. Its middle tensor therefore lies
in $\NS(X)^{\otimes2}$ rationally and hence integrally by
primitivity, as in Proposition~\ref{third}.
Insert this decomposition, divided by the unit five, in
each replaced middle slot. The terms factoring through
divisors give contractions against integral algebraic classes,
and the other terms factor through $Y$. After projecting
degrees zero and four by points, every term thus reduces to
a Hodge class over $R$ on a subproduct already treated.
The return correspondences give algebraicity over $R$.
Together with Theorem~\ref{B} this proves the assertion.
\end{proof}

For a family exhibiting the change take
\[
          Q_k=(2+18k)x^2+xy+5y^2,\qquad
          D_k=39+360k,\qquad k\ge0 .
\]
Here $v_3(D_k)=1$, $D_k/3\equiv1\bmod3$, and the first
coefficient is two modulo three. The rational test for $Q_k$
fails at three. Also $D_k\equiv7\bmod8$. Yet $5Q_k(0,1)=25=N(5,0)$.
For $k=0$ one obtains all powers of the previously excluded
form $2x^2+xy+5y^2$. In fact every determinant-$39$ plane
is covered. Up to changing orientation, reduction gives
$0\le b\le a\le c$ and $3a^2\le39$. Substituting the three
possible values of $a$ in $4ac-b^2=39$ gives exactly
$(1,1,10),(2,1,5),(3,3,4)$. The first and third represent
one and four respectively. Changing the sign of $b$ does
not affect either norm test. All these factors may be mixed.

\section{Even content with odd primitive determinant}\label{kumsec}

For $T_i=T(S_i)$ put $e_i=v_2(\gcd(a_i,b_i,c_i))$ for its
half-norm $Q_i$, and $K_i=\Q(\sqrt{-D_i})$ with $D_i=\det T_i$.
We give a different argument when the middle lattice does
not split integrally into divisor and transcendental parts.

\begin{introtheorem}[Equal levels in each field]\label{kumthm}
Let $S_i$ be singular complex K3 surfaces. Assume $e_i\ge1$,
$D_i/4^{e_i}$ odd, and $e_i=e_j$ whenever $K_i=K_j$.
Then the integral Hodge conjecture holds on $\prod_i S_i$
in all degrees. In particular the assertion holds on every
power of any single surface with the first two properties.
Additional factors as in Theorem~\ref{fivecriterion} may be
included if their quadratic fields are distinct from those
of all the $S_i$.
\end{introtheorem}

\subsection{A lattice of homogeneous tensors}
Let $\mathcal R$ be a discrete valuation ring with uniformiser
two, fraction field $F$, and let $q=2^e$ for $e>0$. In each
of $m$ slots take a free module of rank two with basis $z_i,v_i$
and put $u_i=v_i+qz_i$. In this subsection products denote
tensors in labelled slots, with the natural permutation back
to the given order. Over $F$ fix the span of words containing
$r$ letters $u$ and $m-r$ letters $v$. Its intersection with
the tensor product over $\mathcal R$ is generated by products
of single letters and brackets
\[
        [ij]=\frac{u_i v_j-v_i u_j}{q}=z_i v_j-v_i z_j
\]
with exactly $r$ letters $u$, counting each bracket once.

Indeed, for $0\le j\le\min(r,m-r)$ choose $j$ right endpoints
so no initial segment contains more chosen than unchosen
positions. Match each chosen position to the nearest available
earlier unchosen one. Use a bracket for each pair in increasing
endpoint order, and put $u$ at the first $r-j$ unmatched positions
and $v$ elsewhere. Modulo two each product is homogeneous in
the $z$ letters of degree $j$. The lexicographically greatest
increasing list of $z$ positions in its expansion is exactly
the list of chosen endpoints, with unit coefficient. Hence
all these products are independent modulo two.
The number for each $j$ is $\binom mj-\binom m{j-1}$,
where the second binomial is zero at $j=0$. Indeed reflecting
the initial segment through the first excess of chosen positions
bijects the forbidden lists with arbitrary lists of size $j-1$.
Summing gives $\binom mr$, the rational dimension. A unit minor
implies saturation, proving the assertion.

\subsection{Kummer models and pair correspondences}
Fix one field $K$ in the theorem and the common $e$ in its
group of factors. Put $q=2^e$. Each surface is a Kummer
surface. More precisely let $Ax^2+Bxy+Cy^2=Q_i/2$ with
$\Delta=B^2-4AC$, and take
\[
 \tau=\frac{-B+\sqrt{\Delta}}{2A},\qquad
 \tau'=A\tau+B,\qquad
 \mathcal A_i=E_\tau\times E_{\tau'},\quad
 E_w=\C/(\Z+\Z w).
\]
Choose the orientation in the Shioda--Mitani construction
\cite{SM} so that $T(\mathcal A_i)$ has this oriented half-norm.
The formula $T(\operatorname{Km}(\mathcal A_i))\simeq
T(\mathcal A_i)(2)$ of \cite[Proposition 4.3]{MorrKm}
and the classification \cite{SI} identify the Kummer surface
with $S_i$. Here $(2)$ multiplies the form by two.

For the first elliptic curve divide $A,B,C$ by their gcd
to obtain $A_0,B_0,C_0$. The primitive discriminant is odd.
We may and do choose an oriented basis with $A_0$ odd:
choose a primitive vector with odd primitive value modulo two
and complete it to a basis. Then $A_0\tau$ is an algebraic
integer acting on the first period lattice, by the quadratic
equation. Its discriminant is odd, so its two conjugates
differ by a unit at two. In $K\otimes\Q_2$ the first lattice
completed at two is therefore the full integer ring
$\mathcal O_K\otimes\Z_2$. The second completed lattice is
$\Z_2+2^{e-1}(\mathcal O_K\otimes\Z_2)$ by the formula for
$\tau'$. Thus the respective elliptic lattices for different
surfaces in this group coincide locally at two.
An odd integer clearing the remaining denominators sends
each source lattice into the corresponding target lattice
with odd index. The resulting product isogeny has odd degree
and commutes with inversion, giving a dominant rational map
of the same degree between the Kummer surfaces by the two
degree-two quotient maps.

Resolve its graph as in Lemma~\ref{fivemodel}'s application
to the order-five quotient. Pullback and pushforward are
mutually inverse up to the odd degree on transcendental
planes, and are integral there. On any one Kummer surface
the endomorphism $(A_0\tau,\id)$ also descends to a rational
self-map. Its graph acts by the two conjugate eigenvalues
on the transcendental plane for pullback, as is seen on
holomorphic and antiholomorphic two-forms by the quotient
map. This endomorphism need not have odd degree.

Work over the integer ring $\mathcal R$ of a finite unramified
extension of $\Q_2$ splitting $K$, possible by the odd
primitive discriminant. The two period lines split the
transcendental lattice over $\mathcal R$ because the two
eigenvalues differ by a unit. Their projectors on this lattice
are restrictions of algebraic correspondences on the full
middle cohomology, by linear interpolation of the self-map
and the identity. We do not require them to annihilate
divisors. Composing with the odd-degree graphs above gives
correspondences between any two factors of the group with
a unit on one period line and zero on the other. Here we
label the lines consistently using the embeddings of $K$,
since the odd-degree graphs preserve holomorphic forms.

\subsection{The gluing at two}
Write $L=H^2(S_i,\mathcal R)$, $M=\NS(S_i)_{\mathcal R}$,
$T=(T_i)_{\mathcal R}$ and take generators $t_+,t_-$ of the
two period lines in $T$. Each is isotropic and their pairing
is $q$ times a unit, since the form divided by $q$ is unimodular.
Thus $T^\vee=q^{-1}T$. The projection $L\to T^\vee$ is
onto by primitivity of $T$ and unimodularity of $L$, with
kernel $M$. Lift $t_\pm/q$ to $(t_\pm+n_\pm)/q$ in $L$
with $n_\pm\in M$. The vectors $n_+,n_-$ are independent
modulo two in $M$: a relation would give the same relation
on $t_+,t_-$ modulo two in $L$, impossible by primitivity.
Extend them to a basis of $M$. Consequently $L$ is the
direct sum of a divisor module and the two free blocks
\[
     B_\pm=\mathcal R n_\pm+
                 \mathcal R (t_\pm+n_\pm)/q .
\]
These are decompositions for the lattice calculation, with
no assertion that the block projectors are algebraic.

The period lines are defined over $K$ by the displayed
endomorphisms. After scalar extension, rational Hodge tensors
in the middle slots are exactly the span of balanced words
in $t_+,t_-$ and divisors, with equal counts of both signs.
Indeed this span is stable under conjugation and descends,
and over $\C$ the counts are exactly the condition of
middle Hodge type. Intersect with the integral lattice after
the flat scalar extension. The direct sum above respects these
weights, so it suffices to treat a prescribed choice of one
block per slot, omitting any pure divisor slots.

In a positive block take $u=t_+$, $v=-n_+$.
In a negative block take $u=-n_-$, $v=t_-$. In both cases
$v,(u-v)/q$ form a basis. Balance is precisely homogeneity
with $r$ equal to the number of negative blocks. Apply the
bracket calculation. For opposite signs $i,j$ in that order,
\[
        [ij]=(t_{i,+} t_{j,-}-n_{i,+} n_{j,-})/q
\]
is algebraic. In fact a pair correspondence constructed
above has transcendental component a unit times
$t_{i,+}t_{j,-}/q$, by duality and the pairing on $T$.
Here we take the middle component using point projectors
and the diagonal. With the first factor acting by duality we
transport the minus line of $i$ to the minus line of $j$.
After rescaling, its difference from the bracket is integral
and lies rationally in the tensor product of the divisor
spaces. That tensor product of integral divisor lattices
is saturated, proving the assertion.

Assign charges $1,-1,0$ to $t_+,t_-$ and the divisors.
A same-sign bracket has charge that sign. Each product
from the homogeneous calculation has total charge zero,
so the charged factors can be paired with factors of the
opposite charge. Two opposite singletons give the algebraic
tensor $t_{i,+}t_{j,-}=q[ij]+n_{i,+}n_{j,-}$.
A positive bracket and a negative singleton reduce to
opposite brackets and divisors by
$[ij]v_k=[ik]v_j-[jk]v_i$, and the reversed case uses
the corresponding identity with $u$. Finally
\[
             [ij][kl]=[ik][jl]-[il][jk]
\]
handles opposite charged brackets. All identities are integral
since the same $q$ occurs throughout this group. Thus the
entire integral Hodge module over $\mathcal R$ is algebraic,
and faithful flatness gives the assertion at two.

\begin{proof}[Completion of Theorem~\ref{kumthm}]
For several distinct imaginary quadratic fields take their
compositum. A rational Hodge tensor has each of its words
balanced separately in every field. Indeed if $d_K$ is the
signed count for a word in field $K$, all its conjugates
have middle type, so $\sum_K\chi_K(g)d_K=0$ for every
Galois element $g$, where $\chi_K$ is the quadratic character
of $K$. Distinct characters are orthogonal. Here the period
lines for arbitrary singular surfaces are defined over their
quadratic fields by solving the binary isotropy equation.
Conversely the span of separately balanced words descends
and consists of Hodge tensors. Hence the rational space is
the tensor product of the fieldwise Hodge spaces. The same
is true integrally by taking the saturated intersections
in each group, which are direct summands of free modules.
Apply the preceding argument in each Kummer group and
Theorem~\ref{fivecriterion} in the other groups. The point
projectors account for degrees zero and four and
Theorem~\ref{B} treats odd primes.
\end{proof}

\section{Unequal contents and products on proper subcollections}
\label{sec:unequalcontent}

Throughout this section assume $e_i\ge1$ and $D_i/4^{e_i}$ odd,
as in Section~\ref{kumsec}, allowing different $e_i$ in a single
quadratic field. A class supported on a set of positions means
a pullback from that subproduct. We distinguish the generation
of integral Hodge classes by classes on fewer positions from
the surjectivity of the cycle map.

\begin{lemma}[Weighted brackets]\label{lem:weightedkum}
In a group of factors with common field $K$, order the positions
so $e_1\ge\cdots\ge e_m$. Put $q_i=2^{e_i}$ and
$q_{ij}=2^{\min(e_i,e_j)}$. Use the splitting ring $\mathcal R$
and the two blocks per position of Section~\ref{kumsec}, using
$q_i$ in the gluing at position $i$. In any chosen signs put
$z_i=(u_i-v_i)/q_i$ as there. Replace the common-denominator
brackets by
\[
 [ij]=\frac{u_i v_j-v_i u_j}{q_{ij}}
       =\frac{q_i}{q_j}z_i v_j-v_i z_j
       \qquad(i<j),\qquad [ji]=-[ij].
\]
Then the same endpoint prescription gives a basis of the saturated
homogeneous lattice. Every bracket between opposite signs is
algebraic over $\mathcal R$.
\end{lemma}

\begin{proof}
In the expansion modulo two, all unmatched letters become $v$.
A bracket always has a unit coefficient on the right endpoint.
Its other term moves the $z$ strictly to the left or vanishes.
Thus in degree $j$ in the $z$ letters the largest increasing
index list is still the prescribed list of $j$ right endpoints,
with unit coefficient. Different $j$ give disjoint degrees.
The count and saturation argument in Section~\ref{kumsec}
therefore applies.

For the second assertion take $i<j$. In the Kummer construction
of Section~\ref{kumsec}, the first elliptic lattices agree at
two and the second lattice at $i$ is contained in that at $j$
with index $2^{e_i-e_j}$. Indeed in the local integer ring
with basis $1,\theta$ the two lattices have second generators
$2^{e_i-1}\theta$ and $2^{e_j-1}\theta$. Clearing the remaining
denominators by an odd integer gives a product isogeny from
$i$ to $j$ of degree $d$ with $v_2(d)=e_i-e_j$. It descends to
a rational map of Kummer surfaces of the same degree. With
$f^*$ denoting its graph pullback, we have on the transcendental
planes
\[
       \frac{(f^*x,f^*y)_i}{q_i}
             =\frac{d q_j}{q_i}\frac{(x,y)_j}{q_j}.
\]
This follows by resolving the map as before, since pullbacks
of transcendental classes are orthogonal to the exceptional
curves. Both divided pairings are unimodular and $d q_j/q_i$
is a unit. Taking determinants proves that $f^*:T_j\to T_i$
is an isomorphism at two, preserving the two period labels.
Precompose with the correspondence selecting one line at $j$.
By duality with the opposite line at $j$, its middle tensor
has transcendental part a unit times
$t_{i,+}t_{j,-}/q_j$ or $t_{i,-}t_{j,+}/q_j$ as required.
Subtracting the corresponding rescaled tensor from the desired
bracket leaves an integral tensor rationally in the divisor
product. Saturation of that product proves the claim.
\end{proof}

\begin{prop}[One exceptional position]\label{prop:onehigherkum}
The conclusion of Theorem~\ref{kumthm} still holds when, in
each group with a common quadratic field, at most one position
has $e_i$ greater than the minimum for that group. The additional
factors allowed there can again be included.
\end{prop}
\begin{proof}
In any subcollection of at least two positions in one group,
all $q_{ij}$ have the same value. The two singleton identities
and the Pl\"ucker identity of Section~\ref{kumsec} use only
equality of the bracket denominators. The weighted basis and
the algebraicity of its opposite-sign brackets from
Lemma~\ref{lem:weightedkum} therefore give the same reduction.
The argument for different fields and for odd primes is unchanged.
\end{proof}

\subsection{The integral quotient on three and four positions}
For a product of $m$ surfaces with the same $K$ write
$\mathcal H_m$ for the integral Hodge classes in
$\bigotimes_{i=1}^m H^2(S_i,\Z)$, and $\mathcal P_m$ for the
subgroup generated by external products of integral Hodge
classes along partitions into at least two nonempty parts,
taking the middle degree in each position. This equals the
projection to this multidegree of the subring generated by
classes on proper subproducts. Indeed the integral K\"unneth
projectors preserve Hodge type, and $H^1=H^3=0$ on each
surface. For a cup product to contribute to degree two in a
position, exactly one factor must supply degree two there
and every other factor must supply degree zero. This also
accounts for products of classes on overlapping subsets.

\begin{prop}\label{prop:properkum}
Order the exponents decreasingly as in Lemma~\ref{lem:weightedkum}.
Then
\[
  (\mathcal H_m/\mathcal P_m)\otimes\Z_2
       \simeq (\Z/2^{c_m}\Z)^2,\qquad
 c_3=e_2-e_3,\qquad c_4=\min(e_2-e_3,e_4)
\]
for $m=3,4$, respectively. For $m>4$ the quotient at two
vanishes. In particular the Hodge ring over $\Z_2$ is generated
by classes on at most four positions.
\end{prop}

\begin{proof}
Extend to $\mathcal R$. The decomposition into pure divisor
summands and signed blocks from Section~\ref{kumsec} respects
the balance condition after extending scalars. It is compatible
with external products on disjoint positions. Thus one may
project each input independently to its blocks, and compute
the quotient as a direct sum over signs. A pure divisor summand
splits off as a singleton. We omit such summands.

In three positions with signs $++-$ put
$w_i=u_i\prod_{j\ne i}v_j$. Balance means exactly one $u$.
A basis is
\[
 w_3,\qquad (w_1-w_2)/q_2,\qquad (w_1-w_3)/q_3 .
\]
Indeed the last two vectors are the brackets with left endpoint
one times the remaining $v$, with right pivots two and three.
The product lattice in this block is generated by
\[
 w_3,\qquad (w_1-w_3)/q_3,\qquad (w_2-w_3)/q_3 .
\]
To see exhaustion, the singleton in a partition must be a
divisor. A same-sign pair then contributes only divisors and
an opposite pair has the two generators given by its divisor
word and its bracket. Subtracting the last two generators
exhibits index $q_2/q_3$ and cyclic quotient. If the unique
negative position is $s=1$ or $2$, the two available mixed
brackets have denominators $q_2,q_3$. Taking $w_s$ and the two
differences $(w_i-w_s)/q_{is}$ for $i\ne s$ gives a saturated
basis: the difference involving position three pivots there,
and the remaining difference has a unit in position two.
Interchanging all signs and interchanging $u$ and $v$ up to
sign carries the calculation to the opposite patterns.
Constant signs give only divisors. This proves the triple formula.

In any number of positions the weighted basis words have
singletons of charge zero or $\pm1$ and brackets of charge
zero or $\pm1$, with total charge zero as in Section~\ref{kumsec}.
Leave the neutral factors alone and pair the charged factors
with opposite charges. Each resulting integral balanced tensor
uses at most four positions. Thus for $m>4$ every basis word
belongs to the product lattice. For $m=4$ the only possible
exception is the product of a positive and a negative bracket.
Write the three pairings in increasing order within each bracket.
Their unnormalised products, obtained by multiplying by
\[
              q_2q_4,\qquad q_3q_4,\qquad q_4q_3
\]
for $12|34$, $13|24$, $14|23$, respectively, satisfy the
ordinary three-term Pl\"ucker identity. If the same-sign
pairing is the second or third, the identity resolves it
integrally into the two mixed pairings, since $q_2/q_3$ is
integral. Thus only $++--$ and its reversal need be considered.

In $++--$ the quotient is generated by $C=[12][34]$.
The identity gives $(q_2/q_3)C\in\mathcal P_4\otimes\mathcal R$.
Also
\[
             q_4 C=([12]v_4)u_3-([12]v_3)u_4 .
\]
Both terms on the right are
products of a balanced triple and a divisor.
Conversely take the coefficient of $v_1z_2v_3z_4$ in the
tensor basis. Its value on $C$ is one. Its value on any
proper product is divisible by $2^{c_4}$. Indeed expand each
part by the weighted basis. A $z$ supplied by any singleton
costs a factor divisible by $q_4$. Otherwise two brackets
supply the two $z$ letters, hence there must be two balanced
pairs. In such a crossing of signs the $z_2$ term costs
$q_2/q_3$ or $q_2/q_4$. This proves the claimed order.
The reversed signs give the other copy. Finally the elementary
divisors over $\Z_2$ can be read after unramified extension,
which preserves the uniformiser and valuations.
\end{proof}

\begin{prop}[Algebraic classes of unbounded order modulo proper products]
\label{prop:orderskum}
For $m=3,4$ and every $h>2m$ there are products of $m$
singular K3 surfaces admitting an integral algebraic class of
order at least $2^{h-2m}$ modulo products of integral Hodge
classes from proper subproducts.
\end{prop}
\begin{proof}
Use the oriented positive even lattices with half-norms
$2^{e_i}(x^2+xy+y^2)$, realised by singular K3 surfaces
by \cite{SI}. The common field is $\Q(\sqrt{-3})$.
Take exponents $(h+1,h+1,1)$ for three positions and
$(2h,2h,h,h)$ for four. Proposition~\ref{prop:properkum}
gives $c_m=h$. The finitely generated integral quotient has
rank zero by its completion at two. Choose a lift of an element
of order $2^h$ in its two-primary part. Theorem~\ref{B} makes
$4^m$ times that lift algebraic, with the claimed order.
The order is taken in the quotient by products. The class maps
to zero in the cokernel of the cycle map by construction.
\end{proof}

\begin{prop}[An exponent for arbitrary levels]\label{pb:levels}
For a single field under the hypotheses of
Section~\ref{sec:unequalcontent}, allow all positive $e_i$ in
decreasing order. The two-primary cokernel of the cycle map
on the product is killed by $2^w$, where
\[
 w=\min\left(2m,\sum_{j=1}^{\lfloor m/2\rfloor}
                       (e_{2j}-e_m)\right).
\]
For products of groups indexed by distinct fields one may
add these exponents.
\end{prop}
\begin{proof}
In a weighted basis word replace each bracket with the same
numerator divided by $2^{e_m}$. The cost in powers of two
for a pair $(i,j)$ is $\min(e_i,e_j)-e_m$. The $k$th largest
minimum in disjoint pairs cannot exceed $e_{2k}$ since that
would require $2k$ entries strictly above $e_{2k}$.
The same bound applies when some slots were omitted.
The resulting brackets now have a common denominator. Reduce
balanced products by the singleton and Pl\"ucker identities
of Section~\ref{kumsec}. All the resulting opposite brackets
are integral multiples of algebraic ones by
Lemma~\ref{lem:weightedkum}, and all neutral singletons are
divisors. Pairs of charged singletons give integral multiples
of opposite brackets plus divisor products. This proves the
sum bound. The other bound is Theorem~\ref{B}, and the
separation by quadratic characters in Section~\ref{kumsec}
proves the assertion for several fields.
\end{proof}
\section{Densities of the norm tests}\label{densities}
There are two different counting questions. We first order
reduced triples by determinant, then count determinants for
which all relevant triples are covered. Call $D>0$ admissible
if $D\equiv0,3\bmod4$. These are exactly the possible
determinants, since $4ac-b^2=D$ has a solution with $a=1$
and $b$ equal to zero or one. Call a triple primitive if
$\gcd(a,b,c)=1$. For a prime $l$ write $D_l=D/l^{v_l(D)}$.
Define two conditions on the determinant:
\begin{align*}
 \mathcal A(D)&:\quad v_3(D)\ \text{odd},\qquad D_3\equiv1\bmod3,\\
 \mathcal B(D)&:\quad v_5(D)\ \text{even},\qquad -D_5\
                         \text{nonsquare modulo five}.
\end{align*}
In the following statements a triple passes if it satisfies
the hypotheses of Theorem~\ref{fivecriterion}. The densities
describe sufficient criteria for algebraicity. Failure to pass
does not exhibit a nonalgebraic class.

\begin{introtheorem}\label{densforms}
Among primitive triples $0\le b\le a\le c$, $a>0$,
$0<4ac-b^2\le X$, the limiting fraction that pass is
\[
                         \frac{3161}{3224}.
\]
The total number of such primitive triples is asymptotic to
$\pi X^{3/2}/(36\zeta(3))$.
\end{introtheorem}
\begin{proof}
At every odd prime $l$ a primitive form represents a unit
over $\Z_l$. In the local test of Section~\ref{away} choose
such a vector as the first basis vector. This local choice
is legitimate because replacing the represented first value
changes the norm coset by a norm from the same quadratic
algebra. Thus the rational norm condition for $Q$ can fail
only at three. It fails precisely if $\mathcal A(D)$ holds
and the nonzero values of $Q\bmod3$ are nonsquares.
Indeed the latter reduction has rank one under $\mathcal A(D)$.
Multiplication by five reverses this unit class at three,
preserves odd content and changes the determinant by a square.
It introduces just one possible obstruction, at five, precisely
under $\mathcal B(D)$. Hence the combined test fails exactly
at the intersection of the stated obstruction at three with
$\mathcal B(D)$.

For the distribution at an odd prime $l$ condition on the
triple being nonzero modulo $l$. Among $l^3-1$ choices there
are $l^2-1$ of rank one: each of the $l+1$ linear directions
gives $l-1$ nonzero multiples of a square, half in either
unit class. At any such reduction an outer coefficient is
a unit. Varying the opposite outer coefficient shows that
$D$ is uniform in $l\Z_l$ for lifts of this reduction.
In particular, conditional on rank one, the probability of
$v_l(D)=j\ge1$ is $(1-1/l)l^{1-j}$, with independent uniform
unit residue. The obstruction at three has probability
\[
     \frac8{26}\cdot\frac12\cdot\frac34\cdot\frac12
       =\frac3{52}.
\]
At five the rank-two anisotropic reductions number
$5\cdot4^2/2=40$: choose nonzero first coefficient, arbitrary
middle coefficient and nonsquare discriminant. Rank-one
reductions contribute when the valuation is positive even
and the negative unit part is nonsquare. The total probability
of $\mathcal B(D)$ is
\[
                 \frac{40}{124}+\frac{24}{124}
                         \cdot\frac16\cdot\frac12=\frac{21}{62}.
\]

Here is the passage to ordered triples. With $t=b/a$ the
volume of the unscaled real region at $X=1$ is
\[
 \int_0^1\int_0^{1/\sqrt{4-t^2}}
     \frac{1-(4-t^2)a^2}{4}\,da\,dt
   =\frac16\int_0^1\frac{dt}{\sqrt{4-t^2}}=\frac{\pi}{36}.
\]
For $a\le\varepsilon\sqrt X$ the lattice count is
$O(\varepsilon X^{3/2})$ for $0<\varepsilon<1$:
there are $a+1$ choices for $b$ and
$O(X/a)$ for $c$. Away from this cusp, rescaling by $\sqrt X$
gives a bounded region of boundary measure zero. Riemann sums
on any fixed congruence classes thus give their uniform densities.
The same estimates give $O(Y^{3/2})$ triples for bound $Y\ge1$.
The contribution of triples divisible by a common prime $l>M$
is at most $O(X^{3/2}\sum_{l>M}l^{-3})$ by scaling.
This gives the primitive density $1/\zeta(3)$ and independence
of the local primitive conditions by Chinese remaindering.
Truncating the two valuations at a fixed bound and then letting
it grow is justified by the geometric tails above. The desired
fraction is $1-(3/52)(21/62)$.
\end{proof}

\begin{introcorollary}\label{densprimdet}
For a set of relative density $91/96$ among admissible $D$,
all primitive planes of those determinants pass simultaneously.
The same relative density holds upon restricting to negative
fundamental discriminants $-D$. In particular there is a set
of positive integers $D$ of absolute density $91/(32\pi^2)$
for which all planes pass, with arbitrary mixed products.
\end{introcorollary}
\begin{proof}
Take all admissible $D$ outside $\mathcal A(D)\cap\mathcal B(D)$.
For unrestricted positive integers the two events have
probabilities $1/8$ and $5/12$: odd valuation at three
has probability $1/4$, even valuation at five has probability
$5/6$, and each prescribed unit class has probability $1/2$.
They are independent of each other and the restriction
modulo four, by truncation and Chinese remaindering.

For fundamental $-D$, either $D$ is squarefree and three
modulo four, or $D=4n$ with $n$ squarefree and one or two
modulo four. All planes are primitive, because the square of
any common factor divides the determinant and in the second
case $D/4$ is inadmissible. Each of the three squarefree
residue classes of $n$ modulo four has absolute density
$\frac14\prod_{l>2}(1-l^{-2})=2/\pi^2$ among positive integers,
where the product runs over primes. Allowing for the scaling
by four, the total density is $3/\pi^2$.
At odd $l$, conditioning on squarefreeness gives probability
$1/(l+1)$ of valuation one, so the probabilities for the two
events are unchanged. All these products follow by first
sieving finitely many primes and then bounding the tail by
$\sum_{l>M}l^{-2}$. The asserted absolute density follows.
\end{proof}

\begin{introcorollary}\label{densalldet}
Put
\[
       C_*=\frac{91}{96}
       \prod_{\substack{l\ {\rm prime},\ l\ge11\\l\equiv2\bmod3}}
                    \left(1-\frac1{2l(l+1)}\right).
\]
The set of positive integers $D$ for which every plane of
determinant $D$ passes, counting only admissible $D$, has
absolute density $3C_*/8$. Every mixed product of surfaces
with these determinants satisfies the integral Hodge conjecture.
\end{introcorollary}
\begin{proof}
Odd content is automatic for all planes exactly when
$D\equiv3\bmod4$ or $D=4n$ with $n\equiv1,2\bmod4$.
If $D/4$ is admissible, doubling a form of that determinant
gives a counterexample to odd content. The allowed classes
have density $3/8$.

In addition to excluding $\mathcal A(D)\cap\mathcal B(D)$,
exclude for each prime $l\ge11$, $l\equiv2\bmod3$, the event
\[
             v_l(D)>0\text{ even},\qquad
                        -D_l\text{ nonsquare modulo }l .
\]
This suffices for every plane. Indeed the test at three can
always be met by one of the two multipliers. If the test
there is active the test at five is inactive. If only the
test at five is active, multiplying by five switches the
parity of the valuation of the represented coefficient there.
At each larger prime under consideration a possible obstruction
would require the two quadratic algebras to coincide and be
unramified nonsplit. When $v_l(D)=0$ the form represents a
unit, and positive even valuation in this case has been excluded.
The probability of each excluded event is $1/(2l(l+1))$,
by summing over positive even valuations. The same square
tail estimate proves that this set of determinants has
density $3C_*/8$.

For exactness, an excluded event at $l\ge11$ gives a form
$f$ of determinant $D/l^2$ with first coefficient one.
Both $lf$ and $5lf$ fail the local norm test at $l$.
It remains to consider $\mathcal A(D)\cap\mathcal B(D)$.
Except for $D=3s^2$, a set of density zero, the quadratic
characters of $\Q(\sqrt{-D})$ and $\Q(\sqrt{-3})$ are
distinct and nontrivial. There exists a prime $r\nmid 30D$
split in the former and inert in the latter. Indeed the two
characters on units modulo a common modulus are independent,
and one applies Dirichlet's theorem to a simultaneous residue
class \cite[Ch.~VI]{Ser}. Choose $b$ with $b^2\equiv-D\bmod r$
and $b\equiv D\bmod2$. Then
\[
              \left(r,b,\frac{b^2+D}{4r}\right)
\]
is an integral positive primitive triple. Its first coefficient
is two modulo three, so the form fails at three. Five times
the form fails at five since $r$ is a unit there. The norm
conditions are basis invariant, so reducing the form does
not affect the conclusion.
\end{proof}

\begin{introcorollary}\label{denspowers}
There is a set of positive integers $D$ of absolute density
\[
                   \frac18+\frac5{16} C_*
\]
such that every singular K3 surface of determinant $D$ satisfies
the integral Hodge conjecture on all of its powers.
\end{introcorollary}
\begin{proof}
Take all $D\equiv3\bmod8$ by Theorem~\ref{B}. In addition take
$D\equiv7\bmod8$ or $D=4n$ with $n\equiv1,2,3\bmod4$,
in these latter classes imposing the odd-prime exclusions of
Corollary~\ref{densalldet}. The latter classes have total
density $5/16$ before these exclusions. Every odd-content
plane passes by the preceding proof. Even content is possible
only when $n\equiv3\bmod4$, in which case $e=1$ and $D/4$ is
odd. Apply Theorem~\ref{kumthm} to that surface. This argument
asserts the result for each power individually, without
combining two-adic levels in a common quadratic field.
\end{proof}

\section{Adding CM and non-CM factors}\label{mixedtransfer}
All products here are complex. Say a singular K3 factor passes
the odd-content test if it satisfies the hypotheses of
Theorem~\ref{fivecriterion}. Count occurrences with multiplicity.
A CM block is an abelian variety isogenous to a power of a
\emph{single} CM elliptic curve. A product of CM blocks means an
actual product. No restriction on the degrees of the isogenies
\emph{inside} a block is imposed.

\begin{introtheorem}\label{mixedresult}
Let $S_1,\ldots,S_m$ be singular K3 surfaces, of which $b$
fail the odd-content test. Let $A$ be a product of CM blocks.
For $1\le j\le s$ let $B_j$ be a product of elliptic curves
in one non-CM isogeny class, the classes for different $j$
being distinct. Suppose the integral Hodge conjecture holds
in all degrees on each $B_j$. Then the integral Hodge cokernel of
\[
                 A\times\prod_i S_i\times\prod_j B_j
\]
is killed by $4^b$ in every degree. In particular it is zero
when all the surfaces pass. Empty products are allowed.
If $A$ is replaced by the target of an isogeny from $A$
of degree $n$, the bound becomes $n4^b$.
\end{introtheorem}

\begin{proof}
First omit the non-CM factors. Each product of CM blocks,
even after adjoining more CM elliptic curves, has integral
Hodge classes generated by divisors by \cite[Theorem I]{PM}.
Indeed blocks with the same CM field can be grouped by
taking their actual product, since their elliptic curves
are isogenous. To clarify the integral input, in each block
the isogeny identifies two opposite weights only rationally,
after splitting the quadratic field. The weight-zero lattice
is the intersection with the full exterior lattice.
The Smith reduction in \cite[Lemma 11.1 and Theorem 11.2]{PM}
works on that full lattice. In a basis extending the primitive
intersection with the first weight space, the other space is
a graph with coefficients in the fraction field. Clearing
denominators and taking Smith form of its matrix yields
two-dimensional lattice summands without requiring a splitting
into integral weight spaces. Opposite-pair products then span
by the unit-minor argument of that theorem. Across distinct fields
the weights balance separately as in Section~\ref{basis}.
The integral K\"unneth decomposition across the given blocks
is available before any isogeny is chosen.

We may therefore carry $A$ through every step of the K3
transfers. To make the coefficients explicit, first suppose
$b=0$. The resolutions used in Section~\ref{complex} times
$A$ give the annihilator $4^m$. Each blowup summand reduces
to a Tate shift of a product of CM blocks. At two all
changes of lattice in Lemma~\ref{oddtransport} act by inverse
correspondences over $\Z_{(2)}$ after multiplication by the
diagonal of $A$. In Section~\ref{fivechange} the divisor
terms remove a slot and the other terms pass to the quotient
surface with a factor $1/5$. The remaining order-three
transfers of Proposition~\ref{third} again reduce to products
of CM blocks and Tate shifts after point blowups. All divisions
by three and five are allowed in $\Z_{(2)}$. Thus the
cokernel killed by $4^m$ vanishes at two and hence vanishes.

For arbitrary $b$ resolve degree-four maps only for the $b$
untreated surfaces. The product of resolutions with the
other factors has algebraic integral Hodge classes by the
preceding paragraph and the integral blowup formula. The
projection formula gives $4^b$.

We now justify the addition of all the $B_j$ simultaneously.
Write $Z=A\times\prod_i S_i$. Its rational Hodge group is
a torus, allowing the trivial torus. Indeed $H^1(A)$ is of CM
type and each transcendental plane has Hodge circle contained
in its rational special orthogonal torus. The remaining
K3 summands are Tate. Choose one non-CM elliptic representative
$E_j$ for each $B_j$. Its Hodge group on $H^1$ is
$\mathrm{SL}_2$ as in Proposition~\ref{apt}. The joint Hodge
group is the product of the torus of $Z$ and these special
linear groups. Here are details of the independence.
The connected group generated algebraically over $\Q$ by
the Hodge circle projects onto each factor. Its Lie algebra
is reductive, since the solvable radical projects trivially
to each simple Lie algebra and therefore lies in the torus.
Each simple summand maps onto one or more of the
$\mathfrak{sl}_2$ factors, and induces isomorphisms wherever
it maps nontrivially. If one summand served two factors,
their standard rational planes would be isomorphic as Lie
algebra modules by uniqueness of the two-dimensional simple
module for split $\mathfrak{sl}_2$. The resulting nonzero
intertwiner respects the circle and is a rational Hodge
isomorphism. After clearing denominators it induces an
isogeny of the elliptic curves, a contradiction. The centre
maps onto the torus since the derived algebra has zero
projection there. Equality of Lie algebras gives the claim
by connectedness.

In each K\"unneth multidegree the rational invariants are
therefore the tensor product of the rational invariants
of the individual factors $Z,B_1,\ldots,B_s$.
In odd degree the corresponding invariant space is zero
by the Hodge types. The cohomologies are torsion free.
Each rational invariant subspace intersects its integral
lattice in a primitive subgroup, hence an abelian direct
summand. The tensor product of these intersections is thus
saturated and has the full rational invariant span, so gives
the entire integral Hodge lattice in this multidegree.
External products now suffice, with the same multiplier
$4^b$ on the $Z$ factor. Finally pullback and pushforward
along a degree-$n$ isogeny on the abelian factor multiply
by $n$. This proves the last assertion without assuming
integral splitting across different CM fields.
\end{proof}

For instance Proposition~\ref{apt} allows arbitrarily many
non-CM isogeny classes with at most two isomorphism types per
class, each repeated arbitrarily. The same argument applies
to any collection of blocks whose integral Hodge assertions
are obtained by local calculations at every prime.

\section{Simultaneous inversion and an integral gain of two}
\label{sec:simultaneouskum}
We keep the even-content hypotheses of
Section~\ref{sec:unequalcontent}. The quotient by products there
can have large exponent. The following bound for the cycle map
has a different size.

\begin{introtheorem}[Simultaneous inversion]\label{thm:triplecycles}
Let $S_1,\ldots,S_m$ be singular complex K3 surfaces with
$e_i\ge1$ and $D_i/4^{e_i}$ odd. For each quadratic field $K$
appearing among the $K_i$, let $b_K$ be the maximum number of
disjoint quadruples in that field in which the second largest
exponent is strictly larger than the third largest. Then the
integral Hodge cokernel in every degree on the product is
killed by
\[
                         2^{\sum_K b_K}.
\]
In particular integral Hodge holds for every triple, with
no equality condition on the exponents. In one field it holds
for arbitrarily many positions if all but at most one exponent
are equal, with the exceptional one allowed to be smaller.
For four factors the only possible residual cokernel is a
quotient of $(\Z/2\Z)^2$.
\end{introtheorem}

We first give the geometric calculation behind this gain.
For a complex abelian surface $A=E\times E'$ let
$b:\widetilde A\to A$ be the blowup at the sixteen points of
order dividing two and $f:\widetilde A\to S=\operatorname{Km}(A)$
the quotient by lifted inversion. Write $P=f_*b^*$ on integral
cohomology. Both maps are taken on smooth projective varieties.
In degree two, $P$ sends divisors to divisors.
The integral Kummer identification of
\cite[Proposition 4.3]{MorrKm} sends $T(A)$ onto $T(S)$ by $P$
and multiplies its pairing by two. One can also see the index
directly. Pullback and pushforward are adjoint, $P$ acts into
$T(S)$ on $T(A)$ by this adjunction, and
$f^*f_*=1+[-1]^*$ on the blowup. The latter equality follows
from the two graph components of the fibre product over $S$,
each generically reduced, since $f$ is finite flat of degree two.
Thus the image has the scaled pairing, and equality of its
discriminant with that of $T(S)$ gives index one.

\begin{lemma}[A parity property of the Kummer pushforward]
\label{lem:kumparity}
Let $A_i$ be products of two CM elliptic curves, with arbitrary
conductors, and $S_i=\operatorname{Km}(A_i)$.
For an integral Hodge class $\beta$ in
$\bigotimes_i H^2(A_i,\Z)$ there are an integral algebraic class
$\gamma$ in $\bigotimes_i H^2(S_i,\Z)$ and a sum $D$ of products
of integral divisors, one on each $S_i$, such that
\[
                (\bigotimes_i P_i)\beta=2\gamma+D .
\]
The same assertion holds after extending the integral Hodge
module and the cycle image to $\mathcal R$.
\end{lemma}
\begin{proof}
Split the degree-two slot on each $A_i$ by the elliptic
K\"unneth projectors. A point times a fundamental class, in
either order, already contributes a divisor, and can be put
back at the end. For the remaining slots one has two
degree-one letters at every vertex $i$. By the proof of
Theorem~\ref{A}, the resulting Hodge module is spanned by
matching these letters in pairs and taking the mixed
degree-$(1,1)$ part of an integral divisor for each pair.
Here the bidegree refers to cohomological degrees on the two
elliptic factors. Such a mixed part is a sum of mixed parts of
graphs of nonzero isogenies, with integral coefficients.
Indeed, integral duality on the first elliptic curve identifies
a mixed class of Hodge type $(1,1)$ with an integral Hodge map
on the first cohomologies. Dualising homology and using the
complex uniformisations identifies such maps with homomorphisms
of elliptic curves, in the corresponding direction. Transposition
of the graph allows either direction.

Take one such graph on each matched pair. The multigraph on
the surface slots has degree two at every vertex. A loop gives
an ordinary divisor and forms its own component. All other
components are cycles, including two vertices with two edges.
It suffices to prove the assertion on one cycle. Indeed the
product of expressions $2\gamma+D$ has this form, and the
Hodge projection to middle degree in each surface is induced
integrally by the diagonal and the two point projectors.

Let a cycle have $s\ge2$ vertices. Instead of taking the mixed
part separately on each edge, take the full product $Y$ of the
graphs in the product of the $A_i$ for the cycle. Its component
of degree two at every vertex differs from the product of mixed
parts only by products of divisors. In fact each edge contributes
either degrees $(1,1)$, $(0,2)$ or $(2,0)$. Once an edge has
an endpoint of degree zero or two, the requirement of degree
two at every vertex propagates this alternative around the
whole cycle. Such a term is a divisor at every vertex.

Write $b$ and $f$ now for the products of the blowups and
quotients in this cycle. The assertion
\[
           b^*[Y]=[\widetilde Y]+D'
\]
holds in cohomology, where $\widetilde Y$ denotes strict
transform and $D'$ is an integral combination of products
of exceptional curves. Here is the intersection check. For a two-vertex cycle the two edges correspond to two distinct parameters even when the two chosen isogenies coincide. We count edges with multiplicity throughout.
The cycle $Y$ is a smooth product of $s$ elliptic curves,
one parameter per edge. On the stratum where exactly the
vertices in a nonempty set $J$ are over blowup centres, every
edge incident to $J$ has only finitely many possible parameters,
since both endpoint maps on its graph are finite. If $J$ is
proper, at least $|J|+1$ edges are incident to $J$. Consequently
the inverse image on this stratum has dimension at most
$s-(|J|+1)+|J|=s-1$. For all vertices at centres it lies in
finitely many products of $s$ exceptional curves. Away from the
centres the map is an isomorphism. Thus the inverse image has
the expected dimension and its only possible $s$-dimensional
components apart from strict transform are these exceptional
products. The pullback is computed by proper intersection with
the graph of $b$ (\cite[\S8]{Fu}), with multiplicity one at
the generic point of strict transform. This proves the formula
with integral coefficients, without requiring the exceptional
multiplicities.

Each graph is stable by simultaneous inversion of its two
arguments. Inversion at all vertices of the cycle therefore
preserves $\widetilde Y$ and acts nontrivially at its generic
point. Since $f$ is finite and invariant under that involution,
$\widetilde Y\to f(\widetilde Y)$ has even degree, by the
intermediate fixed function field. Hence $f_*[\widetilde Y]$
is twice an integral algebraic cycle. The exceptional terms
remain products of divisors after pushforward. Taking middle
components commutes with the degree-preserving product maps.
This proves the assertion for a cycle, hence in general.
The last statement follows by linearity after scalar extension.
\end{proof}

\subsection{The primitive triple and the residual quadruple}
Fix one field and work over $\mathcal R$ as in
Section~\ref{kumsec}. Write $a_i'=q_i/2$. Use the abelian
surfaces $A_i=\mathcal A_i$ of that section. For either chosen
period sign at position $i$, choose $\widehat t_i$ with
$P_i\widehat t_i=t_i$. As $T(A_i)^\vee=(a_i')^{-1}T(A_i)$
over $\mathcal R$, choose a divisor vector $\widehat n_i$ with
\[
  (\widehat t_i+\widehat n_i)/a_i'\in H^2(A_i,\mathcal R).
\]
Indeed projection onto the dual of the primitive transcendental
lattice is surjective by unimodularity. For $a_i'=1$ one can
take $\widehat n_i=0$. Since $(t_i+n_i)/q_i$ is integral on $S_i$
and its divisor lattice is saturated, there is a divisor $D_i'$
over $\mathcal R$ with
\[
              P_i\widehat n_i=n_i+a_i'D_i'.
\]
For any same-sign pair $i<j$ in decreasing level order write
$B_{ij}=[ij]$ and let $\widehat B_{ij}$ be the same expression
on the abelian surfaces with hats on the letters and denominator
$a_j'$ in place of $q_j$. This is integral because each difference
$\widehat u_i-\widehat v_i$ is divisible by $a_i'$.
Expanding the numerator gives
\[
       (P_i\otimes P_j)\widehat B_{ij}=2B_{ij}+E_{ij},
\]
where $E_{ij}$ is an integral linear combination of a period
letter times a divisor in the other position. For example for
two positive signs it is
$-t_iD_j'+(a_i'/a_j')D_i't_j$. Each of these terms has the
same charge as the bracket.

In the following calculations let $\mathcal D$ be the module of
products of divisors on the positions in use and $\mathcal Z$
the image of the integral cycle map in middle multidegree, both
extended to $\mathcal R$. We have $\mathcal D\subseteq\mathcal Z$
and $\mathcal D$ is saturated in the ambient lattice. Consequently
\[
  x\text{ integral},\quad 2x\in 2\mathcal Z+\mathcal D
                 \quad\Longrightarrow\quad x\in\mathcal Z .
\]
For opposite period letters $t_i,t_k$,
$t_i t_k\in2\mathcal Z+\mathcal D$ by
Lemma~\ref{lem:weightedkum}, since $q_{ik}$ is even.
The use of $\mathcal D$ here is essential. Saturation of the
whole cycle image is not assumed.

Take a same-sign bracket $B_{ij}$ and an oppositely charged
singleton $t_k$. The tensor $\widehat B_{ij}\widehat t_k$
is integral and lies in the scalar extension of the Hodge
module, by balance of the two period signs in each term.
The period lines on $A_i$ can equally be read using the
rational Hodge isomorphism $P_i$ on transcendental planes.
By Lemma~\ref{lem:kumparity},
\[
           2 B_{ij}t_k+E_{ij}t_k\in2\mathcal Z+\mathcal D .
\]
The error lies in the same module by the opposite-letter
calculation. Saturation of $\mathcal D$ now proves
$B_{ij}t_k\in\mathcal Z$ without a loss at two.

For two oppositely charged brackets take the integral balanced
tensor $\widehat B_{ij}\widehat B_{kl}$. Its pushforward
\[
 4B_{ij}B_{kl}+2E_{ij}B_{kl}+2B_{ij}E_{kl}+E_{ij}E_{kl}
                          \in 2\mathcal Z+\mathcal D
\]
has both middle terms in $2\mathcal Z$ by the just-proved
triple calculation. The last term is in $2\mathcal Z+\mathcal D$
by the opposite-letter calculation. This time saturation gives
$2 B_{ij}B_{kl}\in\mathcal Z$.

\begin{proof}[Proof of Theorem~\ref{thm:triplecycles}]
In the weighted bracket basis, separate neutral letters and
brackets, and pair the positive charges with the negative
charges. Products supported on at most three positions are
algebraic by the preceding calculation and
Lemma~\ref{lem:weightedkum}. A pair of charged brackets has
cost at most one factor of two. This cost is zero if, on
these four positions, the second and third exponents coincide,
by Proposition~\ref{prop:properkum} and algebraicity on proper
subcollections. The quadruples used in any one basis word
are disjoint. This gives the asserted exponent, including
omitted divisor slots and point factors. Separation of quadratic
fields and faithful flatness are as in
Section~\ref{kumsec}. Theorem~\ref{B} deals with odd primes.
For four factors the quotient by proper products surjects onto
the cycle cokernel because the proper products are algebraic.
Proposition~\ref{prop:properkum} and the exponent bound give
the last assertion.
\end{proof}

For instance the family of triples of levels $(h+1,h+1,1)$
in Proposition~\ref{prop:orderskum} now admits an algebraic
class of exact order $2^h$ modulo proper products. For
$(2h,2h,h,h)$ the lower bound improves to $2^{h-1}$.
The remaining issue in four positions is whether the two
opposite signed generators at a strict middle gap are algebraic
before multiplication by two.

\subsection{A sharp obstruction for the cycles constructed above}
Fix one field $K$ and $4h$ positions with $h\ge1$. Give
the first $2h$ positions the common level $H$ and the last $2h$
the common level $L$, with $H>L\ge1$. These data occur, for
example, with $K=\Q(\sqrt{-3})$ and the scaled forms in
Proposition~\ref{prop:orderskum}. Take the multilinear
integral Hodge lattice $\mathcal H_{4h}$ of
Section~\ref{sec:unequalcontent}. Let $\mathcal B$ be generated
by external products over partitions of the positions into
the following types of factors:
\begin{enumerate}
\item any integral Hodge class on at most three positions,
\item twice any integral Hodge class on four positions,
\item any integral class $\gamma$ on any subcollection for
which $2\gamma=(\bigotimes P_i)\beta-D$, with $\beta$ and $D$
as in Lemma~\ref{lem:kumparity}, using the fixed Kummer models.
\end{enumerate}
All classes here are in multidegree two in each position.
The third type is algebraic by Lemma~\ref{lem:kumparity}:
two choices for the same $\beta$ differ by an integral tensor
rationally in the divisor product, hence by a divisor product.
The first two types are algebraic by
Theorem~\ref{thm:triplecycles}.

\begin{prop}\label{prop:sharpkumblocks}
The exponent of $\mathcal H_{4h}/\mathcal B$ is exactly $2^h$.
Already for $h=1$, a single simultaneous inversion on the fixed
Kummer models, even with arbitrary input Hodge classes on the
abelian surfaces, cannot supply the missing primitive generators
by the three operations above.
\end{prop}
\begin{proof}
The weighted basis proof of Theorem~\ref{thm:triplecycles}
gives the upper bound at two by using the first two types
alone. At odd primes the divisor and transcendental lattices
need not split. For this reason we make the upper bound
away from two using the third type. If $x$ is an integral
Hodge class, pull it back by the product of the $f_i$ to
the blown-up surfaces. Each middle lattice splits integrally
into the pullback from the abelian surface and exceptional
divisor summands. Expanding the pulled-back class, the
remaining abelian tensor in each term is an integral Hodge
class, by the direct sum of Hodge structures. Pushing back
gives $2^{4h}x$. Each pushforward in this expansion is an
external product of divisors and classes $(\bigotimes P_i)\beta$,
and hence lies in $\mathcal B$ by Lemma~\ref{lem:kumparity}.
Thus the quotient is two-primary.

Extend now to $\mathcal R$, and project each high position
to its positive block and each low position to its negative
block. Throughout, coefficient means a coefficient in the
resulting tensor basis of letters $v,z$. On a subcollection
of $a$ high positions and any number of low positions let
$x,y$ count the high and low occurrences of $z$ in a monomial.
We claim that for every allowed factor the valuation of this
coefficient is at least
\[
                            2x+y-a .
\]
This bound is additive on external products, since the
prescribed monomial restricts uniquely to the disjoint sets.

For the first two types expand in the weighted basis.
A high divisor is a multiple of $v$, and a low divisor a
multiple of $v+2^Lz$. Both obey the bound. The high charged
singleton is $v+2^Hz$ and the low charged singleton is $v$.
A high-high bracket contributes exactly one high $z$, of
weight $2-2=0$. A mixed bracket has either a low $z$ of
weight zero or a high $z$ of weight one with coefficient
divisible by $2^{H-L}$. A low-low bracket contributes one
low $z$ of weight one and has negative charge. Pair it with
a high charged singleton or a high-high bracket. With the
singleton the combined weight is zero or two, and in the
latter case the coefficient is divisible by $2^H$. With a
high-high bracket the combined weight is one, but this case
requires four slots and the prescribed extra factor two.
Every other balanced piece satisfies the bound directly.

For the third type, a coefficient of $z$ in a single image
$P_i H^2(A_i,\mathcal R)$ is always divisible by two. Indeed
the projection of the abelian lattice onto its transcendental
plane is contained in $(q_i/2)^{-1}T(A_i)$, and comparison
with the chosen gluing lifts gives the assertion. The same
divisibility holds for divisors. Thus $2\gamma$ has valuation
at least $x+y$ in the chosen coefficient, which suffices if
$x<a$. When $a=0$, the all-negative projection of a balanced
tensor is a multiple of the word of divisors only, so the
bound follows from primitivity of these letters. It remains
to consider $x=a>0$. The divisor product contributes zero,
since we require a $z$ in a high positive position.

On every high abelian surface use the gluing construction of
Section~\ref{kumsec} with level $H-1\ge1$, using the chosen
$\widehat n_i$ and $\widehat t_i$ for the positive block.
The same argument applies because its middle lattice is
unimodular, its divisor and transcendental lattices are
primitive, and the divided transcendental pairing is
unimodular. Reading the $z$ coefficient after $P_i$ in
the positive block is exactly twice the functional reading
the positive $\widehat z_i$ coefficient before $P_i$.
This follows by taking the transcendental projection, which
kills all divisors. The simultaneous coefficient of all
these high $\widehat z_i$ in $\beta$ is zero modulo two as
a tensor in the low slots. To see this, use the weighted
basis calculation before pushforward, with levels $H-1,L-1$
if $L>1$. A high unmatched letter reduces to $\widehat v$,
a high-high bracket uses only one high $\widehat z$, and
a mixed bracket has its high $\widehat z$ coefficient divisible
by $2^{H-L}$. Thus every term misses at least one prescribed
high $\widehat z$ modulo two. For $L=1$ the low abelian
lattices split integrally into divisor and period lines
after scalar extension. Fix their letters first and use
the common-level homogeneous basis in the high positions
with the required number of $\widehat u$ letters. The same
unmatched-letter and high-high bracket argument applies,
including the two extreme homogeneous degrees. The calculation
on the abelian surfaces uses only the linear basis part of
Lemma~\ref{lem:weightedkum}, not its geometric conclusion.
The extra factor two, together with the factor two per $z$
already accounted for, proves the bound also when $x=a$.

Finally use the monomial with $z$ at each even index and $v$
elsewhere. It has $a=2h$, $x=y=h$, hence valuation at least
$h$ for all of $\mathcal B\otimes\mathcal R$. The product of
the brackets on consecutive pairs $(1,2),(3,4),\ldots,
(4h-1,4h)$ is balanced, with $h$ brackets of either charge,
and has coefficient one there. Faithful flatness gives the
claimed lower bound. For $h=1$ reversing all signs gives
the independent second coefficient in the opposite block.
\end{proof}

The proposition measures the cost of these specific
constructions. Additional cycles outside $\mathcal B$ could
still generate the whole integral Hodge lattice.

\subsection{One parity test per pair of levels}\label{ss:oneparity}
Fix an imaginary quadratic field $K$ and the even-content family
of Theorem~\ref{thm:triplecycles} with that field. Over the
unramified splitting ring $\mathcal R$ let $\kappa=\mathcal R/2$.
Use the letters of Lemma~\ref{lem:weightedkum}. At every position
choose a basis of the extra divisor summand as well. For an ordered
quadruple $e_1\ge e_2>e_3\ge e_4$ define $\lambda_+$ by projecting
to signs $++--$ and taking the coefficient of
\[
                     v_1z_2v_3z_4 \pmod 2 .
\]
Define $\lambda_-$ with the reversed signs. In testing cycles of
codimension four first take the degree-two component in each
position. This is an integral algebraic operation, using the
degree-zero and degree-four projectors from a point.

\begin{introtheorem}[A single residual coefficient]\label{oneparity21}
For each such quadruple the integral Hodge cokernel in
multidegree $(2,2,2,2)$ is either zero or $(\Z/2\Z)^2$.
It is zero exactly when a single integral algebraic cycle has
$\lambda_+\ne0$. An integral closed subvariety suffices.

Let $\mathcal S$ be any collection in this family and choose
one representative $S_H$ in it for each occurring level $H$.
Integral Hodge in every degree on every finite product with
repetitions from $\mathcal S$ is equivalent to the following tests:
for each pair of levels $H>L$ occurring in $\mathcal S$,
\[
       S_H^2\times S_L^2\quad\text{admits a cycle with }
                              \lambda_+\ne0 .
\]
Thus $s$ levels require at most $\binom{s}{2}$ tests, independently
of the number of surfaces or repetitions.
\end{introtheorem}
\begin{proof}
All arguments at two commute with the indicated flat extension.
Let $Q$ denote the quotient of the multilinear Hodge lattice by
proper products and by twice the lattice, after extension to
$\mathcal R$. By Proposition~\ref{prop:properkum}, $Q$ has basis
the images of $C=[12][34]$ in the two opposite sign patterns.
Indeed $c_4\ge1$ and the proof there identifies the two
coefficient functionals as dual coordinates modulo two. All
proper products and all doubles are algebraic by
Theorem~\ref{thm:triplecycles} and its proof. The image of
algebraic classes in $Q$ is a $\kappa$-linear subspace $U$.

On the first surface take the algebraic correspondence
of Section~\ref{kumsec} acting as one on $t_+$ and zero on $t_-$.
It preserves divisors and hence acts on the quotient. For clarity,
any integral Hodge operator acting by a scalar $c$ on an indicated
period line sends its accompanying divisor $n$ to $cn+qD$ with
$D$ a divisor. Indeed apply the operator to $(t+n)/q$ and
subtract $c(t+n)/q$, using saturation of the divisor lattice.
Thus modulo two it sends $v$ to $cv$ and $z$ to $cz$ plus
a divisor. Every divisor is a linear combination of the extra
divisors and the two $v$ letters modulo two. Each monomial of
$C$ has exactly two $z$ letters. A divisor error replacing one
cannot contribute to either coefficient. The correspondence
therefore induces the projection with matrix
$\operatorname{diag}(1,0)$ on $Q$. In particular $U$ is a sum
of coordinate subspaces.

Complex conjugation of varieties also transports algebraic classes.
The antiholomorphic identification with the conjugate induces an
integral Betti map, extended \emph{linearly} to $\mathcal R$.
It switches the period labels since its complex-linear extension
on cohomology interchanges types $(2,0)$ and $(0,2)$. The labels
are defined over the quadratic field, so this interchange persists
under the chosen splitting. The conjugate surface has the same
field and level. Compose with a correspondence to the original
surface, induced by an odd-degree Kummer map as in
Section~\ref{kumsec}. The result sends either period generator to
a unit times the other, preserves divisor classes, and acts
positionwise on the cycle image. Signs from complex conjugation
on divisor classes are harmless. The same calculation with
$(t+n)/q$ now shows that on $Q$ this operation interchanges the
axes up to units. Indeed the two definitions of $v$ for opposite
signs agree with $-n$ modulo two. Hence $U$ is zero or all of
$Q$. This argument uses conjugation to transport cycles and makes
no algebraicity assertion for the antiholomorphic map itself.
Faithful flatness and Theorem~\ref{B} give the dichotomy over
$\Z$. A nonzero coefficient on a linear combination requires a
nonzero coefficient on a cycle in the original integral image,
and then on at least one integral component.

It remains to pass from repeated to unequal levels. Put
$H=e_2$ and $L=e_3$. Use as source the four levels $(H,H,L,L)$.
At positions one and three the target level is at least the
source level. Use pullback by the Kummer map from the target
to the source in Lemma~\ref{lem:weightedkum}. It sends the
specified source period letter to a unit multiple $c$ of the
target period letter. At positions two and four the target level
is at most the source level. Use pushforward by the map from
the source to the target. If $q,q'$ denote the source and target
powers of two, its period multiplier $c$ has valuation
$v_2(q/q')$. In fact pullback in the other direction is an
isomorphism on transcendental lattices at two, and pushforward
after pullback multiplies by the degree of that valuation.
Equal levels cause no exception.

For all four maps, on a given sign the image of $z$ is
$(cq'/q)z'$ plus a divisor, since the transcendental projections
are equal. The scalar $cq'/q$ is integral in both directions.
The image of $v$ belongs modulo two to the divisor span. At
the first and third positions it is $cv'$ modulo two with $c$
a unit: for the divisor letter use
$f(n)-cn'\in q\operatorname{NS}_{\mathcal R}$, obtained by
subtracting $(cq'/q)z'$ from $f(z)$. At positions two and four
the multiplier of $z'$ is a unit. Thus the image of the source
$C$ has nonzero $\lambda_+$ on the target. Only the term with
$z$ in positions two and four can contribute, so no cancellation
is possible. The four maps preserve algebraicity, and the
source test makes $C$ algebraic over $\mathcal R$. This proves
sufficiency for every strict gap. With no gap, proper products
already suffice by Proposition~\ref{prop:properkum}. The
four-position generation theorem and the result on triples
now prove sufficiency in every length. Necessity follows by
taking the displayed products themselves.
\end{proof}

For several independent quadratic fields apply the criterion in
each field by the separation argument of Section~\ref{kumsec}.
The tests are still geometric. In particular
Proposition~\ref{prop:sharpkumblocks} for $h=1$ shows that the
prescribed simultaneous inversions do not give a nonzero test
on $S_H^2\times S_L^2$.

\subsection{An intersection number on two squares}
The residual test has a dual description using only known
algebraic classes on the testing side. In a fixed signed block
take a basis of the divisor module as in Section~\ref{kumsec},
including both $n$ letters. For the selected sign let $d_i$
be $q_i$ times the vector dual to $n_i$ in that divisor basis,
for the intersection pairing. It is integral. Indeed the
discriminant module of the divisor lattice is isomorphic to
that of the transcendental lattice by unimodular gluing:
projection from the full lattice onto each dual is surjective
and the quotient by the orthogonal sum identifies with either
discriminant module. The latter is killed by $q_i$. Let $t_i^*$
be the generator of the opposite period line normalized by
$(t_i,t_i^*)=q_i$, possible by divided unimodularity.

\begin{prop}[A single intersection degree]\label{degreeparity21}
Use the levels $(H,H,L,L)$ with $H>L\ge1$, the signs $++--$
and the fixed tensor
\[
                    V=d_1\,t_2^*t_3^*\,d_4 .
\]
This is an algebraic class over $\mathcal R$, obtained from
two divisors and a pair correspondence. As $Y$ varies over
integral algebraic cycles of codimension four, the ideal of
$\mathcal R$ generated by the degrees $\deg(V\cdot Y)$ is
\[
 \begin{cases}
  2^{H+L}\mathcal R &\text{if integral Hodge holds on the product},\\
  2^{H+L+1}\mathcal R &\text{otherwise}.
 \end{cases}
\]
Here degrees against a class with local coefficients mean the
linear extension of ordinary intersection degrees. The same
dichotomy holds with a single ordinary integral testing cycle
and ideals in $\Z_2$.
\end{prop}
\begin{proof}
The middle pair is algebraic by the opposite-sign part of
Lemma~\ref{lem:weightedkum}, after multiplying the bracket by
its denominator and adding the divisor term. Work in the
rational word basis on the four positions. The functionals dual
to $v$ and $z$ in the integral coordinates $(v,z)$ take
respectively values $(1,1)$ and $(0,q)$ on the list $(v,u)$.
In the prescribed signs a balanced word has exactly two $u$
letters. The coefficient functional for $v_1z_2v_3z_4$ therefore
selects just $v_1u_2v_3u_4$ with multiplier $q_2q_4$. Pairing
with $V$ selects that same word with multiplier
$q_1q_2q_3q_4$. The two divisor signs cancel. Both functionals
annihilate all other signed blocks and additional divisor
positions, by the dual basis construction and period orthogonality.
Consequently for every Hodge class the degree divided by
$q_1q_3=2^{H+L}$ is integral and reduces to $\lambda_+$.
By Theorem~\ref{oneparity21} the ideal has the first value
exactly in the surjective case. In either case $2C$ in the
positive pattern is algebraic with local coefficients and has
normalized degree two. This proves the second value. All other
multidegrees on the four surfaces are covered by the triple
result and the point projectors.

For an ordinary integral test proceed as follows. Choose an integral Hodge
basis and take any element on which the normalized functional
is a unit, which exists since it is a unit on $C$ after extension.
Take a $\Z_2$-linear functional on $\mathcal R$ sending this
unit to one, and apply it to the coefficients of an algebraic
representative of $V$. The resulting testing class has a primitive
normalized value on the chosen Hodge element. If integral Hodge
holds this element is algebraic, and in every case its double
is algebraic on the free lattice by Theorem~\ref{thm:triplecycles}
at two and Theorem~\ref{B} away from two. If integral Hodge
fails, every algebraic value has the extra factor two by the
first part of the proof. Approximate the finitely many resulting
$\Z_2$ coefficients by integers modulo $2^{H+L+2}$. All degrees
change by multiples of $2^{H+L+2}$, which preserves both possible
ideals. This gives a single ordinary integral testing cycle.
\end{proof}

\subsection{Why arbitrary contractions of triples cannot finish the proof}
Use the surfaces of Theorem~\ref{thm:triplecycles}, with arbitrary
auxiliary surfaces satisfying the same hypotheses. A contraction
joins two positions of the same surface by the integral intersection
pairing. Allow products, permutations, finite linear combinations
and any number of such contractions, including within a tensor.
The following statement concerns the Hodge lattices themselves.

\begin{prop}[The four-position bound survives contraction]
\label{filteredkum}
Every expression built in this way from integral Hodge classes
on at most three positions has both residual coefficients of
Theorem~\ref{oneparity21} zero on a quadruple with a strict gap.
For a family in one field containing two distinct levels, with
repetitions allowed, the exact bound for generating the $\Z_2$-extensions of the integral
Hodge lattices with contractions is four.
\end{prop}
\begin{proof}
We can restrict to middle positions, since degrees zero and four
split integrally and their contractions contribute scalars.
Pass to a common unramified splitting ring for all surfaces
in a given expression and reduce modulo two. In the two blocks
at a position give $v$ degree $-1$ and $z$ degree $1$. Give the
extra divisor basis degree zero. These are auxiliary degrees
of basis vectors, unrelated to cohomological degree.
The span of the two $v$ letters is orthogonal to every divisor
modulo two. Indeed each $v$ reduces to a period vector since
$t+n$ is divisible by $q$ and $q$ is even. In particular two $v$ letters pair to zero,
since each also reduces to a divisor. Therefore a nonzero
pairing removes two letters of total degree at least zero.
Contraction can never increase degree.

By Lemma~\ref{lem:weightedkum} and separation by fields, every
input with at most three positions is a sum of products of
invariants on at most two positions and of terms consisting
of a same-sign bracket with one oppositely charged singleton.
In the first type the factors have only nonpositive degrees:
a divisor reduces to a combination of extra divisors and $v$,
an opposite bracket uses one $v$ and one $z$, and both period
singletons reduce to $v$ letters in their respective blocks.
In the second type every term has degree $-1$, as the charged
singleton is a period. This expansion is over the splitting
ring before reduction.

Expand the whole expression. Any summand using even one factor
of the second type has strictly negative degree after reduction
and contraction, so cannot contribute to either residual
coefficient, both of degree zero. In every remaining summand
split the inputs into their one- and two-position factors.
The graph joining the contracted positions now has valencies
at most two. Every connected component has at most two free
ends, including the possibility of a closed component.
Contractions preserve integral Hodge classes, also with the
extended scalars. Thus on four free ends this summand is a
proper product and has zero residual coefficients as well.

On the product of two copies of each of two unequal levels
the tensor $[12][34]$ has a unit residual coefficient in its
sign block. Hence three positions do not suffice, even after
extension of scalars. Four suffice at two by the weighted
bracket basis and faithful flatness in each finite length.
\end{proof}

The argument applies even if one starts with \emph{all} Hodge
classes on triples. It rules out an entire class of constructions
for the test in Proposition~\ref{degreeparity21}. It leaves
open the use of other auxiliary varieties and of cycles involving
four surfaces at once.

\begin{center}
\begin{tikzpicture}[every node/.style={align=center,font=\scriptsize,inner sep=4pt,rounded corners=2pt,draw=citeblue!65,fill=citeblue!4},>=Stealth]
\node at (0.0,0) (a0) {Gluing on $E[n]$};
\node at (3.52,0) (a1) {Odd cover of $X_n$};
\draw[->,draw=teal,thick] (a0) -- (a1);
\node at (7.04,0) (a2) {Hodge at two};
\draw[->,draw=teal,thick] (a1) -- (a2);
\node at (10.56,0) (a3) {Ordinary reduction};
\draw[->,draw=teal,thick] (a2) -- (a3);
\end{tikzpicture}
\end{center}

\subsection{A valuation bound stable under all intersection contractions}
\label{ss:cut22}
We strengthen Proposition~\ref{filteredkum} by allowing the
third construction of Proposition~\ref{prop:sharpkumblocks} in
unbounded arity and by keeping the size of the defect before
reduction modulo two. All surfaces, including auxiliaries, are
in the family of Theorem~\ref{thm:triplecycles}. For each
quadratic field $K$ choose an integer $a_K\ge2$. A position of
field $K$ is high if $e_i\ge a_K$ and low otherwise.

Let $\mathcal B^{\rm c}$ on a given list of surfaces be the
integral span of tensors obtained by products, permutations
and arbitrary intersection contractions, with auxiliary positions
allowed as in Proposition~\ref{filteredkum}. The inputs are
the three types defining $\mathcal B$ in
Proposition~\ref{prop:sharpkumblocks}, on arbitrary lists in
this family. We also allow every integral Hodge tensor on a
list with the following property: in each field either there
is at most one high position or there is at most one low
position. This last operation gives algebraic classes only
when algebraicity on those lists is already known. We include
them in the span to give a stronger obstruction to generation.

\begin{prop}[A cut obstruction with auxiliary surfaces]\label{prop:cut22}
Suppose the given list in each field $K$ consists of $2h_K$
high and $2h_K$ low surfaces, with arbitrary levels on each
side. Let $b=\sum_K h_K$. The exponent of the quotient of
the multilinear integral Hodge lattice by $\mathcal B^{\rm c}$
is exactly $2^b$. On a single quadruple with a strict middle
gap, choose its second largest level as cut. Both residual
coefficients of Theorem~\ref{oneparity21} vanish on this
enlarged span.
\end{prop}

\begin{proof}
Work in a common unramified splitting ring $\mathcal R$
at two. Use the bases $v_\pm,z_\pm$ of the two blocks of each
surface and the extra divisors of Section~\ref{kumsec}. Let
$c_i$ be one at a high position and zero at a low position.
Use the following auxiliary integer weights, additive on words:
\[
\begin{array}{c|rrrrr}
      &v_+&z_+&v_-&z_-&\text{extra divisor}\\\hline
 w    &-1 &c_i&-c_i&1&0 .
\end{array}
\]
Call a tensor admissible if for every word its coefficient has
valuation at least the weight of the word. Set the valuation
of zero to infinity. This condition is preserved by sums and
products. To check it for contractions, the valuation of each
pairing entry must be at least the negative of the sum of the
two weights.

Indeed $v_+=-n_+$, $v_-=t_-$, $q=2^e$ and the $z$ letters
are the two lifts $(t_\pm+n_\pm)/q$ up to sign. The period
letters are isotropic and orthogonal to divisors.
The self-pairing of $n_+$ is divisible by $q^2$ by squaring
the lift, its pairing with any divisor is divisible by $q$
and its pairing with $z_+$ is divisible by $q$. The two
$v$ letters are orthogonal. The letter $v_-$ is orthogonal
to $z_-$ and all extra divisors. The cross-sign $v,z$
pairings require only integrality. All remaining entries have
nonnegative sum of weights. This checks the inequality for
every internal edge, including loops.

For a tensor let its excess be the maximum of word weight
minus coefficient valuation. The excess of a product is at
most the sum of the excesses. Divisors have excess at most
zero. Positive and negative period singletons have excess at
most $-1$ and $0$, respectively, since $e_i\ge1+c_i$.
If $e_i\ge e_j$ in one field then
$0\le c_i-c_j\le e_i-e_j$. In
\[
                [ij]=2^{e_i-e_j}z_i v_j-v_i z_j
\]
the opposite-sign brackets therefore have excess at most
zero. The bounds for the two equal-sign brackets are
\[
                   ++:\ c_j-1,\qquad --:\ 1-c_i .
\]
For example the two excesses in the positive bracket are
$c_i-1-(e_i-e_j)$ and $c_j-1$. Thus a charged bracket paired
with an opposite singleton is admissible. A pair of oppositely
charged brackets has excess at most one, and positive excess
requires two high positive positions and two low negative
positions in the same field. Apply the weighted basis of
Lemma~\ref{lem:weightedkum} and match the charges field by
field. This treats all the allowed inputs except the ones
coming from simultaneous inversion.

For such an input write
\[
                  2\gamma=(\bigotimes_i P_i)\beta-D
\]
as in Lemma~\ref{lem:kumparity}. A coefficient with $s$ letters
$z$ in the right side has valuation at least $s$, since each
projection to $z$ on $P_i H^2(A_i,\mathcal R)$ and on every
divisor is divisible by two. Hence the required bound holds
if the word weight is less than $s$. The only remaining case
has weight $s$. All positive blocks in it then carry a high
$z_+$, every high block of either sign carries a $z$, and
the other active letters are low $v_-$ or $z_-$. Extra divisor
positions are allowed. If no positive block is present, the
projection of $\gamma$ to these blocks is an integral sum of
products of divisors. Indeed rational balance leaves only
divisors, and the divisor products form a saturated lattice.
This gives the desired bound.

In the remaining case $D$ makes no contribution because of
the high $z_+$. Let $J$ be the nonempty set of high positions
carrying either $z$ letter. On the abelian surfaces the levels
are $e_i-1$. In particular at each position in $J$ the
level is still positive. Projection to the prescribed $z$
after $P_i$ is twice projection to the corresponding
$\widehat z$ before $P_i$, by the transcendental projection
in the proof of Proposition~\ref{prop:sharpkumblocks}.
We claim that the simultaneous projection of $\beta$ onto all
these $\widehat z$ letters is divisible by two, as a tensor
on the remaining positions. To see this, remove the high
extra-divisor positions first by applying their coefficient
functionals after $P_i$. Each such functional annihilates
the two period lines, so this operation is integral and
preserves balance. For an abelian position of level zero
the divisor and period lattices split, and we can fix their
letters first. Expand the others by the weighted basis for
the prescribed homogeneous count in each field. An unmatched
high letter reduces to $\widehat v$. A bracket between two
high positions supplies only one $\widehat z$, and in a
high-low bracket the high $\widehat z$ has even coefficient.
Thus every term misses a prescribed $\widehat z$ modulo two.
This proves the claim. Each remaining $z$ projection after
$P_i$ still contributes a factor of two. The required
valuation on $2\gamma$ is therefore at least $s+1$.
All generators are admissible.

In each field arrange the high surfaces in decreasing order
of level, followed by the low surfaces in decreasing order.
Use positive signs on the high positions and negative signs
on the low ones. The product of consecutive brackets within
each group is balanced. In the word with $v$ in the first
and $z$ in the second slot of each bracket the coefficient is
a unit and the weight is $b$. Hence the exponent is divisible
by $2^b$ over $\mathcal R$, and therefore also over $\Z_2$.
On one quadruple the same argument, with the two sign names
exchanged in the choice of period bases, gives the other
residual coefficient. Under this exchange one may use the
same gluing lifts with the two labels interchanged. The
corresponding $v$ letters agree modulo two with the former
ones in their respective blocks, and the $z$ letters agree
up to sign.

Conversely the weighted basis uses at most $b$ pairs of
charged brackets in $4b$ positions. All other factors are
covered by the first input type, and twice each four-position
factor is allowed. This gives the upper bound at two.
At odd primes use pullback to the products of the blown-up
abelian surfaces and pushforward, exactly as in
Proposition~\ref{prop:sharpkumblocks}. This puts $2^{4b}$
times the whole lattice in the stated span and completes the
integral assertion.
\end{proof}

The exponent statement concerns generation with the prescribed
inputs. It does not bound the order of any particular
nonalgebraic Hodge class from below. In particular for levels
$(2,2,1,1)$ a primitive cycle would have to go beyond arbitrary
networks of the above Kummer pushforwards, even allowing
auxiliary surfaces of arbitrarily large level.

\section{An odd cover at every Eisenstein level}\label{sec:eisen22}

Let $\zeta$ be a primitive cube root of unity, let
$\mathcal O=\Z[\zeta]$ and let $E=\C/\mathcal O$. We write
$N(x,y)=x^2-xy+y^2$ for the norm of $x+y\zeta$. We use $R=\Z_{(2)}$.
The half-norm on a transcendental lattice is half the self-pairing.

\begin{introtheorem}[Arbitrary Eisenstein levels]\label{thm:eisen22}
Let $S_i$ be singular complex K3 surfaces with transcendental
half-norms $Q_i=a_ix^2+b_ixy+c_iy^2$. Put $g_i=\gcd(a_i,b_i,c_i)$.
Suppose that
\[
              (4a_ic_i-b_i^2)/g_i^2=3d_i^2
                        \quad\text{with $d_i$ odd}.
\]
Then integral Hodge holds in all degrees on their product.
There is no restriction on the contents $g_i$, the number of
positions or the repetitions. In particular both generators
at every strict middle gap of Theorem~\ref{oneparity21}
in the field $\Q(\sqrt{-3})$ are algebraic.
\end{introtheorem}

The auxiliary variety used here is a product of an elliptic
curve and a curve of genus two. We use a quotient of degree
three and vary the degree of an elliptic map on the curve
of genus two. No division by this latter degree is needed
in the cycle transfer.

\begin{lemma}[An equivariant genus-two cover]\label{lem:glue22}
For every integer $n\ge2$ there exist a smooth complex curve
$C$ of genus two, an order-three automorphism $\sigma$ and a map
$f:C\to E$ of degree $n$ such that $f\sigma=\zeta f$,
$f^*H^1(E,\Z)$ is primitive in $H^1(C,\Z)$, and the eigenvalues
of $\sigma^*$ on holomorphic one-forms are $\zeta,\zeta^{-1}$.
Moreover $J(C)$ is isogenous to $E^2$.
\end{lemma}
\begin{proof}
Use the Frey--Kani gluing construction, as recalled in
\href{https://doi.org/10.4310/ARKIV.2018.v56.n2.a6}{M.~Franciosi,
R.~Pardini and S.~Rollenske, \emph{$(d,d')$-elliptic curves
of genus two}, Section 2.2}. We give the lattice details to
check smoothness and equivariance for this particular gluing.

Let $\Gamma\subset E[n]\times E[n]$ be the graph of complex
conjugation on $E[n]$. Write $\pi:E^2\to A=E^2/\Gamma$.
Conjugation reverses the alternating form on the elliptic
lattice. Thus $n$ times the product Riemann form gives a
principal polarization on $A$. Indeed it is integral on the
enlarged lattice generated by $\mathcal O^2$ and the vectors
$(u,\bar u)/n$ for $u\in\mathcal O$. The pairing of two such
vectors is zero. Its determinant on $\mathcal O^2$ is $n^4$
and the lattice index is $n^2$, giving determinant one.
Positivity is unchanged. The automorphism
$(\zeta,\zeta^{-1})$ preserves the graph and the form, inducing
an automorphism $\sigma_A$ of the polarized surface.

We claim every elliptic curve in $A$ has polarization degree
at least two. After translation take its identity component
upstairs, an elliptic subgroup of $E^2$. It has parametrization
$z\mapsto(az,bz)$ with $a,b\in\mathcal O$ relatively prime:
the slope belongs to $\Q(\zeta)$ by commensurability of the
two projected period lattices, and $\mathcal O$ is Euclidean.
The coordinate axes are included. The parametrization has
trivial kernel by B\'ezout. Its intersection with $\Gamma$
has order the size of the kernel of
\[
 z\longmapsto bz-\bar a\bar z
             \quad\text{on }\mathcal O/n\mathcal O .
\]
Indeed any such intersection point is killed by $n$.
For each prime $p\mid n$ the displayed $\Z$-linear map is
nonzero modulo $p$. Otherwise substituting $1,\zeta$ would
give $b=\bar a$ and $\bar a(\zeta-\bar\zeta)=0$ modulo $p$.
For $p\ne3$ the second factor is a unit modulo $p$. For
$p=3$ it generates the prime above three, whose square is
$(3)$, so $a,b$ would both be divisible by that prime.
Either case contradicts coprimality. One matrix entry is
therefore a unit at $p$, bounding the kernel modulo $p^j$
by $p^j$. Thus the intersection has size at most $n$.
The degree upstairs is $n(a\bar a+b\bar b)$. Dividing by
the size of the intersection gives degree at least two
if both coordinates are nonzero. For an axis the intersection
is trivial and the degree is $n$.

Take a theta divisor for the principal polarization. It is
smooth and irreducible. To see this, its self-intersection
is two. Each irreducible component has nonnegative even
self-intersection by adjunction and the absence of rational
curves on abelian varieties. A reducible or nonreduced
divisor would have a component of polarization degree one
by ampleness, necessarily of self-intersection zero and
therefore a smooth elliptic curve. If irreducible and reduced
but singular, its normalization has genus one, which is also
impossible since a morphism from an elliptic curve to an abelian
variety has smooth image when nonconstant. Hence the divisor
is a smooth curve of genus two.

All divisors for this principal polarization are translates
of each other: the polarization map is an isomorphism onto
the dual and each corresponding line bundle has one section
up to scale. Since $1-\sigma_A$ is an isogeny, one can choose
a translate $C$ preserved by $\sigma_A$. Restriction
$H^1(A,\Z)\to H^1(C,\Z)$ is an isomorphism. The cup pairing
on the image is given on $A$ by insertion of the principal
polarization, a unimodular alternating form as seen in a
symplectic basis. Both groups have rank four. This also
identifies $J(C)$ with $A$ and gives the two claimed eigenvalues
for $\sigma=\sigma_A|_C$.

The map $n\,\operatorname{pr}_1:E^2\to E$ descends to
$u:A\to E$ with connected kernel, the image of the second
axis, because projection of $\Gamma$ onto $E[n]$ is onto.
Thus $u^*H^1(E,\Z)$ is primitive by the homology sequence
of this quotient of complex tori. Take $f=u|_C$. It satisfies
the required equivariance. For the class $o$ of a point on $E$,
\[
 n^2\int_A u^*o\,[C]
 =\int_{E^2} n^2\operatorname{pr}_1^*o\,
                n(\operatorname{pr}_1^*o+\operatorname{pr}_2^*o)
 =n^3 .
\]
This proves that $f$ has degree $n$.
\end{proof}

\begin{lemma}[The elliptic quotient]\label{lem:oddmodel22}
For each $n\ge2$ there is a singular K3 surface $X_n$ dominated
in degree three by $E\times C$ as in Lemma~\ref{lem:glue22}.
Its transcendental half-norm over $R$ is isometric to
$(n/3)N$.
\end{lemma}
\begin{proof}
Take the quotient of $Y=E\times C$ by the order-three action
generated by $(\zeta^{-1},\sigma)$ and let $X_n$ be a smooth
relatively minimal model over $C/\langle\sigma\rangle$.
The base has genus zero by the eigenvalues on one-forms.
The generic fibre is a twist of $E$ and has the section
induced by the origin. In particular the elliptic surface
has no multiple fibres.

On a smooth projective model of a finite quotient the
holomorphic forms identify with the invariant forms upstairs.
In this case the correspondence given by the rational quotient
map has this property directly: pullback is injective and
invariant, and pullback after trace on holomorphic forms is
the group sum on the dense open of the cover, hence everywhere.
These operations on forms are defined by resolving the rational
map and taking the graph and its transpose. It follows that
$q(X_n)=0$ and $p_g(X_n)=1$. Indeed the invariant holomorphic
two-forms are spanned by $\omega\otimes f^*\omega$, where
$\omega$ is a nonzero holomorphic form on $E$.
The canonical bundle formula for elliptic surfaces with
section, \href{https://arxiv.org/abs/0907.0298}{M.~Sch\"utt
and T.~Shioda, \emph{Elliptic surfaces}, Theorem~6.8},
gives trivial canonical bundle since the base is $\mathbb P^1$
and $\chi(\mathcal O_{X_n})=2$. This proves the K3 assertion.

Choose the integral basis $a,b$ of $H^1(E,\Z)$ dual to
the periods $1,\zeta$, so $\omega=a+\zeta b$ after scaling.
Write juxtaposition for external product on $E^2$.
The lines of $\omega\omega$ and its conjugate together span
over $\C$ the plane with integral basis
\[
                   aa-bb,\qquad ab+ba-bb.
\]
This lattice is primitive by the coefficients on $aa,ab$.
Its half-norm is $x^2+xy+y^2$, since the half-norm of
$Aaa+Bab+Cba+Dbb$ is $BC-AD$. Thus changing the sign of
the second coordinate gives $N$. Send the second elliptic
factor in cohomology by $f^*$. The resulting plane $P$ in
$H^2(Y,\Z)$ is still primitive by Lemma~\ref{lem:glue22}, and
its form has been multiplied by $n$.

For precision, resolve the rational quotient map by point
blowups $b_Y:\widetilde Y\to Y$ and a morphism
$p:\widetilde Y\to X_n$ of degree three. The rational plane
$b_Y^*P_\Q$ is contained in $p^*H^2(X_n,\Q)$ since their
complexifications contain the same holomorphic and
antiholomorphic lines and these span the plane. Its orthogonal
complement in this image is of type $(1,1)$ and hence comes
from rational divisors on $X_n$ by the Lefschetz theorem on
$(1,1)$ classes. Consequently $X_n$ has Picard number twenty
and $p^*T(X_n)_\Q=b_Y^*P_\Q$. At two the image of the full
middle lattice under $p^*$ is primitive because
$p_*p^*=3$ and three is invertible in $R$. The transcendental
lattice on $X_n$ is primitive, as is $b_Y^*P$ by the blowup
formula. Equality of the rational spans therefore gives
\[
                     p^*T(X_n)_R=b_Y^*P_R .
\]
Pullback by $p$ scales the pairing by three. This proves the
half-norm assertion over $R$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:eisen22}]
Suppress the index of a given $S_i$ and put
$(a_0,b_0,c_0)=(a,b,c)/g$. Since $4a_0c_0-b_0^2=3d^2$
with $d$ odd, $b_0$ is odd and reduction modulo eight gives
$a_0c_0$ odd. We have
\[
 Q(x,y)=a\,\operatorname{Norm}_{\Q(\zeta)/\Q}
       \left(x+\frac{b_0+d\sqrt{-3}}{2a_0}y\right).
\]
The two coefficients inside the norm form an $R$-basis of
$\mathcal O\otimes R$, because $\sqrt{-3}=1+2\zeta$ after
choosing the square root and $d/a_0$ is a unit. Hence taking
$n=3a$ in Lemma~\ref{lem:oddmodel22} gives an isometry
$T(S)_R\simeq T(X_n)_R$. If necessary compose with conjugation
on $\mathcal O\otimes R$ to preserve orientation. Apply
Lemma~\ref{oddtransport} and the point projectors to replace
the factors by these $X_n$ over $R$.

For the product of the covering varieties $E\times C$,
integral Hodge follows from the CM block case in the proof
of Theorem~\ref{mixedresult}. Explicitly, split each curve
by point projectors. In a degree-one position on $C$ the
inclusion into $A$ from Lemma~\ref{lem:glue22} is an integral
Hodge isomorphism on first cohomology by pullback. Replace
all such positions by the corresponding abelian surfaces $A$,
each isogenous to $E^2$. Every integral Hodge class on the
resulting product of CM blocks is algebraic by
\cite[Theorem I]{PM}. Pull back to the curves and put back
the degree-zero and degree-two classes. The same argument
allows arbitrary subproducts, so the integral blowup formula
also gives the assertion for the product of the resolutions
$\widetilde Y$ in the preceding proof.

The product of the morphisms $p$ has degree a power of three.
Pullback, algebraicity upstairs and pushforward therefore give
the assertion over $R$. Theorem~\ref{B} treats all odd primes.
This concludes the integral proof.
\end{proof}

For products in the family of Theorem~\ref{thm:triplecycles},
one can now omit the field $\Q(\sqrt{-3})$ from its exponent
sum and from the tests in Theorem~\ref{oneparity21}. This
follows by fieldwise separation of the saturated Hodge lattices.
The new construction uses surfaces covered by products involving
a genus-two curve. It does not express the missing class by
contractions of the earlier Kummer tensors.

\subsection{A second verification for positive levels and mixed products}
For the strict-gap assertion one can avoid the transport by
reflective Hodge isometries at two. For a factor of positive
level $e$ take $n=2^e$. The surface $X_n$ of
Lemma~\ref{lem:oddmodel22} belongs to the same field and has
the same level with odd reduced determinant. The Kummer models
in Section~\ref{kumsec} give a rational map of odd degree from
$X_n$ to the prescribed factor, since the two elliptic period
lattices there agree locally at two. Resolve the map by point
blowups and apply the same projection formula. This argument
does not require matching the rational half-norms isometrically.

There is also a short verification of the CM input using
Theorem~\ref{A}. Write $B_n=\C/(\mathcal O+\frac1n\Z)$.
The matrix
\[
                 M=\begin{pmatrix}1&\zeta\\1&\bar\zeta\end{pmatrix}
\]
induces an isogeny $B_n^2\to A$ of degree three. Indeed
$M\mathcal O^2$ has index three in $\mathcal O^2$ by the
norm of the determinant. The columns of $M/n$ generate,
modulo $\mathcal O^2$, the graph defining $A$. Both the
source and target lattices were enlarged by index $n^2$,
so the degree remains three even for $3\mid n$. The same
transfer therefore works at two by applying the elliptic
product theorem to the sources of these isogenies.

For this application one may also check the CM input at two
directly. On any product $J$ of the abelian surfaces $A$ in
Lemma~\ref{lem:glue22} and copies of $E$, the first cohomology
after extension to $\mathcal R$ splits integrally into rank-two
lattices, each containing one line of each Hodge weight over
the fraction field. Indeed on each $A$ take the two eigenspaces
of $\sigma_A^*$, whose eigenvalues differ by a unit. Each contains
one holomorphic and one antiholomorphic line. The lines themselves
are defined rationally after adjoining $\zeta$ by the isogeny
from $E^2$. For an $E$ factor the assertion is immediate.
In each lattice take primitive generators of its two lines.
In the nonsplit case, as in the weighted bracket calculation,
they can be scaled by units to have the form $v,u=v+2^jz$ with
$j>0$ and basis $v,z$. In the split case take $j=0$ and put
$z=u-v$. Use the same order of the two weights everywhere.

The cohomology of $J$ is the exterior algebra on this lattice.
Each exterior square of a rank-two summand gives a class of
type $(1,1)$. On factors used once the Hodge condition requires
equal counts of the two weights. The weighted basis argument
of Lemma~\ref{lem:weightedkum} applies also when $j=0$:
fix the letters on the split factors first, then use the
basis for the required count on the nonsplit ones. Each bracket
has one of each weight, and the remaining singletons pair with
opposite singletons. Thus every class is generated by integral
classes of type $(1,1)$ over $\mathcal R$. These are algebraic
by Lefschetz and flat extension of the integral Hodge module.
Indeed the balanced spaces descend rationally by conjugation,
and saturated intersection commutes with this flat extension.
This gives the needed local input without using any integral
splitting of the isogenies.

\begin{introcorollary}\label{cor:eisenmix22}
In Theorem~\ref{mixedresult} one can count in $b$ only those
K3 factors satisfying neither the odd-content test nor the
hypotheses of Theorem~\ref{thm:eisen22}.
\end{introcorollary}
\begin{proof}
At two replace all factors covered by
Theorem~\ref{thm:eisen22} by their odd covers as above.
In the proof of Theorem~\ref{mixedresult} the resulting
curve positions transfer integrally to CM blocks by the
theta inclusions, and the blowup summands use subproducts.
The odd-content transfers apply with those CM blocks present.
Before the optional exterior isogeny the original multiplier is already a unit at every odd prime.
Resolving degree-four maps for the remaining $b$ positions
gives the annihilator $4^b$, and the exterior isogeny in that
theorem contributes the same additional degree as before.
\end{proof}

\section{Canonical lifts and simultaneous geometric Tate classes}
\label{sec:finite22}

The following comparison uses the canonical lift of an ordinary
K3 and includes mixed products, without a Picard rank restriction.
Here geometric Tate means fixed over some finite extension.
For an integral cohomology lattice we take actual invariants,
with the usual Tate twist in even degree.

\begin{prop}[Comparison for mixed powers]\label{prop:taelman22}
Let $X_i$ be a finite list of ordinary K3 surfaces over
$k=\mathbb F_q$ of characteristic $p\ge5$. Use one common
embedding $W(k)\hookrightarrow\C$ for their canonical lifts
$S_i$, extended to an embedding of the algebraic closure of
$\Q_p$ into $\C$. On every product with repetitions and for every
$\ell\ne p$, the completed integral Hodge lattice of the
complex product identifies with the integral geometric Tate
lattice of the special product. One finite extension suffices
to fix all these geometric Tate classes in all lengths.
\end{prop}
\begin{proof}
Use \cite[Theorem A, Theorem 3.1 and Proposition 3.4]{Ta},
including properties (M1)--(M4). On the middle cohomology
of each lift there is an integral Betti operator $F_i$
matching geometric Frobenius under comparison away from $p$.
It is semisimple. A root $\alpha$ lies on the Hodge component
of type $(s,2-s)$ precisely when its valuation at the place
over $p$ selected by the embedding is $s\,v_p(q)$. All roots
have absolute value $q$ in all complex embeddings and are units
away from $p$, by integrality and the reciprocal pairing.

It suffices to consider middle positions, since the two outer
degrees split as Tate lines. On $m$ middle positions let
$F=q^{-m}\bigotimes F_i$. An eigenvalue $\lambda$ of $F$ has
absolute value one at infinity and valuation zero away from
$p$. Its eigenspace is of type $(m,m)$ precisely when its
valuation at the selected place is zero. Indeed this condition
holds for each eigenword in the space by adding the individual
slopes. A rational Hodge vector decomposed into eigenspaces
can have a nonzero component only if every conjugate eigenvalue
has valuation zero there, by conjugating that nonzero component.
This tests every place above $p$. Hence $\lambda$ is an algebraic
unit with all conjugates of absolute value one, and is a root
of unity by Kronecker's theorem. Conversely all root-of-unity
eigenspaces have type $(m,m)$, and their sum is rational.
The roots all belong to one splitting number field for the
original finite list. The order $u$ of its finite group of
roots of unity therefore works simultaneously, so the rational
Hodge subspace equals $\ker(F^u-1)$. Taking the saturated
intersection with integral cohomology and completing gives
the assertion by integral comparison and smooth proper base
change. This also shows that the degree-$u$ extension fixes
all the stated classes.
\end{proof}

\begin{introcorollary}[One field for all cycle maps]\label{cor:finite22}
Suppose in addition that every $X_i$ has geometric Picard
number twenty and that each lift $S_i$ satisfies either the
odd-content criterion of Theorem~\ref{fivecriterion} or the
Eisenstein criterion of Theorem~\ref{thm:eisen22}. Then there
is one finite extension $k'/k$ such that integral Tate holds
on every mixed product in every codimension over $k'$ and all
its finite extensions, for every $\ell\ne p$. In particular
the geometric assertion includes the prime two.
\end{introcorollary}
\begin{proof}
The lifts have Picard number twenty by \cite[Proposition 3.5]{Ta}.
It remains to ensure that the fields of definition of cycle
representatives do not grow with the number of factors.
We give this step since the comparison of lattices alone would
not justify it.

For each fixed lift, the proofs of Theorem~\ref{B},
Theorem~\ref{mixedresult}, Theorem~\ref{thm:eisen22} and Corollary~\ref{cor:eisenmix22}
use finite lists of algebraic correspondences into that lift
from CM blocks or points, with degree shifts allowed.
For the first proof work over $\Z[1/2]$, and for the other
two over $R=\Z_{(2)}$. More explicitly, take the pushforwards
on resolutions of the fixed covering maps, inserting exceptional
divisors or point classes for the blowup terms. Compose with
the fixed return correspondences of the order-three, order-five
or isometry steps whenever used. The correction terms in
these steps use fixed divisors on single factors. In the
genus-two construction the degree-one contribution from a
curve is obtained by restriction from its fixed abelian
surface, and the outer degrees from points. Thus all these
operations on the output side are induced by fixed
correspondences, after clearing fixed denominators. Their
sources can be taken to be CM abelian varieties isogenous to
powers of a CM elliptic curve, or points. Pullback to the
resolutions, the integral blowup decomposition and the
projection formulas in those proofs express each required
Hodge class as a sum of images of Hodge classes on products
of those sources, using external products of the listed
correspondences. The two coefficient rings suffice separately,
since the covering multipliers used on the respective sides
are units there.

The source products have integral Hodge classes generated by
divisors, by \cite[Theorem I]{PM} and separation by CM field.
Divisors on all their products are generated in cohomology
by pullbacks from one or two positions. Indeed the K\"unneth
decomposition in degree two has only such supports, and
each integral component of type $(1,1)$ is a divisor class
by Lefschetz. Take finite generating lists for all those
one- and two-position divisor lattices.

Put $K=\operatorname{Frac}W(k)$. The abelian sources admit
models over $\bar K\subset\C$ because CM elliptic curves
have algebraic $j$-invariants and finite subgroup quotients
are defined over $\bar K$. All finitely many required
correspondences and divisors may be replaced by ones over
$\bar K$ with identical Betti classes. Indeed for each
integral subvariety in a fixed product choose a $\bar K$-point
of the same geometric irreducible component of its Hilbert
scheme. Flat families over a connected complex base have
constant cohomology class in the fixed ambient variety.
Consequently one finite extension of $K$ defines this entire
list. Arbitrary external products, intersections and images
of the listed cycles are defined there as well. Localizing
at any $\ell$ now gives all the Hodge classes after completion.

Specialize the resulting cycles on the products of the smooth
proper lifts over the integers of this finite extension.
Only the output cycles need to be specialized. Compatibility
of specialization with the cycle map and
Proposition~\ref{prop:taelman22} give all geometric integral
Tate classes simultaneously over the residue extension.
Taking its compositum with the field in the proposition works
for every further extension as well.
\end{proof}

The corollary does not assert descent to the original field
at primes dividing the degree of the extension.

\section{Two and three Kummer factors at ramified and nonmaximal orders}
\label{sec:kum23}

Even content alone suffices in two positions. In three positions
we can also dispense with the oddness of the primitive determinant
for powers, and allow a range of unequal primitive determinants.
The argument uses the original two-dimensional period plane.
In particular it does not split an integral lattice into the two
CM eigenlines at a ramified prime.

For a singular complex K3 surface $S_i$ write
\[
 Q_i=a_i x^2+b_i xy+c_i y^2,\qquad
 g_i=\gcd(a_i,b_i,c_i),\qquad e_i=v_2(g_i),
\]
\[
 D_i^0=(4a_ic_i-b_i^2)/g_i^2,\qquad K_i=\Q(\sqrt{-D_i^0}).
\]
Here $Q_i$ is the half-norm on the oriented transcendental lattice.
If $D_i^0$ is even, put
\[
 d_i=\tfrac12 v_2(D_i^0)-1,\qquad h_i=e_i+1+d_i .
\]
Then $d_i\ge0$ since an even determinant of a binary half-norm
is divisible by four. For three such indices write
$d_{\min}\le d_{\mathrm{med}}\le d_{\max}$ for the rearranged
$d_i$, counting repetitions, and $h_{\min}=\min_i h_i$.

\begin{introtheorem}[Kummer pairs and triples]\label{thm:kum23}
Suppose $e_i\ge1$ for every factor.
\begin{enumerate}
\item Integral Hodge holds on every product of two such surfaces.
\item On every product of three such surfaces the integral Hodge
cokernel is killed by two. It vanishes if the three fields are
not all equal, or if all $D_i^0$ are odd.
\item If the three fields agree and all $D_i^0$ are even, the
integral Hodge cokernel in every degree is killed by $2^\delta$, where
\[
 \delta=\min\{1,\max\{0,\,2+d_{\max}+d_{\mathrm{med}}-d_{\min}-h_{\min}\}\}.
\]
In particular integral Hodge holds whenever the three $v_2(D_i^0)$
are equal, with arbitrary $e_i\ge1$.
\end{enumerate}
Consequently integral Hodge holds on the cube of every singular
complex K3 surface of even content.
\end{introtheorem}

In the last case $\delta$ is an integer since the three $D_i^0$
differ by rational squares. For instance take
$Q_i=2^{e_i}(x^2+4^{j_i}y^2)$ with $j_i\ge0$. Then $d_i=j_i$.
The theorem applies with $\delta=0$ to every common $j_i$ and
also to $(j_1,j_2,j_3)=(0,0,t)$ if $\min_i e_i\ge 1+t$.
No lower bound on a nonzero cokernel is intended when $\delta>0$.

\subsection{A comparison of the two gluings}
Work over $R=\Z_2$ with fraction field $F=\Q_2$. By a Hodge
space over $F$ we mean the scalar extension of the rational
Hodge space. Its intersection with the completed cohomology
is the completed integral Hodge lattice, by saturation.
Use the completed image of the integral cycle map as the
algebraic lattice. Theorem~\ref{B} reduces the problem to
this prime. The point and fundamental class projectors reduce
it to the middle tensor and its shorter subproducts.

As in Section~\ref{kumsec}, use the oriented half-norm $Q_i/2$
in the construction of Shioda--Mitani \cite{SM}. The resulting
product $A_i$ of two CM elliptic curves has Kummer surface $S_i$
by \cite[Proposition 4.3]{MorrKm} and \cite{SI}. This step
requires only that $Q_i/2$ be integral. Let $P_i$ be the
degree-two cohomology map of Lemma~\ref{lem:kumparity}.
Set
\[
 L_i=H^2(S_i,R),\qquad M_i=\NS(S_i)\otimes R,\qquad
 T_i=M_i^\perp\subset L_i.
\]
Use hats for the corresponding modules of $A_i$. In particular
$P_i$ identifies $\widehat T_i$ with $T_i$ and scales the
pairing by two.

Write $t_i$ for a column listing a basis of $T_i$ and $G_i$ for
its Gram matrix. The pairing map $L_i\to T_i^\vee$ is surjective
by primitivity and unimodularity, with kernel $M_i$. Lift the
dual basis to a column $z_i$ in $L_i$ and write
\[
 t_i=G_i z_i-n_i,\qquad n_i\in M_i^2 .
\]
Every entry of $G_i$ is even. Since $T_i$ is primitive, the
entries of $n_i$ are independent modulo two in $L_i$, hence also
in $M_i$. Extend them to a basis of $M_i$. The additional
divisors split off as separate summands, leaving the rank-four
module $L_i'$ with basis the entries of $z_i,n_i$. Indeed over
$F$ this is the direct sum of the period plane and the span of
the two selected divisors. The corresponding projections preserve
the extended Hodge spaces. This follows by decomposing over the
rationals into divisor and transcendental factors before extending
scalars, since arbitrary changes on the divisor spaces act on
Tate summands. Terms involving additional divisors therefore
reduce to the assertion in fewer positions.

Choose the basis $\widehat t_i$ mapping to $t_i$ and make the
same dual lifts on $A_i$. We have
\[
 \widehat t_i=(G_i/2)\widehat z_i-\widehat n_i,\qquad
 P_i\widehat z_i=2z_i+w_i,\qquad
 P_i\widehat n_i=n_i+(G_i/2)w_i,\qquad w_i\in M_i^2 .
\]
The middle identity follows by comparing period projections and
using the saturation of $M_i$. The last follows by substitution.
We do not require independence of the entries of $\widehat n_i$. In particular these identities use only the dual lifts on the abelian side, where $G_i/2$ need not be even. The independence on the K3 side is essential: if a linear combination of the entries of $n_i$ vanishes modulo two in $L_i$, the same combination of the entries of $t_i$ vanishes by the relation above, so both coefficients vanish modulo two by primitivity of $T_i$.
Define an $F$-linear map $J_i$ on $L_i'\otimes F$ by
\[
 t_i\longmapsto\widehat t_i,\qquad n_i\longmapsto\widehat n_i,
 \qquad\text{so that}\qquad z_i\longmapsto\widehat z_i/2.
\]
Tensor products $J$ of these maps preserve the extended Hodge
spaces, since on each period plane they are induced by the
inverse of the rational Hodge isomorphism $P_i$ and the remaining
maps are between divisor spaces. Put $P=\bigotimes_i P_i$ on the
same list of positions. For a completed integral Hodge class
$\beta$ in the selected tensor, if $2J\beta$ is integral,
Lemma~\ref{lem:kumparity} gives
\begin{equation}\label{eq:par23}
 PJ\beta=\gamma+D,\qquad
 \gamma\text{ integral algebraic},\qquad
 D\in(\bigotimes_i M_i)\otimes F .
\end{equation}
We only use the equality over $F$. An integral element lying in
the last space is an integral combination over $R$ of divisor
products since each $M_i$ is a direct summand over $R$.

\subsection{Pairs}
Over $F$ an integral Hodge class in the selected pair is a divisor
tensor plus $t_i^{\mathsf T} C t_j$, with tensor signs suppressed.
There is no Hodge summand with a single period position. Expanding
in $z,n$, the coefficients with a single $z$ show that $G_i C$
and $C G_j$ are integral. Consequently $G_i C G_j$ is even.
In applying $2J$ the only terms that can acquire a denominator
are those with two $z$'s, and the evenness just proved cancels it.
Moreover $PJ$ acts identically on the period term and sends
divisors to divisors. Thus $\beta-\gamma$ in
\eqref{eq:par23} is an integral divisor tensor. This proves the
pair assertion, including unequal primitive conductors.

For triples in more than one field the separate balancing
argument of Section~\ref{kumsec} applies. More explicitly, the
rational Hodge space is the tensor product of the Hodge spaces
in the distinct fields, as the distinct quadratic characters
are linearly independent. Intersecting with the integral
lattice gives the tensor product of the intersections, by
extending a basis of each saturated intersection to a basis of
its ambient lattice. The pair assertion now suffices.
For three odd primitive determinants use
Theorem~\ref{thm:triplecycles}.

\subsection{A universal reduction modulo two}
For three positions write $\beta$ in the selected modules as a
divisor tensor plus three arrays of coefficients $C_{ij}$ for
$t_i t_j n_k$, where $\{i,j,k\}=\{1,2,3\}$. Keep the tensor
positions in the original order. Indeed an odd number of period
positions cannot balance. We use the same coordinate array
space $(F^2)^{\otimes3}$ for all three terms, and $\mathcal G_i$
acts by $G_i$ on coordinate $i$. The matrices are symmetric.
Comparing the single- and double-$z$ coefficients gives
\[
 \mathcal G_i(C_{ij}+C_{ik})\in (R^2)^{\otimes3},\qquad
 \mathcal G_i\mathcal G_j C_{ij}\in (R^2)^{\otimes3}.
\]
Since $G_k$ is even, for all distinct $i,j,k$ we obtain
\[
 \mathcal G_i\mathcal G_k C_{ij}
       \equiv -\mathcal G_i\mathcal G_k C_{ik}
                     \pmod{2(R^2)^{\otimes3}}.
\]
In particular the left side is integral. If all the double-$z$
coefficients of $\beta$ are even, so are all arrays
$\mathcal G_r\mathcal G_s C_{ij}$ with $r\ne s$.

\begin{lemma}\label{lem:even23}
A completed integral Hodge tensor on these three selected
modules with even double-$z$ coefficients is algebraic.
In particular twice any such integral Hodge tensor, without
the evenness hypothesis, is algebraic.
\end{lemma}
\begin{proof}
There is no three-$z$ term. Hence $2J\beta$ is integral and
\eqref{eq:par23} applies. Modulo divisor tensors over $F$, the
change $PJ\beta-\beta$ is the sum over $i<j$ of the tensors
$E_{ij}$ with coefficient array $\mathcal G_k C_{ij}/2$ in
$t_i t_j w_k$. In each $E_{ij}$ replace $t_i t_j$ entry by
entry by $t_i t_j-n_i n_j$, and denote the result by $E_{ij}'$.
For each fixed index of $w_k$ the coefficient of that entry is a Hodge tensor,
since its period part is a Hodge pair and the subtracted part is
divisorial. It is integral as well. Indeed the expansion uses
only the arrays
\[
 -\mathcal G_i\mathcal G_k C_{ij}/2,\quad
 -\mathcal G_j\mathcal G_k C_{ij}/2,\quad
 \mathcal G_i\mathcal G_j\mathcal G_k C_{ij}/2,
\]
all integral by the preceding congruence. By the pair assertion
each $E_{ij}'$ is algebraic. Now
$\beta+\sum_{i<j} E_{ij}'-\gamma$ is integral and lies in the
divisor tensor space over $F$. It is algebraic by saturation.
Applying this to $2\beta$ gives the last assertion.
\end{proof}

\subsection{A signed triangle estimate}
Assume henceforth a common field and three even primitive
determinants. Choose oriented bases with odd first value $A_i$
of $Q_i/g_i$. Such a basis exists since the primitive cross
coefficient is even and some diagonal coefficient is odd.
Completing the square uses only denominators odd at two.
In the new bases, with labels $x,y$, we have
\[
 Q_i=g_i A_i(x^2-\eta_i^2 y^2),\qquad
 \eta_i=\frac{\sqrt{-D_i^0}}{2A_i},\qquad v_2(\eta_i)=d_i .
\]
Use the signs of the square roots for which
$X_i+Y_i$ spans the holomorphic line, where
$X_i=\eta_i t_{i,x}$ and $Y_i=t_{i,y}$. The other line is
spanned by $X_i-Y_i$. Work in a common splitting extension of
$F$ with valuation $v(2)=1$, using one embedding of the common
quadratic field. The Gram matrices are diagonal. Write
$G_{i,u}$ for their diagonal entries and set
\[
 a_i'=e_i+1,\qquad
 m_i(x)=v(G_{i,x})=a_i',\qquad
 m_i(y)=v(G_{i,y})=a_i'+2d_i .
\]

In three positions a Hodge tensor $\beta$ in the selected modules
has, apart from a divisor tensor, the form
\begin{equation}\label{eq:tri23}
 \sum_{i<j}\ \sum_{\epsilon\in\{x,y\}^3}
 C_{ij}(\epsilon)\,t_{i,\epsilon_i}t_{j,\epsilon_j}n_{k,\epsilon_k},
 \qquad \{i,j,k\}=\{1,2,3\}.
\end{equation}
Indeed an odd number of period positions cannot balance.
Use $C_{ji}=C_{ij}$ with positions kept in their original order.
Define
\[
 b_\epsilon=\sum_{\epsilon_l=x} d_l,\qquad
 U_{ij}(\epsilon)=
 \frac{C_{ij}(\epsilon)}{\prod_{\epsilon_l=x}\eta_l}.
\]
If $s_{ij}$ interchanges $x$ and $y$ at both $i,j$, then
\begin{equation}\label{eq:flip23}
 U_{ij}(s_{ij}\epsilon)=-U_{ij}(\epsilon).
\end{equation}
In fact the two opposite-type tensors are spanned over the
splitting field by $X_iX_j-Y_iY_j$ and $X_iY_j-Y_iX_j$.
The normalization includes the divisor position, which is
unchanged by this flip. Integrality of $\beta$ implies
\begin{equation}\label{eq:vert23}
 v\big(U_{ij}(\epsilon)+U_{ik}(\epsilon)\big)
       \ \ge\ -m_i(\epsilon_i)-b_\epsilon .
\end{equation}
This is exactly the coefficient test for $z_i n_j n_k$ in
the indicated letters, up to a common sign and the factors
removed in the normalization.

\begin{lemma}\label{lem:tri23}
For every pair $i,j$, every word $\epsilon$, and any two distinct
positions $r,s$, even if $\{r,s\}\ne\{i,j\}$, one has
\[
 v(C_{ij}(\epsilon))+m_r(\epsilon_r)+m_s(\epsilon_s)
                           \ \ge\ 1-\delta .
\]
\end{lemma}
\begin{proof}
Reorder positions so $h_1\le h_2\le h_3$. Work separately on
words with an even and an odd number of $x$'s. In the two cases
respectively set
\[
 (o,M)=(yyy,h_2+d_{\max}),\qquad
 (o,M)=(xxx,h_2+d_{\max}+d_{\mathrm{med}}).
\]
Write $\equiv$ modulo the additive subgroup of elements of
valuation at least $-M$. For $i=1,2$ we have
$U_{12}\equiv -U_{i3}$ at $o$ and at both words $s_{il}o$ with
$l\ne i$. Indeed the costs $m_i(\epsilon_i)+b_\epsilon$ in
\eqref{eq:vert23} at these words are respectively
$a_i'+2d_i$ and $a_i'+d_i+d_l$ in the even case. In the odd
case they are $a_i'+\sum_j d_j$ and $a_i'+2d_i+d_k$ with
$k$ the unflipped index. Each cost is at most $M$.

Using \eqref{eq:flip23} for $i3$ gives
$U_{12}(s_{i3}o)\equiv-U_{12}(o)$ for $i=1,2$.
But $s_{13}o$ and $s_{23}o$ differ by $s_{12}$, so their
$U_{12}$ values are exact negatives. Thus $2U_{12}(o)\equiv0$,
giving $v(U_{12})\ge -1-M$ on all four words, including
$s_{12}o$ by the exact flip. The same bound follows for
$U_{i3}$ on the three words tested at $i$, and on the fourth
by its own exact flip.

Finally $m_r(\epsilon_r)+m_s(\epsilon_s)+b_\epsilon-h_r-h_s$
is the sum of $d_l$ for letters $y$ among $r,s$ and letters
$x$ outside $\{r,s\}$. It is nonnegative, and in the odd case
it is at least $d_{\min}$, since an empty sum would force
exactly two $x$'s. Adding back $b_\epsilon$ to pass from $U$
to $C$ gives the lower bounds $h_1-1-d_{\max}$ in the even
case and $h_1-1-d_{\max}-d_{\mathrm{med}}+d_{\min}$ in the
odd case. Both are at least one if $\delta=0$. If $\delta=1$,
the lower bound zero follows directly from the integrality of all
$\mathcal G_r\mathcal G_s C_{ij}$ in the preceding subsection.
\end{proof}

When $\delta=0$, applying Lemma~\ref{lem:tri23} with $r=i,s=j$
shows that all double-$z$ coefficients are even. The preceding
estimate in the proof of that lemma is needed only when
$2+d_{\max}+d_{\mathrm{med}}-d_{\min}-h_{\min}\le0$.
Lemma~\ref{lem:even23} handles both this case and the universal
bound at all remaining triples. This proves
Theorem~\ref{thm:kum23}.

\begin{introcorollary}\label{cor:kum23}
The integral conclusion applies to an arbitrary product built
from disjoint quadratic fields, each field contributing one
of the pairs or triples with zero bound above, a single factor,
or any family already satisfying integral Hodge on all its
subproducts. For ordinary K3 surfaces of geometric Picard
number twenty over a common finite field of characteristic
$p\ge5$, if the canonical lifts satisfy the corresponding
conditions, the product satisfies geometric integral Tate at
every $\ell\ne p$. For any fixed finite list of such products
one finite extension suffices for the cycle maps.
\end{introcorollary}
\begin{proof}
Apply field separation and saturation as in the pair proof to
each middle tensor. For the arithmetic assertion use
Proposition~\ref{prop:taelman22}. Select integral cycle
representatives of a basis of each integral Hodge lattice on
the fixed complex products. Only finitely many cycles are
needed. They can be defined up to equality of classes over a
finite extension of the fraction field of the Witt ring.
Indeed on each projective Hilbert scheme one may replace the
given complex point by an algebraic point in the same geometric
connected component, where the cycle class is constant in the
flat family. Take a common extension and specialize the cycles
on the smooth proper models. Compatibility of cycle classes
with smooth proper base change gives all the geometric integral
Tate classes by the comparison proposition. Over the residue
extension of definition the resulting cycles also give the
invariant classes over that field and every further extension.
\end{proof}

\subsection{A bound in arbitrary length}
The comparison of gluings also gives a uniform estimate without
assuming that the CM order is maximal at two.

\begin{introcorollary}\label{cor:allkum23}
Let $S_1,\ldots,S_m$ be arbitrary singular complex K3 surfaces
of even content, with $m\ge2$. The integral Hodge cokernel in
every degree is killed by $2^{m-2}$. More precisely, if $m_K$
counts the surfaces with quadratic field $K$, an annihilator is
\[
                2^{\sum_K \max\{0,m_K-2\}} .
\]
A field known to satisfy integral Hodge on all its subproducts
may be omitted from the sum.
\end{introcorollary}
\begin{proof}
We prove the first estimate by induction on the length, the
pair assertion providing the base case. As above we may
discard outer degrees and additional divisors by induction.
For a completed integral Hodge class $\beta$ on the selected
modules consider its expansion using $z_i,n_i$. The coefficient
array with all positions $z$ is even. Indeed, for odd $m$ it
vanishes by the absence of an all-period term. For even $m$ only
the all-period term with coefficient array $C$ in the $t_i$
can contribute to an array with $m-1$ letters $z$, since exactly
$m-1$ period positions cannot balance. Hence
$(\prod_{i\ne j}\mathcal G_i) C$ is integral by the test with
$n_j$ and all other letters $z$. Here $\mathcal G_i$ acts on
coordinate $i$ as in the three-position calculation.
Applying $\mathcal G_j$ gives the evenness claimed.
It follows that $2^{m-1}J\beta$ is integral, so the parity
lemma makes $2^{m-2}PJ\beta$ algebraic modulo divisor tensors
over $F$.

On the selected module put $B_i=2(P_iJ_i-\id)$, where $\id$
denotes inclusion in the full module. Then $B_i$ sends $z_i$
to $w_i$ and $n_i$ to $G_i w_i$. It is an integral map into
$M_i$ which kills the period plane. For $I\subset\{1,\ldots,m\}$
let $B_I$ act by $B_i$ at $i\in I$ and by inclusion elsewhere.
We have
\[
 2^{m-2}(PJ\beta-\beta)=
 \sum_{\varnothing\ne I\subset\{1,\ldots,m\}}
                 2^{m-|I|-2}B_I\beta .
\]
Expand the divisor positions in $I$ in integral bases. Their
coefficients in $B_I\beta$ are integral Hodge classes on the
remaining $m-|I|$ factors, since $B_i$ acts only on the
divisor part over $F$. If $m-|I|\ge2$ the indicated multiple
is algebraic by induction. Otherwise the whole summand lies
in the divisor tensor space over $F$. Subtracting the integral
algebraic terms leaves an integral divisor tensor, concluding
the induction by saturation. Separating the fields and
multiplying their annihilators gives the finer bound.
\end{proof}

\subsection{A sharp transition and one test for odd radicands}
We describe explicitly where the preceding parity argument stops.
Fix an odd positive squarefree integer $u$ and set
\begin{equation}\label{eq:gauss23}
 Q_1=Q_2=2^E(x^2+u y^2),\qquad
 Q_3=2^L(x^2+4^t u y^2),\qquad E,L\ge1,\quad t\ge0 .
\end{equation}
Use the indicated oriented bases, the lifts above, and integral
bases for the additional divisors. For a class in the middle
tensor let $\lambda_0,\lambda_1$ be the following coefficients
modulo two in these bases,
\[
 \lambda_0=[z_{1,y}z_{2,y}n_{3,y}],\qquad
 \lambda_1=[z_{1,x}z_{2,y}n_{3,y}].
\]

\begin{prop}\label{prop:gauss23}
For $t<E$ integral Hodge holds. For $t\ge E$ the following
statements hold.
\begin{enumerate}
\item The two coefficients together map the integral Hodge
lattice onto $\F_2^2$. They vanish on products from proper
subsets of the three positions. Their common kernel consists
of algebraic classes.
\item Integral Hodge in all degrees is equivalent to the
existence of a single integral algebraic cycle of codimension
three with $\lambda_0+\lambda_1=1$, after projection to middle
degree in each position.
\end{enumerate}
\end{prop}
\begin{proof}
The case $t<E$ follows from Theorem~\ref{thm:kum23}, since
$h_{\min}=\min(E+1,L+1+t)\ge t+2$ in this range.
Suppose $t\ge E$, and put $a=E+1$, $c=L+1$.
The diagonal valuations in the first two positions are both
$a$, and in the third they are $c,c+2t$. Here $c+2t\ge2a$.
Take $\eta_1=\eta_2=\iota$, $\eta_3=2^t\iota$ with $\iota^2=-u$,
up to simultaneous conjugation. The letters in the first two
positions have no effect on $b_\epsilon$.

First consider the four words ending in $y$. For all three
pairs $v(C_{ij})\ge-2a$ by the universal reduction, using
$r=1,s=2$. The coefficients with two $z$'s involving the third
position are thus even. For the pair $12$, simultaneous flipping
of the first two letters preserves the coefficient modulo two
after multiplication by $2^{2a}$, by \eqref{eq:flip23} and
the two-adic units in the first two positions. The two stated
tests therefore suffice for these four words. On words ending
in $x$ the flips for $13$ and $23$ give
$v(C_{13}),v(C_{23})\ge t-2a$. Hence double-$z$ coefficients
involving the third position have valuation at least
$t-a+c\ge1$. Also $v(C_{12})\ge\min(-a,t-2a)$ by the single-$z$
test in the first position, giving evenness for the remaining
pair. Lemma~\ref{lem:even23} proves the kernel assertion.
Additional divisors reduce to pairs and cause neither test to
change. Proper products are killed by both tests because their
pair factors have even double-$z$ coefficients.

To prove surjectivity set $A=2^{-2a}$ and prescribe $U_{ij}$
by the following table on the even words. On odd words take
zero.
\[
\begin{array}{c|rrr}
  \epsilon & U_{12}/A & U_{13}/A & U_{23}/A\\ \hline
  yyy & 1&-1&-1\\
  xxy &-1& 1& 1\\
  xyx & 1& 1&-1\\
  yxx &-1&-1& 1
\end{array}
\]
The table satisfies all three flips. Undoing the normalization
gives rational coefficients, since each word has an even number
of $x$'s. The two flip relations on a fixed pair at each fixed
divisor letter are sufficient for membership in the indicated
two-dimensional opposite-type space. The tensor of
\eqref{eq:tri23} is therefore Hodge. Subtract its entire
pure $n$ term in the $z,n$ expansion, which is a divisor tensor.
The result is integral over $R$. Indeed on words ending in $y$
the first two vertex sums vanish, and $c+2t\ge2a$ handles the
third. On words ending in $x$ only the first vertex sum can
be nonzero and $1+t-a\ge0$ handles it. All double-$z$ terms
are integral since $a+c+t\ge 2a$ and $2a+t\ge 2a$.
This gives the value $(1,0)$.

On the first surface send $t_{1,x}$ to $t_{1,y}$ and
$t_{1,y}$ to $-u t_{1,x}$, and use the same rule on $n_1$.
By the gluing relation this sends $z_{1,x}$ to $u z_{1,y}$
and $z_{1,y}$ to $-z_{1,x}$. Take the identity on the extra
divisors. This is an integral Hodge operator over $R$ since
it preserves both period lines. By integral duality and
the pair assertion for $S_1^2$ it is induced by an algebraic
correspondence over $R$. It exchanges the two tests modulo two.
Thus both values $(1,0)$ and $(0,1)$ occur. All assertions about
images modulo two descend from the completed lattices because
reduction of a lattice agrees with reduction of its completion.

Finally a cycle with unequal tests and its transform span both
coordinates over $\F_2$, so the algebraic kernel already proved
gives the full lattice at two. Conversely full algebraicity
realizes $(1,0)$. Existence of an integral cycle for the single
test follows from the equality of images before and after
completion modulo two. Theorem~\ref{B} and the pair assertion
dispose of odd primes and outer positions.
\end{proof}

Thus the transition at $t=E$ is sharp for the evenness test.
The table constructs a Hodge class. It does not establish
nonalgebraicity, and it leaves open the geometric cycle test
in Proposition~\ref{prop:gauss23}.

\begin{prop}[Transport of the boundary test]\label{prop:boundary23}
Fix $u$ as in \eqref{eq:gauss23} and an integer $E\ge1$. A
positive answer to the single cycle test for $L=1,t=E$ implies
integral Hodge for all triples of even content in
$\Q(\sqrt{-u})$ satisfying
\[
 d_1=d_2=0,\qquad e_1,e_2\le E,\qquad d_3\ge E .
\]
In particular one such test per $(u,E)$ suffices for the whole
family \eqref{eq:gauss23} with that $u,E$.
\end{prop}
\begin{proof}
Completing the square as above and rescaling the second variable
by an odd rational unit, the three target forms over $R$ are
\[
        2^{e_i}v_i(x^2+4^{d_i}u y^2),\qquad v_i\in R^\times.
\]
Indeed the quotient $\sqrt{D_i^0/u}/(2A_i)$ has valuation $d_i$
and is rational. Choose signs consistently with the period lines.
All these $d_i$ are integers.

Write $a=e_1+1$, $b=e_2+1$, $c=e_3+1$, $t=d_3$.
For words ending in $y$ the universal bound now reads
$v(C_{ij})\ge-a-b$. Since $c+2t\ge a+b$, double-$z$
coefficients using position three are even and the two tests
for positions $12$ detect the other coefficients modulo two
by the flip. For words ending in $x$ the flips give
$v(C_{13}),v(C_{23})\ge t-a-b$, so the two coefficients
involving position three have valuations at least
$t+c-\max(a,b)\ge1$. The single-$z$ test gives
$v(C_{12})\ge\min(-a,t-a-b)$, also sufficient. Therefore the
common kernel is algebraic by Lemma~\ref{lem:even23}.

It suffices to transport the two independent values of the tests
from the boundary triple. In each position send the source
$t,n$ columns entry by entry to the corresponding target columns
multiplied by a diagonal matrix $H_i$, given by
\[
 H_1=2^{E-e_1}\id,\qquad H_2=2^{E-e_2}\id,\qquad
 H_3=\operatorname{diag}(2^{t-E},1).
\]
Kill the extra divisors. These maps preserve both period lines
in the indicated sense, as is seen on $X_i\pm Y_i$.
By the gluing relation the source $z$ column maps to the
target $z$ column multiplied by
$(G_i^{\rm source})^{-1}H_iG_i^{\rm target}$. For $i=1,2$
this is $v_i\id$. For $i=3$ it is
\[
 v_3\operatorname{diag}(2^{e_3-1+t-E},2^{e_3-1+2(t-E)}).
\]
Thus these are integral Hodge maps over $R$, realized by
correspondences by the pair assertion. Their tensor product
preserves both tested coefficients modulo two. Under the
hypothesis the source supplies algebraic tensors with independent
values, so the target does as well. This proves the claim at
two, and Theorem~\ref{B} applies elsewhere.
\end{proof}

\section{A sharp spread criterion for three ramified or nonmaximal orders}
\label{sec:sharp24}

We retain the notation of Section~\ref{sec:kum23}. The spread of
the three $d_i$ can be handled without the extra term
$d_{\mathrm{med}}-d_{\min}$ in the previous sufficient condition.
The same argument identifies the entire image of the parity
tests when that improvement stops. For clarity the two letters at position $i$ have valuations $m_i(x)=e_i+1$ and $m_i(y)=e_i+1+2d_i$ for the diagonal Gram entries. The letters $t$ and $n$ are the period and divisor columns of the gluing relation $t_i=G_i z_i-n_i$. A test on $z_{1,x}z_{2,x}n_{3,y}$ refers to the tensor coefficient in the integral basis formed using the three selected four-dimensional modules. A change of letter at a single position means interchanging $x$ and $y$ in that position, keeping the symbol $z$ or $n$. The coefficients are evaluated in $\Z_2$ and then reduced to $\F_2$.

\begin{introtheorem}[Three even primitive determinants]\label{thm:sharp24}
Suppose three singular complex K3 surfaces have the same quadratic
field, $e_i\ge1$, and $D_i^0$ even for $i=1,2,3$. Put
\[
 d_*=\min_i d_i,\qquad d^*=\max_i d_i,\qquad
 c_*=\min_i(e_i+d_i).
\]
Use the diagonal bases and the selected summands of
Section~\ref{sec:kum23}. Order the indices by $h_i=e_i+1+d_i$,
breaking ties arbitrarily. Define $\mu_0$ to be the coefficient of
$z_{1,x}z_{2,x}n_{3,y}$ modulo two. For $\mu_1$ change just the
letter at one fixed index $r$ with $d_r=d_*$, retaining the
$z,n$ pattern. Project to the selected summands in middle
multidegree before taking either coefficient.
\begin{enumerate}
\item If $c_*>d^*$, integral Hodge holds in every degree.
\item If $c_*\le d^*$, the two coefficients map the integral
Hodge lattice onto $\F_2^2$, with algebraic kernel. Integral
Hodge holds in all degrees if and only if there is one integral
algebraic cycle of codimension three with
\[
        \mu_1+\mathbf 1_{d_*=0}\mu_0=1.
\]
\end{enumerate}
In the second case the assertion of sharpness concerns the
parity map on Hodge classes, not the existence of a nonzero
cycle cokernel.
\end{introtheorem}

For instance, with $u$ odd, positive and squarefree, the forms
\[
 2^{t+1}(x^2+u y^2),\quad
 2(x^2+4^t u y^2),\quad
 2(x^2+4^t u y^2),\qquad t\ge1,
\]
have $c_*=t+1$ and $d^*=t$. The earlier bound with $\delta$
gives only exponent two here. The theorem gives integral Hodge.
More generally every choice of three factors, with repetitions,
from one field and satisfying $d_i\in[A,B]$ and
$e_i>B-d_i$ has the integral conclusion. The applications by
field separation and by canonical lifting in
Corollary~\ref{cor:kum23} apply verbatim to this enlarged class.

\begin{proof}
Work at two and project away the outer degrees and the additional
divisors as in Section~\ref{sec:kum23}. All omitted components are
algebraic by the pair theorem. Use the normalized arrays
$U_{ij}$ of \eqref{eq:tri23}--\eqref{eq:vert23}.
We give their positions the structure of a complete graph on
four vertices. For each parity $p=0,1$ the vertices are the
four words $v$ with that parity of the number of $x$'s.
An edge of label $k$ interchanges the two letters at positions
$i,j$ complementary to $k$ (that is, it flips both letters).
Write $U_k(v)=U_{ij}(v)$. Its values at the ends of the edge
are exact negatives by \eqref{eq:flip23}. Set
\[
 L_i(v)=b_v+m_i(v_i),\qquad
 B_k(v)=b_v+m_i(v_i)+m_j(v_j),\quad \{i,j,k\}=\{1,2,3\}.
\]
Write $\nu$ for the valuation with $\nu(2)=1$.
The single- and double-$z$ conditions say precisely
\[
 \nu(U_j(v)+U_k(v))\ge-L_i(v),\qquad
 \nu(U_k(v))\ge-B_k(v).
\]
Indeed the $z_i z_j n_k$ coefficient is
$G_{i,v_i}G_{j,v_j}C_{ij}(v)$. Conversely these conditions
suffice for integrality after discarding the pure divisor term
in the $z,n$ expansion. Such subtraction preserves Hodge type.

\smallskip\noindent
\textit{The two minimum costs.}
Writing $\mathbf 1$ for an indicator, we have
\[
 B_k(v)=h_i+h_j+
 d_i\mathbf 1_{v_i=y}+d_j\mathbf 1_{v_j=y}+d_k\mathbf 1_{v_k=x}.
\]
Thus the minima for the even and odd graphs are respectively
$T_0=h_1+h_2$ and $T_1=h_1+h_2+d_*$. They are attained at
the prescribed tests, since the three correction terms record
the changes from the word with $x$ at $i,j$ and $y$ at $k$.

Suppose some double-$z$ coefficient is odd, say at $(v,k)$
in graph $p$. Then $\nu(U_k(v))=-B_k(v)$. The other two
edge values incident to $v$ have the same valuation, since
$L_i(v),L_j(v)\le B_k(v)-2$. At the vertex of the prescribed
minimum test all three incident values have valuation at least
$-T_p$, by the same inequalities starting with the minimum edge.
To see the propagation precisely, the two single-$z$ inequalities at $i$ and $j$ bound $U_k+U_j$ and $U_k+U_i$ at $v$. The inequality $m_s\ge2$ for each letter at either position gives a strict advantage of at least two over $-B_k(v)$. If one summand of a sum of two scalars has valuation strictly below a lower bound for that sum, the other must have the same valuation. At the minimum vertex the same reasoning with an inequality instead of equality gives the lower bound $-T_p$ for every incident edge. The two stars intersect, because the graph is complete. Hence
$B_k(v)=T_p$. Indeed, reading it from opposite ends changes only its sign and hence $-B_k(v)\ge -T_p$, whereas the definition of $T_p$ gives $B_k(v)\ge T_p$. The shared edge has valuation $-T_p$, so all
three values at the minimum vertex have exactly that valuation,
again using the two strict inequalities there. For coincident vertices take the initial edge itself as the shared edge. In particular a vanishing test excludes an odd coefficient anywhere in its parity component. Therefore in each parity the prescribed
test detects every nonzero double-$z$ residue. In particular
the simultaneous kernel is algebraic by Lemma~\ref{lem:even23}.

\smallskip\noindent
\textit{Passing from odd to even.}
At position $r$ send
\[
 t_x\mapsto t_y,\qquad t_y\mapsto\eta_r^2 t_x
\]
and use the same rule for $n$, killing the extra divisors.
On the period basis the map has eigenvalues $\eta_r$ and $-\eta_r$: it sends $\eta_r t_x\pm t_y$ to $\pm\eta_r(\eta_r t_x\pm t_y)$. Its matrix on $t_x,t_y$ is defined over $\Q_2$, as $\eta_r^2\in\Q$. More precisely it is the scalar extension of a rational Hodge map on this period plane, supplemented by a $\Z_2$-linear map on divisor classes. It preserves the two period lines and sends
$z_x\mapsto-\eta_r^2 z_y$, $z_y\mapsto-z_x$ because
$G_y=-\eta_r^2G_x$. It is integral since $d_r\ge0$.
The map on the remaining divisor basis vectors is zero. The pairing on full middle cohomology identifies this integral operator with a class of middle bidegree on the square. Preservation of both period lines and the divisor space places that class in the completed Hodge lattice. By the pair assertion of Theorem~\ref{thm:kum23} it is induced over $\Z_2$ by an algebraic correspondence. Write
$A$ for its action in that position. We have
$\mu_0(A\beta)=\mu_1(\beta)$, since the target letter is
$z_x$ if $r=1,2$ and $n_y$ if $r=3$. If $c_*>d^*$, then
$h_1\ge d^*+2$ since all $d_i$ differ by integers. The
\emph{even-word} estimate in the proof of
Lemma~\ref{lem:tri23} bounds the valuations of the double-$z$
coefficients there from below by $h_1-1-d^*\ge1$. That
estimate does not use the odd-word bound. Thus $\mu_0$ and
hence $\mu_1$ vanish identically, proving the first assertion.

\smallskip\noindent
\textit{Realizing the two residues on the Hodge lattice.}
Suppose $c_*\le d^*$, so $h_1\le d^*+1$. Temporarily rename
the indices $a,b,c$, keeping $a$ of least height and taking
$d_c=d^*$. This is possible since $d_a\le h_1-2<d^*$.
In particular $h_b,h_c\ge h_2$ where $h_2$ continues to mean
the second smallest height. Let $w_0=yyy$ in the even graph
and $w_0=xxx$ in the odd graph. Let $w_i$ be its neighbour
along label $i$. Work in one graph at a time, putting the
other graph equal to zero.

Take a square root $\xi$ of a negative squarefree integer
generating the common quadratic field in the chosen embedding,
so that $\eta_i/\xi\in\Q^\times$. Choose
\[
             R_p=2^{-T_p+p\nu(\xi)}\xi^{-p}.
\]
The exponent of two is integral because $d_i-\nu(\xi)$
is integral. Then $\nu(R_p)=-T_p$, and
$R_p\prod_{v_i=x}\eta_i$ is rational, where in this product
$v_i$ denotes the letter in position $i$ of the word $v$.
Use the following signs, multiplying each entry by $R_p$:
\[
\begin{array}{c|rrr|rrr}
 &\multicolumn{3}{c|}{p=0}&\multicolumn{3}{c}{p=1}\\
 & U_a&U_b&U_c& U_a&U_b&U_c\\ \hline
 w_0& 1& 1&-1& 1&-1& 1\\
 w_a&-1& 1&-1&-1&-1& 1\\
 w_b& 1&-1& 1& 1& 1&-1\\
 w_c&-1&-1& 1&-1& 1&-1
\end{array}
\]
Each column changes sign on the two edges of its label.
At each vertex the sum of two columns vanishes except for
the pair complementary to the unique minority sign. For
that pair the required single-$z$ cost is $L_i$ with $i$
the minority label. In row order these four costs are
\[
\begin{array}{c|ll}
 &p=0&p=1\\ \hline
 w_0 & h_c+d_c & h_b+d_a+d_c\\
 w_a & h_b+d_c & h_c+d_c+d_a\\
 w_b & h_b+d_a+d_b+d_c & h_c+d_c+d_b\\
 w_c & h_c+d_a+d_b+d_c & h_b+d_b+d_c .
\end{array}
\]
Each is at least $h_2+d^*+p d_*\ge T_p-1$.
The nonzero sum has valuation $1-T_p$, so all single-$z$
inequalities hold. All double-$z$ inequalities follow from
the minimum property of $T_p$.

Undo normalization to obtain coefficients over $\Q_2$. Explicitly, the contribution of $\xi$ to $C_{ij}(v)$ has exponent $\#\{i:v_i=x\}-p$, an even integer, and its remaining factors are rational. In particular this construction is defined over the ground coefficient field even when $d_*$ is half-integral. Each double-$z$ coefficient at the chosen minimum has valuation $T_p+\nu(R_p)=0$, so its reduction in $\F_2$ is one. All coefficients in the other parity component are zero.
For each fixed divisor letter the two edge sign relations
for the corresponding pair give precisely the opposite-type
space spanned by $X_iX_j-Y_iY_j$ and $X_iY_j-Y_iX_j$.
The tensor is therefore Hodge. Subtract its entire pure
divisor component in $z,n$ coordinates. The result is integral
and realizes the unit vector of the chosen parity, because
at the prescribed minimum the double-$z$ valuation is zero.
This proves surjectivity.

Finally, if $d_*>0$ the action of $A$ on residues is
$(u,v)\mapsto(v,0)$. If $d_*=0$ it is $(u,v)\mapsto(v,u)$.
In each case a vector satisfying the displayed single test
and its transform span $\F_2^2$. Conversely the full lattice realizes $(0,1)$. To make the converse precise, let $W$ be the image of algebraic classes in $\F_2^2$. It is stable under the displayed operator. If $d_*>0$, then $(u,v)$ and $(v,0)$ have determinant $v^2$ modulo two. If $d_*=0$, then $(u,v)$ and $(v,u)$ have determinant $(u+v)^2$ modulo two. These determinants are exactly the announced nonzero tests. If the test fails on all algebraic cycles, $W$ is contained respectively in the line $v=0$ or $u=v$. Since the common kernel is algebraic, the middle cokernel at two is precisely $\F_2^2/W$. Thus an image of rank one on cycles is not excluded merely by the existence of two independent residues on Hodge classes. Reduction of an integral lattice and of
its completion has the same image modulo two, both for the
Hodge lattice and for the image of cycles. Thus this is
an equivalence for integral cycles. Apply Theorem~\ref{B}
at odd primes.
\end{proof}

\section{Limitations and open problems}
The threshold of Theorem~\ref{thm:sharp24} describes a parity map on a lattice. Below or at the threshold, an algebraic class with the specified residual value is still required. For odd primitive determinants the four-position question in Theorem~\ref{oneparity21} is likewise a question about the actual cycle image. A lower bound for a specified family of constructions does not rule out cycles from other constructions. In finite characteristic geometric realization after a common extension leaves the descent question at primes dividing the extension degree.

\section{Code and reproducibility}
The exact signed graph and its two parity patterns in
Theorem~\ref{thm:sharp24} are checked on a finite grid by
\texttt{kcheck24.py}. It tests the coefficient constraints only.

We also checked the two images independently by computing saturated columns over $\Z_2$. Here is a reproducible description. Index columns by the six unoriented edges of each parity graph, use the smaller binary vertex first, and let $r_k(v)$ denote the signed unit row of the incident edge of label $k$, positive at the initial vertex. For each $v$ and index $i$ put in the two rows
\[
  2^{\lfloor L_i(v)\rfloor}\big(r_j(v)+r_k(v)\big),
  \qquad 2^{\lfloor B_i(v)\rfloor}r_i(v),
  \qquad \{i,j,k\}=\{1,2,3\}.
\]
The costs within one graph have the same fractional part, since all $d_i$ agree modulo one. Removing it rescales the common parameter. The remaining odd unit on each row has no effect on integrality or reduction. Thus we can compute the possible residues without enumerating the signs of the proposed witnesses.

Select one nonzero column, divide it by the largest common power of two and choose a row $a$ where this column $c$ has odd coordinate. Save it, then replace every remaining column $b$ by $c_a b-b_a c$. Iterate on the remaining columns. These operations preserve the rational span together with the saved columns, and the saved columns have a triangular pivot minor with odd diagonal, hence form a basis of the saturated intersection. Reducing the double-$z$ rows gives the required parity image. For each $\rho\in\{0,1\}$ and all $d_i=j_i+\rho/2$ with $0\le j_1\le j_2\le j_3\le4$ and $1\le e_i\le4$, the two methods agree. Among $4480$ profiles the two residues occur independently in $2576$ and vanish identically in $1904$. Neither calculation tests algebraicity.

The additional comparison of gluing maps is symbolic.
The file \texttt{gluing23.py} checks the triangle estimates and the
parity table in the indicated finite ranges.

The counts in this section describe half-norms, without
identifying isometry classes. We used $0\le b\le a\le c$,
$a>0$, and $4ac-b^2\le X$. The column of powers counts the
union of the sufficient tests of Theorems~\ref{B},
\ref{fivecriterion} and~\ref{kumthm} for a single surface.
\[
\begin{array}{r|rr|rr}
X&\text{all}&\text{powers}&\text{primitive}
    &\text{primitive passing Theorem~\ref{fivecriterion}}\\\hline
900&2971&2749&2404&2381\\
10000&96933&89663&79318&77934\\
100000&2884495&2677218&2380248&2335388\\
1000000&88802094&82580209&73617517&72192105
\end{array}
\]
The CUDA program \texttt{census.cu} used integer arithmetic
on an RTX 3050 laptop GPU, with the local tests on $a$ and
$5a$. The independent C++17 program \texttt{independent.cpp}
uses the content away from three and the last coefficient
at three. Indeed after dividing by the content a primitive
form represents a unit at each odd prime, as in
Section~\ref{densities}. Thus at an unramified nonsplit
common quadratic place only the parity of the valuation of
the content, adjusted for the multiplier, matters. Both codes
agree on all columns, including the separate primitive
obstructions. These finite comparisons do not enter the proofs.

The script \texttt{smith\_mixed.py} independently reconstructs
the saturated balanced lattices by Hermite reduction and computes
Smith forms using every bipartition. For three and four positions,
all sorted exponents between one and four, and all sign choices,
the 720 blocks give the 55 predicted quotients in
Proposition~\ref{prop:properkum}. This checks the local lattice
calculation in those instances only.

Run \texttt{python check.py} with Python 3 and SymPy.
It expands the quartic identities, checks both normalised
$j$-identities, tests the leading-word construction through
eighteen slots and verifies the factorisations from \cite{Or}
and the residual two-dimensional matrices. For an independent check run \texttt{python check.py --recount}
with a C++17 compiler. For extension degrees one through three
the traces on the seven-dimensional part, obtained by subtracting
two from the affine quadratic character sums as in \cite{Or}, are
$(-9,1183,-16689)$ and $(-145,21463,-1944865)$ respectively.
The full spectral input is taken from \cite{Or}. Run \texttt{python ternary.py} with NumPy and SymPy to check the binary criterion on
reduced forms, the primitive vectors, and the local obstructions.
For $0\le b\le a\le c$ with $a>0$ and $D\le900$ there are
$2971$ triples. Of these $2287$ pass the order-three embedding
test and $2426$ pass the replacement test, including $72$
additional odd and $67$ additional even determinants counted
by triples. This is a bounded list of forms, without weighting
by class size or a claim of a distribution of K3 surfaces.
The second test is checked against basis changes and a search
for odd represented Eisenstein norms in the passing cases.
No finite test
replaces the lifting, comparison or descent arguments.

The paper and its reproducibility supplement are archived together
at Zenodo \cite{archive}, DOI \href{https://doi.org/10.5281/zenodo.25908734}{10.5281/zenodo.25908734}. The supplement
includes the programs, reference outputs and instructions for
running the checks in a clean working directory.

\section*{Provenance statement}
OpenAI ChatGPT and Codex assisted with the mathematical arguments, writing and computational checks. The parity tests concern lattices. They do not construct algebraic cycles. The arguments are presented for independent review. No formal verification is claimed.


\begin{thebibliography}{99}
\fontsize{8.6}{9.8}\selectfont
\raggedright
\bibitem{Ru} T.~Rudd, \emph{The integral Hodge conjecture in codimension at most four for products of elliptic curves}, \href{https://doi.org/10.5281/zenodo.24770027}{Zenodo 24770027}, \href{https://github.com/tavisrudd/elliptic-integral-hodge}{author's source}, files 05, 06 and 11.
\bibitem{LR} lelong\_ridge, \emph{The integral Hodge conjecture on powers of elliptic curves and of the K3 surface $X_3$}, \href{https://rstation.ai/problems/hodge_conjecture/papers/136}{rStation 136}, v2, 19 November 2026.
\bibitem{PM} S.~Pineda Montoya, \emph{Integral Tate classes on supersingular abelian varieties via Artin--Schreier covers}, \href{https://hexagonmath.org/pdf/2612.13603v1}{HexagonMath 2612.13603v1}, \S11.
\bibitem{MorrKm} D.~R.~Morrison,
\emph{On K3 surfaces with large Picard number},
Invent. Math. \textbf{75} (1984), 105--121,
\href{https://web.math.ucsb.edu/~drm/papers/k3Picard.pdf}{Proposition 4.3}.
\bibitem{Fu} W.~Fulton, \emph{Intersection Theory}, second edition, Springer, 1998.
\bibitem{SI} T.~Shioda and H.~Inose, \emph{On singular K3 surfaces},
\href{https://doi.org/10.1017/CBO9780511569197.010}{Complex analysis and algebraic geometry}, 1977.
\bibitem{SM} T.~Shioda and N.~Mitani, \emph{Singular abelian surfaces and binary quadratic forms}, Lecture Notes in Math. \textbf{412} (1974), 259--287. See also R.~Laface, \href{https://arxiv.org/abs/1508.02057}{arXiv:1508.02057}, \S2.
\bibitem{Ta} L.~Taelman, \emph{Ordinary K3 surfaces over a finite field}, \href{https://arxiv.org/abs/1711.09225}{arXiv:1711.09225}.
\bibitem{Sh} T.~Shioda, \emph{Kummer sandwich theorem of certain elliptic K3 surfaces}, \href{https://doi.org/10.3792/pjaa.82.137}{Proc. Japan Acad. A \textbf{82} (2006), 137--140}.
\bibitem{KK} A.~Kumar and M.~Kuwata, \emph{Elliptic K3 surfaces associated with the product of two elliptic curves: Mordell--Weil lattices and their fields of definition}, \href{https://arxiv.org/abs/1409.2931}{arXiv:1409.2931}, \S2.
\bibitem{Fi} T.~Fisher, \emph{On binary quartics and the Cassels--Tate pairing}, \href{https://antsmath.org/ANTSXV/papers/ANTS-XV_fisher.pdf}{ANTS XV}, \S2.
\bibitem{Hu} D.~Huybrechts, \emph{Motives of isogenous K3 surfaces}, \href{https://arxiv.org/abs/1705.04063}{arXiv:1705.04063}.
\bibitem{Ch} F.~Charles, \emph{The Tate conjecture for K3 surfaces over finite fields}, Invent. Math. \textbf{194} (2013), 119--145.
\bibitem{Or} S.~Pineda Montoya and V.~Men\dj u\v{s}i\'c,
\emph{Orthogonal monodromy, the orientation field and integral
Tate classes on all powers of a five-parameter family of K3 surfaces},
\href{https://hexagonmath.org/pdf/2701.01059v1}{HexagonMath 2701.01059v1}.
\bibitem{Kom} S.~D.~Kominers,
\emph{Representation of primes in arithmetic progressions by positive-definite integral quadratic forms},
\href{https://www.scottkom.com/assets/articles/Kominers_Representation_of_Primes_in_Arithmetic_Progressions_by_Quadratic_Forms.pdf}{Theorem A}, binary case of Weber.
\bibitem{GP} A.~Garbagnati and Y.~Prieto Monta\~nez,
\emph{Generalized Shioda--Inose structures of order 3},
\href{https://arxiv.org/abs/2209.10141}{arXiv:2209.10141}, Theorem 1.26.
\bibitem{Lect} D.~Huybrechts, \emph{Lectures on K3 Surfaces}, Cambridge University Press, 2016.
\bibitem{Ser} J.-P.~Serre, \emph{A Course in Arithmetic}, Graduate Texts in Mathematics 7, Springer, 1973.
\bibitem{VarSim} M.~Varesco, \emph{Hodge similarities, algebraic
classes, and Kuga--Satake varieties},
\href{https://arxiv.org/abs/2304.02519}{arXiv:2304.02519}, \S2.
\bibitem{GSprime} A.~Garbagnati and A.~Sarti,
\emph{Symplectic automorphisms of prime order on K3 surfaces},
J. Algebra \textbf{318} (2007), 323--350,
\href{https://arxiv.org/abs/math/0603742}{arXiv:math/0603742}, Theorem 4.1.
\bibitem{GScriterion} A.~Garbagnati and A.~Sarti,
\emph{On symplectic and non-symplectic automorphisms of K3 surfaces},
\href{https://arxiv.org/abs/1006.1604}{arXiv:1006.1604},
Theorem 2.2, quoting Nikulin's Theorem 4.15.
\bibitem{archive} S.~Pineda Montoya and V.~Men{\dj}u\v{s}i\'c,
\emph{Integral Hodge classes on products of singular K3 surfaces and abelian varieties of CM type}, preprint and reproducibility supplement,
Zenodo (2027), \href{https://doi.org/10.5281/zenodo.25908734}{10.5281/zenodo.25908734}.
\end{thebibliography}
\end{document}